\documentclass[aps,prx,10pt,twocolumn,superscriptaddress,floatfix,longbibliography,nofootinbib]{revtex4-2}
\makeatletter\def\pre@bibdata{revtexNotes}\makeatother

\usepackage{silence}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,bbm}
\usepackage{dsfont}
\usepackage{hyperref}
\usepackage[caption=false]{subfig}
\usepackage{booktabs}

\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\allowdisplaybreaks
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{xcolor}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,backgrounds,calc,positioning}
\usepackage{braket}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{listings}
\usepackage{multirow}
\usepackage[version=4]{mhchem}
\usepackage[export]{adjustbox}
\usepackage{spalign}
\usepackage{cancel}
\usepackage{verbatim}
\usepackage{bm}

\theoremstyle{definition}
\newtheorem{mydef}{Definition}

\AtBeginDocument{\setcounter{secnumdepth}{3}}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{remark}[thm]{Remark}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\p}{\rho}

\newcommand{\M}{\mathcal{M}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\Hil}{\mathcal{H}}
\newcommand{\Id}{\mathbb{I}}

\newcommand{\Li}{\mathcal{L}}

\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\La}{\Lambda}

\newcommand{\BH}{\mathcal{B}(\Hil)}

\newcommand{\normm}[2]{\left\lVert#1\right\rVert_{#2}}

\newcommand{\Ecal}{\mathcal E}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\F}{\mathcal{F}}

\newcommand{\id}{\mathds{1}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\poly}{\mathrm{poly}}

\newcommand{\NN}{\mathbb{N}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\abs}[1]{\left \vert#1\right\vert}

\definecolor{ms}{rgb}{0,.4,1}

\begin{document}

\title{Adiabatic theorem for many-body open quantum systems}
\author{\href{https://orcid.org/0009-0000-9555-5604}{Paul Rosa-Ruiz}}
\email{paul.rosa@ift.csic.es}
\affiliation{Instituto de Física Teórica UAM/CSIC, C. Nicolás Cabrera 13-15, Cantoblanco, 28049 Madrid, Spain}
\affiliation{Quantum Advanced Research Center (QuARC-CSIC), Calle Serrano 113b, Madrid 28006, Spain}
\author{\href{https://orcid.org/0000-0002-6395-3971}{Matteo Scandi}}
\email{matteo.scandi@csic.es}
\affiliation{Instituto de Física Teórica UAM/CSIC, C. Nicolás Cabrera 13-15, Cantoblanco, 28049 Madrid, Spain}
\affiliation{Quantum Advanced Research Center (QuARC-CSIC), Calle Serrano 113b, Madrid 28006, Spain}
\author{\href{https://orcid.org/0000-0002-5889-4022}{\'{A}lvaro M. Alhambra}}
\email{alvaro.alhambra@csic.es}
\affiliation{Instituto de Física Teórica UAM/CSIC, C. Nicolás Cabrera 13-15, Cantoblanco, 28049 Madrid, Spain}
\affiliation{Quantum Advanced Research Center (QuARC-CSIC), Calle Serrano 113b, Madrid 28006, Spain}
\begin{abstract}
Adiabatic evolution under time-dependent Lindbladians underpins dissipative state preparation and mixed-state phases of matter, yet extending the closed-system spectral-gap paradigm is obstructed by non-normality, system-size scaling, and the lack of a sharp dynamical error criterion. We establish quantitative adiabatic theorems across three regimes: (a) For primitive, gapped Kubo--Martin--Schwinger (KMS) detailed-balanced Lindbladians, the moving KMS--Fisher norm yields explicit $O(1/T)$ bounds and an $O(1/T^2)$ remainder. Along any fixed $C^2$ path on a control manifold, the asymptotic errors equal the length of the positive-semidefinite response form $g_{\mu\nu}=\langle\mathcal{L}^{\#}\partial_\mu\rho,\mathcal{L}^{\#}\partial_\nu\rho\rangle_{s,F}$ (a Riemannian metric where the steady-state map is an immersion); when $g$ is non-degenerate and a constant-speed minimizing geodesic exists, it achieves the optimal asymptotic preparation error. A directional gap retains tight bounds when the global gap closes without exciting slow modes. (b) For finite-dimensional non-normal Lindbladians, we define a pseudogap (from the pseudospectrum) which is equivalent to (GKLS) stability and is sufficient for an $O(1/T)$ adiabatic theorem. (c) For general many-body Lindbladians, infinitesimal uniformity (strictly weaker than local uniformity) gives an $O((\log N)^2/T)$ global bound for local drives ($\|\dot{\mathcal{L}}_s\|_{1\to 1}=O(1)$) assuming an $N$-independent decay-rate lower bound, $\sup_s\|\dot{\rho}_s\|_1=O(1)$, and a polynomially bounded prefactor $C_N$. For extensive drives ($\|\dot{\mathcal{L}}_s\|_{1\to 1}=O(N)$), dissipative Lieb--Robinson bounds and $\mathcal{K}$-restricted uniform local mixing yield a volume-independent local adiabatic theorem across exponential, gapless polynomial, and symmetry-sector dynamics.
\end{abstract}
\maketitle

\section{Introduction}

Adiabatic evolution is one of the organizing principles of quantum many-body physics; in closed systems, slowly varying a gapped Hamiltonian allows its ground state to be tracked accurately along long timescales, setting the principles behind both adiabatic state preparation and the classification of gapped quantum phases via quasi-adiabatic continuation~\cite{HastingsWen2005,BachmannMichalakisNachtergaeleSims2012,BachmannDeRoeckFraas2017}. Extending the paradigm to open quantum systems governed by time-dependent Lindblad master equations~\cite{Gorini:1975nb,lindblad_generators_1976}, $\partial_s\sigma_T(s)=T\Li_s\sigma_T(s)$ ($s\in[0,1]$), replaces the Hamiltonian ground states by instantaneous stationary states $\Li_s(\rho_s)=0$ and would be the leading principle behind three main active research lines. First, in dissipative state engineering and quantum Gibbs sampling~\cite{Diehl_2008,verstraete_quantum_2009,chen_efficient_2023,rouze_optimal_2024,Ding_2025}, slowly varying a thermal\footnote{GNS or KMS detailed-balanced.} Lindbladian provides a route to prepare correlated mixed states and implement thermal annealing. Second, in the emerging theory of mixed-state phases of matter~\cite{coser_classification_2019,rakovszky_defining_2024,Sang_Renormalization_2024,Sang_2025}, smooth paths of local Lindbladians should connect steady states within the same mixed-state phase and probe their stability under local perturbations~\cite{lucia_rapid_2015}. Third, in finite-time quantum thermodynamics and dissipative control~\cite{AvronFraasGrafGrech2012,Albert2016,ScandiPerarnauLlobet2019,Abiuso2020}, slow driving across a control manifold governs adiabatic pumping, geometric response, and the fundamental trade-off between protocol duration and preparation accuracy.

However, the spectral-gap picture from closed systems is not applicable to open-system adiabaticity for three reasons. Firstly, Lindbladians are generically non-normal: unlike Hermitian Hamiltonians, a uniform spectral gap does not control relaxation times or adiabatic tracking, as exemplified by Jordan-block amplifications and the Liouvillian skin effect~\cite{MoriShirai2020,Haga2021}, where an $O(1)$ gap coexists with mixing times diverging with system size. Secondly, the dependence on system size $N$ is a major bottleneck and must be properly controlled in many-body physics. Even under detailed balance, existing adiabatic theorems~\cite{AvronFraasGrafGrech2012,CamposVenuti2016} either leave path-dependent constants unspecified or convert between weighted $L^2$ and trace norms at the cost of factors that can grow exponentially in $N$, without isolating an explicit $O(1/T^2)$ remainder around the leading lag; explicit control of the system-size dependence must be carefully established. Extensive drives scale as $\Theta(N)$, global gaps close in symmetry-broken or gapless phases, and rapid-mixing assumptions such as modified logarithmic Sobolev inequalities~\cite{kastoryano_quantum_2013,cubitt_stability_2015,lucia_rapid_2015} exclude long-range order and algebraic relaxation altogether. Thirdly, information-theoretic metrics on the control manifold lack a sharp dynamical geometry: purely kinematic monotone metrics~\cite{Petz1996} are blind to $\Li_s$, the Lindbladian quantum geometric tensor~\cite{Albert2016} vanishes identically for unique full-rank steady states, and thermodynamic length~\cite{SivakCrooks2012,ScandiPerarnauLlobet2019,Abiuso2020} minimizes dissipated work rather than state-tracking accuracy. Due to these reasons, the spectral-gap approach from closed systems is not sufficient for defining an open-system adiabatic theorem and adiabatic continuation.

In this work, we develop a unified framework for open-system adiabaticity that resolves these obstructions across both detailed-balanced and general non-normal many-body regimes. Our analysis starts from two exact representations of the tracking error $\Delta\sigma_T(s):=\sigma_T(s)-\rho_s$ [Eqs.~\eqref{eq:ad-variation-zeroth}--\eqref{eq:ad-exact-first-order}], in which the leading adiabatic lag is $\frac{1}{T}\Li_s^\#\dot\rho_s=-\frac{1}{T}(\Li_s^\#)^2\dot\Li_s(\rho_s)$, where the \emph{outer} $\Li_s^\#$ measures the dynamical relaxation lag of $\dot\rho_s$ (\mbox{$\Li_s^\#\dot\rho_s=-\int_0^\infty e^{t\Li_s}\dot\rho_s\,dt$}).
We organize our results into two complementary scenarios (Fig.~\ref{fig:overview}): \emph{Scenario~1} addresses paths of gapped KMS-detailed-balanced Lindbladians, for which we obtain adiabatic bounds of order $O(1/T)$ and $O(1/T^2)$ in terms of the dissipative gap and first and second derivatives of $\Li$. Furthermore, we obtain optimal geodesic preparation protocols and directional-gap improvements when the global gap closes. \emph{Scenario~2} considers general\footnote{Non-detailed-balanced Lindbladians.} Lindbladians and abandons spectral gaps, replacing them with purely dynamical relaxation hypotheses tailored to local and extensive many-body drives. Finally, a dedicated pseudospectral analysis (Sec.~\ref{sec:ps-unified}) bridges both regimes, showing that the reduced pseudospectrum at $z=0$ completely governs finite-dimensional non-normal $O(1/T)$ adiabaticity through static stability (while its inevitable vanishing as $N\to\infty$ explains why we need the criteria from Scenarios~1 and~2).

In Scenario~1, we study primitive Lindbladians satisfying KMS detailed balance (the symmetry obeyed by modern quasi-local quantum Gibbs samplers~\cite{chen_efficient_2023,rouze_optimal_2024,Ding_2025,Scandi_2026}). By working in the time-dependent KMS--Fisher norm $\|\cdot\|_{s,F}:=\sqrt{\langle \cdot ,\cdot \rangle_{s,F}}$ (which dominates the trace norm with unit constant, $\|X\|_1\le\|X\|_{s,F}$), we prove exponential contraction of the driven propagator in the moving norm without any norm-conversion factors. This yields explicit $O(1/T)$ tracking bounds for all $T>0$ and an explicit $O(1/T^2)$ remainder around the leading lag $\frac{1}{T}\Li_s^\#\dot\rho_s$ without requiring boundary smoothing $\dot\rho_0=0$ (Theorem~\ref{thm:db-adiabatic}). On a smooth control manifold, this expansion establishes uniform tracking errors as the length, action, and speed of a Riemannian \emph{response metric} $g_{\mu\nu}=\langle\Li^\#\partial_\mu\rho,\Li^\#\partial_\nu\rho\rangle_{s,F}$, proving that constant-speed geodesics uniquely saturate the adiabatic speed limit $T_{\min}\simeq d_g/\epsilon$ (Theorem~\ref{thm:geodesic-optimality}). Because $g$ carries two powers of $\Li^\#$, it penalizes gap-closing bottlenecks far more sharply than both kinematic metrics and thermodynamic length: in the $N$-spin Curie--Weiss ferromagnet (Sec.~\ref{sec:cw-annealing}, Fig.~\ref{fig:cw-geodesic}), the response geodesic automatically discovers optimal thermal annealing around the critical point, reducing the cost of switching between ordered phases from exponential in $N$ to $\Theta(\sqrt{N})$. Finally, whenever symmetry-preserving drives keep $\dot\rho_s$ inside an invariant subspace $V$, replacing the global gap by the \emph{directional gap} $\Delta_V$ (Sec.~\ref{sec:directional-gap}) preserves tight bounds even as the global gap closes---as we illustrate for thermal driving in the ordered mean-field Heisenberg ferromagnet~\cite{basso2026spectralgapdaviesgenerator}, where $\Delta_{\mathrm{global},n}=\Theta(n^{-1})$ while $\Delta_{V_n}=\Theta(1)$, improving both the leading error and the adiabatic threshold by a factor of $n$.

In Scenario~2 we drop both detailed balance and spectral gap assumptions and distinguish between local and extensive drives on the lattice. For local drives, we introduce global and local \emph{infinitesimal uniformity} (IU/LIU, Definition~\ref{def:iu}), requiring rapid mixing only along the instantaneous path tangent $\dot\rho_s$. We show that LIU is strictly weaker than the local uniformity of~\cite{rakovszky_defining_2024} (Sec.~\ref{sec:uniformity-comparison}), yet already implies exponential stability of local observables against static local perturbations (LPPL) with explicit decay length $\xi=\mu^{-1}+v/\lambda$ (Sec.~\ref{sec:liu-lppl}). Global IU yields an unconditional $O(1/T)$ adiabatic theorem without any decay assumption on the driven propagator $U_T(s,r)$, giving global error $O((\log N)^2/T)$ for local drives with polynomial prefactors (Theorem~\ref{thm:iu-unconditional}).
For \emph{extensive} drives acting across the entire lattice, we combine dissipative Lieb--Robinson bounds~\cite{Poulin_2010,barthel_quasilocality_2012,nachtergaele_lieb-robinson_2011} with a Heisenberg-picture \emph{local freezing} estimate (Lemma~\ref{lem:local-freezing}) and \emph{$\mathcal{K}$-restricted uniform local mixing} ($\mathcal{K}$-ULM, Definition~\ref{def:ulm-k}). This yields an unconditional, volume-independent local adiabatic theorem covering arbitrary decay profiles $\phi_A(t)\to 0$ inside dynamically invariant state classes $\mathcal{K}$ (such as strong-symmetry sectors) with explicit rates $O((\log T)^{d+2}/T)$ for exponential mixing and $O(T^{-\alpha/(\alpha+d+2)})$ for gapless polynomial or diffusive relaxation (Theorem~\ref{thm:ulm-local-adiabatic} and Corollary~\ref{cor:mixing-rates}).

Finally, in Sec.~\ref{sec:ps-unified} we show that for finite-dimensional systems, the \emph{reduced pseudospectrum at $z=0$} on the traceless subspace $\mathcal{T}_0$ provides information about the stability of the steady state of non-normal Lindbladians and is sufficient for an adiabatic theorem. We show that the trace-norm pseudogap $\varepsilon_0^{(1,\mathrm{sa})}(s):=\|\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}\|_{1\to 1}^{-1}$ is the exact distance to singularity, defines a non-perturbative stability ball, and is equivalent within a factor of two to the worst-case linear susceptibility of $\rho_s$ under physical GKSL perturbations (Proposition~\ref{prop:ps-stability}). Uniform static stability alone then yields an explicit, constant-free non-normal $O(1/T)$ adiabatic theorem without detailed balance or spectral gaps (Theorem~\ref{thm:ps-non-normal-adiabatic}).

The remainder of this paper is organized as follows. In Sec.~\ref{sec:literature-comparison} we situate our results in detail against prior frameworks for open-system adiabaticity, many-body stability, and dissipative geometry (summarized in Table~\ref{tab:lit-comparison}). Section~\ref{sec:setup} introduces the formal setup, the KMS--Fisher norm, and the exact metric-variation estimate (Lemma~\ref{lem:exact-hs}), while Sec.~\ref{sec:adiabatic-expansion} derives the common zeroth- and first-order adiabatic identities. Section~\ref{sec:db} develops Scenario~1, establishing our KMS-detailed-balanced adiabatic bounds, response-metric geodesics (illustrated on the Curie--Weiss ferromagnet), and directional-gap bounds (illustrated on the mean-field Heisenberg model). Section~\ref{sec:ps-unified} presents our pseudospectral and static-stability framework for non-normal finite-dimensional dynamics. Finally, Sec.~\ref{sec:general} develops Scenario~2, treating local drives via IU/LIU and extensive drives via local freezing and $\mathcal{K}$-ULM.

\begin{figure*}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  common/.style={
    draw=black!65, fill=black!5, rounded corners=4pt, thick,
    align=center, inner sep=5pt
  },
  s1box/.style={
    draw=blue!55!black, fill=blue!6, rounded corners=4pt, semithick,
    align=center, inner sep=4.5pt
  },
  s2hier/.style={
    draw=teal!60!black, fill=teal!10, rounded corners=3pt, semithick,
    align=center, inner sep=3.5pt
  },
  s2box/.style={
    draw=teal!60!black, fill=teal!5, rounded corners=4pt, semithick,
    align=center, inner sep=4.5pt
  },
  psbox/.style={
    draw=violet!65!black, fill=violet!6, rounded corners=4pt, semithick,
    align=center, inner sep=4.5pt
  },
  arr/.style={->, thick, draw=black!75},
  imparr/.style={->, thick, double, double distance=1.3pt, draw=teal!60!black},
  bridge/.style={->, thick, dashed, draw=blue!55!black},
  psbridge/.style={->, thick, dashed, draw=violet!65!black},
  lbl/.style={font=\scriptsize, fill=white, inner sep=1.5pt}
]

\node[s1box, text width=8.0cm, minimum height=1.50cm] (s1a) at (0,0) {
  \textbf{KMS--Fisher Norm \& Exact $h_s$ Control} (Lem.~\ref{lem:exact-hs})\\[2pt]
  $\|X\|_1 \le \|X\|_{s,F}$, \, $h_s \le \lambda_{\max}(M_s)$, \quad
  $M_s = \rho_s^{1/4}(\partial_s\rho_s^{-1/2})\rho_s^{1/4}$
};

\node[s1box, text width=8.0cm, minimum height=2.35cm, below=1.05cm of s1a] (s1b) {
  \textbf{Exact $O(1/T)$ \& $O(1/T^2)$ Adiabatic Bounds} (Thm.~\ref{thm:db-adiabatic})\\[2pt]
  Moving-norm contraction:\;
  $\|U_T(s,r)X\|_{(s)} \le e^{-(T\Delta_*-h_*)(s-r)}\|X\|_{(r)}$\\[2pt]
  Remainder:\;
  $\|R_T(s)\|_1 \le \|R_T(s)\|_{(s)} \le \dfrac{2D_*}{T^2\Delta_*}$ \;
  (no $c^2$, no $\dot\rho_0=0$)
};

\node[s1box, text width=3.75cm, minimum height=2.35cm, anchor=north west] (s1c)
  at ($(s1b.south west)+(0,-1.15)$) {
  \textbf{Response Metric \&}\\
  \textbf{Geodesics} (Thm.~\ref{thm:geodesic-optimality})\\[2pt]
  $g_{\mu\nu}=\langle\Li^\#\partial_\mu\rho,\Li^\#\partial_\nu\rho\rangle_{s,F}$\\[1pt]
  Exact $L^1, L^2, \sup$ limits;\\
  $T_{\min}\simeq d_g/\epsilon$ (Curie--Weiss)
};

\node[s1box, text width=3.75cm, minimum height=2.35cm, anchor=north east] (s1d)
  at ($(s1b.south east)+(0,-1.15)$) {
  \textbf{Directional Gap $\Delta_V$}\\
  (Sec.~\ref{sec:directional-gap})\\[2pt]
  Invariant subspace $V\ni\dot\rho_s$\\[1pt]
  Survives $\Delta_{\mathrm{global}}\to 0$\\
  (Heisenberg: $O(\sqrt{n}/T)$, $T\gg n$)
};

\node[s2hier, text width=2.45cm, minimum height=1.50cm, anchor=west] (hklm)
  at ($(s1a.east)+(2.05,0)$) {
  \textbf{$\mathcal{K}$-ULM} (Def.~\ref{def:ulm-k})\\[2pt]
  $\phi_A(t)\to 0$ on $\mathcal{K}$
};

\node[s2hier, text width=1.95cm, minimum height=1.50cm, right=0.50cm of hklm] (hrm) {
  \textbf{Rapid Mixing}\\[2pt]
  ($C e^{-\lambda t}$, all $\sigma$)
};

\node[s2hier, text width=2.05cm, minimum height=1.50cm, right=0.50cm of hrm] (huni) {
  \textbf{Uniformity}\\[2pt]
  (Ref.~\cite{rakovszky_defining_2024})
};

\node[s2hier, text width=2.05cm, minimum height=1.50cm, right=0.70cm of huni] (hiu) {
  \textbf{LIU / IU}\\[2pt]
  (Def.~\ref{def:iu})
};

\node[s2box, text width=5.15cm, minimum height=2.35cm, anchor=north west] (s2ext)
  at ($(hklm.south west)+(0,-1.05)$) {
  \textbf{Extensive-Drive Local Bound}\\
  (Lem.~\ref{lem:local-freezing}, Thm.~\ref{thm:ulm-local-adiabatic}, Cor.~\ref{cor:mixing-rates})\\[2pt]
  $\mathcal{K}$-ULM + LR $\Rightarrow$
  $O\!\big(\frac{(\log T)^{d+2}}{T}\big)$ or $O(T^{-\frac{\alpha}{\alpha+d+2}})$\\[1pt]
  \emph{$N$-independent; allows gapless \& sectors}
};

\node[s2box, text width=4.55cm, minimum height=2.35cm, anchor=north east] (s2iu)
  at ($(hiu.south east)+(0,-1.05)$) {
  \textbf{Local-Drive Global Bound}\\
  (Thm.~\ref{thm:iu-unconditional})\\[2pt]
  Global IU alone $\Rightarrow$\\
  $\|\sigma_T-\rho_s\|_1 = O\!\big(\frac{(\log N)^2}{T}\big)$\\
  \emph{No DB, no gap, unconditional on $U_T$}
};

\node[s2box, text width=5.15cm, minimum height=2.35cm, anchor=north west] (s2sec)
  at ($(s2ext.south west)+(0,-1.15)$) {
  \textbf{Refined $O(1/T^2)$ Expansion}\\
  (Prop.~\ref{prop:liu-second-order}, Thm.~\ref{thm:iu-second-order})\\[2pt]
  LIU/IU + $L^1$ envelope~\eqref{eq:liu-driven-envelope}--\eqref{eq:transportSecondOrderError}\\
  on $U_T(s,r)$ isolates $\frac{1}{T}\Li_s^\#\dot\rho_s$\\
  with $O(1/T^2)$ remainder
};

\node[s2box, text width=4.55cm, minimum height=2.35cm, anchor=north east] (s2lppl)
  at ($(s2iu.south east)+(0,-1.15)$) {
  \textbf{Static Locality (LPPL)}\\
  (Sec.~\ref{sec:liu-lppl})\\[2pt]
  LIU + Lieb--Robinson $\Rightarrow$\\
  $\|\partial_s\rho_{s,A}\|_1 \le C e^{-d/\xi}$,\\
  $\xi = \mu^{-1} + v/\lambda$
};

\node[psbox, text width=6.15cm, minimum height=2.05cm, anchor=north west] (ps1)
  at ($(s1c.south west)+(0,-2.00)$) {
  \textbf{Reduced Pseudospectrum at $z=0$}\\
  (Eq.~\eqref{eq:ps-threshold-def}, Prop.~\ref{prop:ps-stability})\\[2pt]
  $\varepsilon_0^\star(s):=\|\Li_s^\#|_{\mathcal{T}_0}\|_{\star\to\star}^{-1}$ = dist.\ to singularity\\
  $\varepsilon_0^{(1,\mathrm{sa})}(s)\Leftrightarrow$ GKSL susceptibility (factor $2$)
};

\node[psbox, text width=6.15cm, minimum height=2.05cm, anchor=north east] (ps3)
  at ($(s2lppl.south east)+(0,-2.00)$) {
  \textbf{Many-Body Limit \& Bridge}\\
  (Sec.~\ref{sec:ps-unified})\\[2pt]
  Global $\varepsilon_0^{(1,\mathrm{sa})}\to 0$ as $N\to\infty$ $\Rightarrow$ restrict $\Li_s^\#$:\\
  invariant $V$ ($\Delta_V$), tangent $\dot\rho_s$ (IU/LIU), or $\mathcal{K}$-ULM
};

\path let \p1=(ps1.east), \p2=(ps3.west), \p3=(ps1.north) in
  node[psbox, text width=6.05cm, minimum height=2.05cm, anchor=north] (ps2)
  at ({0.5*(\x1+\x2)}, \y3) {
  \textbf{Non-Normal $O(1/T)$ Adiabatic Theorem}\\
  (Thm.~\ref{thm:ps-non-normal-adiabatic}, from Eq.~\eqref{eq:ad-exact-first-order})\\[2pt]
  $\inf_s\varepsilon_0^{(1,\mathrm{sa})}(s)>0 \Rightarrow \|\sigma_T-\rho_s\|_1 = O(1/T)$\\
  \emph{No DB, no gap, no $c^2$; allows Jordan blocks}
};

\node[font=\small\bfseries, text=blue!55!black] (s1title)
  at ($(s1a.north)+(0,0.55)$) {Scenario 1: KMS Detailed Balance};

\path let \p1=(hklm.west), \p2=(hiu.east), \p3=(hklm.north) in
  node[font=\small\bfseries, text=teal!60!black] (s2title)
  at ({0.5*(\x1+\x2)}, {\y3+0.55cm})
  {Scenario 2: Dynamical Relaxation (No DB, No Gap)};

\path let \p1=(ps1.west), \p2=(ps3.east), \p3=(ps1.north) in
  node[font=\small\bfseries, text=violet!65!black] (pstitle)
  at ({0.5*(\x1+\x2)}, {\y3+0.48cm})
  {Pseudospectral Bridge: Static Stability \& Non-Normal Adiabaticity (Sec.~\ref{sec:ps-unified})};

\begin{scope}[on background layer]
  \draw[draw=blue!35, fill=blue!2, rounded corners=6pt, thick]
    ($(s1a.north west)+(-0.38, 0.98)$) rectangle ($(s1d.south east)+(0.38, -0.38)$);
  \draw[draw=teal!40, fill=teal!2, rounded corners=6pt, thick]
    ($(hklm.north west)+(-0.38, 0.98)$) rectangle ($(s2lppl.south east)+(0.38, -0.38)$);
  \draw[draw=violet!40, fill=violet!2, rounded corners=6pt, thick]
    ($(ps1.north west)+(-0.38, 0.88)$) rectangle ($(ps3.south east)+(0.38, -0.38)$);
\end{scope}

\path let \p1=(s1a.west), \p2=(hiu.east), \p3=(s1a.north) in
  node[common, text width=15.0cm] (top)
  at ({0.5*(\x1+\x2)}, {\y3+2.25cm}) {
    \textbf{Exact Adiabatic Identities}\;
    (Eqs.~\eqref{eq:ad-variation-zeroth}--\eqref{eq:ad-exact-first-order})\\[2pt]
    $\sigma_T(s)-\rho_s = -\int_0^s U_T(s,u)\dot\rho_u\,du
    = \frac{1}{T}\Li_s^\#\dot\rho_s - \frac{1}{T}U_T(s,0)\Li_0^\#\dot\rho_0 + R_T(s)$
  };

\draw[arr] (top.south) -- ++(0,-0.32) -| ($(s1title.north)+(0,0.22)$);
\draw[arr] (top.south) -- ++(0,-0.32) -| ($(s2title.north)+(0,0.22)$);

\draw[arr] (s1a.south) -- node[lbl] {$+\;\Delta_s\ge\Delta_*>0$} (s1b.north);
\draw[arr] (s1b.south) -- ++(0,-0.45) -| node[lbl, pos=0.22, above] {control manifold $\M$} (s1c.north);
\draw[arr] (s1b.south) -- ++(0,-0.45) -| node[lbl, pos=0.22, above] {restrict to $V\ni\dot\rho_s$} (s1d.north);

\draw[imparr] (hrm.west) -- (hklm.east);
\draw[imparr] (hrm.east) -- (huni.west);
\draw[imparr] (huni.east) -- node[lbl, above=3pt, align=center] {Sec.\\[-1pt]\ref{sec:uniformity-comparison}} (hiu.west);

\draw[arr] (hklm.south) -- node[lbl, right=3pt] {$+\;\text{LR}$} (hklm.south |- s2ext.north);

\draw[arr] ([xshift=0.35cm]hiu.south) --
  node[lbl, pos=0.68, left=2pt] {global IU}
  ([xshift=0.35cm]hiu.south |- s2iu.north);

\coordinate (midcor) at ($(s2ext.east)!0.5!(s2iu.west)$);
\coordinate (midrow) at ($(s2ext.south)!0.5!(s2sec.north)$);
\path let \p1=(midcor), \p2=(midrow), \p3=(hiu.south) in
  coordinate (juncTop) at (\x1, {\y3-0.42cm})
  coordinate (juncBot) at (\x1, \y2);

\draw[arr] ([xshift=-0.45cm]hiu.south) -- ++(0,-0.42) -- (juncTop) -- (juncBot) -|
  node[lbl, pos=0.28, above] {$+\;L^1\text{ env.}$} (s2sec.north);
\draw[arr] (juncBot) -|
  node[lbl, pos=0.28, above] {$+\;\text{LR}$} (s2lppl.north);

\draw[bridge] (s1d.east) --
  node[lbl, above=3pt, text width=1.65cm, align=center] {proves~\eqref{eq:transportSecondOrderError}}
  (s2sec.west);

\draw[arr] (ps1.east) -- node[lbl, above=3pt, align=center] {$+\;\text{CPTP}$\\[-1pt]contr.} (ps2.west);
\draw[arr] (ps2.east) -- node[lbl, above=3pt] {$N\to\infty$} (ps3.west);

\coordinate (s1bot) at ($(s1c.south)!0.5!(s1d.south)+(0,-0.38)$);
\coordinate (ps1top) at (s1bot |- {$(ps1.north)+(0,0.88)$});
\draw[psbridge, <->] (s1bot) --
  node[lbl, right=3pt] {KMS--Fisher: $\varepsilon_0^{\mathrm{KMS}}=\Delta_s$; restrict to $V$}
  (ps1top);

\coordinate (s2bot) at ($(s2sec.south)!0.5!(s2lppl.south)+(0,-0.38)$);
\coordinate (ps2top) at (s2bot |- {$(ps3.north)+(0,0.88)$});
\draw[psbridge] (ps2top) --
  node[lbl, left=3pt] {$N\to\infty$ vanishing motivates IU/LIU \& $\mathcal{K}$-ULM}
  (s2bot);

\end{tikzpicture}%
}
\caption{Logical architecture of our results. Starting from the common exact adiabatic identities~\eqref{eq:ad-variation-zeroth}--\eqref{eq:ad-exact-first-order}, Scenario~1 works in the native KMS--Fisher norm to establish exact $O(1/T^2)$ bounds, optimal preparation geodesics, and directional-gap improvements when the global gap closes. Scenario~2 drops detailed balance and spectral gaps entirely, branching from rapid mixing into two strictly weaker dynamical regimes: $\mathcal{K}$-restricted uniform local mixing ($\mathcal{K}$-ULM, allowing arbitrary decay $\phi_A(t)\to 0$ and invariant sectors) for volume-independent extensive-drive tracking, and $\text{Uniformity}\Rightarrow\text{LIU/IU}$ for local-drive global bounds, static locality (LPPL), and $O(1/T^2)$ refinements. The dashed blue bridge highlights that Scenario~1 explicitly verifies the driven-relaxation envelope~\eqref{eq:transportSecondOrderError} required for the $O(1/T^2)$ refinement in Scenario~2. Finally, the bottom pseudospectral bridge (Sec.~\ref{sec:ps-unified}) connects both regimes: in finite dimensions, the reduced pseudogap $\varepsilon_0^{(1,\mathrm{sa})}(s)$ at $z=0$ is equivalent to static GKSL stability and yields a constant-free non-normal $O(1/T)$ adiabatic theorem, while its inevitable vanishing as $N\to\infty$ explains why volume-independent many-body adiabaticity requires restricting $\Li_s^\#$ to an invariant subspace ($\Delta_V$), to the path tangent (IU/LIU), or to local observables in an invariant class ($\mathcal{K}$-ULM).}
\label{fig:overview}
\end{figure*}

\section{Comparison with prior literature}\label{sec:literature-comparison}

Our results sit at the intersection of three active lines of research: open-system adiabatic theorems, many-body stability and mixed-state phases of matter, and geometric optimization of dissipative protocols. Table~\ref{tab:lit-comparison} summarizes the main technical distinctions with the closest prior frameworks, which we detail below.

\begin{table*}[t]
\centering
\caption{Comparison of our results with representative frameworks for open-system adiabatic evolution, many-body stability, and geometric protocol optimization.}
\label{tab:lit-comparison}
\footnotesize
\begin{tabular}{@{}p{3.0cm}p{3.3cm}p{3.4cm}p{3.3cm}p{3.6cm}@{}}
\toprule
\textbf{Work} & \textbf{Core hypotheses} & \textbf{Adiabatic error / scaling} & \textbf{Propagator / locality} & \textbf{Geometry / optimality} \\
\midrule
Avron \emph{et al.}~\cite{AvronFraasGrafGrech2012} &
Contraction semigroup; uniform gap (or qualitative gapless convergence); allows degenerate kernels &
$O(T^{-N})$ (gapped) or $o(1)$ (gapless); unspecified path-dependent constants $C_N$ &
Abstract Banach contraction; no explicit gap or $L^2(\rho_s)$ decay constants &
Adiabatic pumping current; 1D schedule optimization in~\cite{AvronFraasGrafGrech2010} \\
\addlinespace[3pt]
Campos Venuti \emph{et al.}~\cite{CamposVenuti2016} &
Finite-dim Lindbladian; gapped, KMS-normal (Sec.~V), or algebraic crossing $\Delta\sim|s-s^*|^\alpha$ &
Explicit $O(1/T)$: $\Delta_{\min}^{-3}$ (general) or $c^2\Delta_{\min}^{-2}$ (KMS); $O(T^{-1/(1+\alpha)})$ at crossing &
Trace-norm contraction only; carries norm-conversion factor $c^2$ between $L^2(\rho_s)$ and $\|\cdot\|_1$ &
None \\
\addlinespace[3pt]
Rakovszky \emph{et al.}~\cite{rakovszky_defining_2024} &
Local uniformity (neighborhoods of steady states relax exponentially in local observables); allows LRO &
Static perturbation stability (LPPL, smoothness, LRO); no driven $\sigma_T(s)$ adiabatic bound &
Local observables; proven in 1D Stavskaya cellular automaton &
None \\
\addlinespace[3pt]
Albert \emph{et al.}~\cite{Albert2016} &
Gapped Lindbladian with degenerate asymptotic manifold; effective gap $\Delta_{\mathrm{edg}}$ &
Linear-response expansion; no non-asymptotic remainder bound &
Static support-projector decomposition &
Lindbladian QGT $\mathcal{M}_{\alpha\beta}$; vanishes identically for full-rank $\rho_s>0$ \\
\addlinespace[3pt]
Scandi \& Perarnau-Llobet~\cite{ScandiPerarnauLlobet2019,Abiuso2020} &
Thermal detailed-balanced Lindbladians along control manifold $\M$ &
$O(1/T)$ expansion of excess entropy production $\Sigma_{\mathrm{ex}}$ &
Quasi-static linear response &
Thermodynamic metric $\langle X,(-\Li^\#)Y\rangle_{\mathrm{BKM}}$ (1 power of $\Li^\#$; minimizes dissipated work) \\
\addlinespace[3pt]
\textbf{This work: Scenario~1} (Thms.~\ref{thm:db-adiabatic}, \ref{thm:geodesic-optimality}; Sec.~\ref{sec:directional-gap}) &
Primitive KMS detailed balance + gap $\Delta_*$ or directional gap $\Delta_V>0$ (allows closing global gap) &
Explicit $O(1/T)$ and $O(1/T^2)$ ($\|R_T\|_{(s)}\le 2D_*/(T^2\Delta_*)$); exact $D_s$, $h_s\le\lambda_{\max}(M_s)$ &
Native KMS--Fisher contraction $\|U_T(s,r)X\|_{(s)}\le e^{-(T\Delta_*-h_*)(s-r)}\|X\|_{(r)}$ (no $c^2$ factor) &
Response metric $\langle\Li^\#\partial_\mu\rho,\Li^\#\partial_\nu\rho\rangle_{s,F}$ (2 powers of $\Li^\#$; exact $L^1,L^2,\sup$ tracking optimality) \\
\addlinespace[3pt]
\textbf{This work: Scenario~2} (Thm.~\ref{thm:iu-unconditional}, Prop.~\ref{prop:liu-second-order}, Secs.~\ref{sec:uniformity-comparison}--\ref{sec:liu-lppl}) &
IU / LIU (strictly weaker than uniformity); no DB and no spectral gap; $L^1$ envelope~\eqref{eq:liu-driven-envelope} for $O(1/T^2)$ &
Unconditional explicit $O(1/T)$ ($O((\log N)^2/T)$ for local drive); $O(1/T^2)$ under~\eqref{eq:liu-driven-envelope} &
Trace-norm Duhamel bound (global); volume-independent local error + LPPL with $\xi=\mu^{-1}+v/\lambda$ &
Open for non-DB manifolds \\
\bottomrule
\end{tabular}
\end{table*}

\subsection{Open-system adiabatic theorems}

Rigorous formulations of adiabaticity for open quantum dynamics began with weak-coupling linear-response analyses~\cite{DaviesSpohn1978} and Jordan-block decompositions of non-Hermitian master equations~\cite{SarandyLidar2005,SantosSarandy2020}, followed by abstract Banach-space adiabatic theorems for gapped generators~\cite{AbouSalem2007,Joye2007,OreshkovCalsamiglia2010,Schmid2014}. In particular, Avron, Fraas, Graf, and Grech~\cite{AvronFraasGrafGrech2012} established a comprehensive contraction-semigroup expansion to arbitrary order $O(T^{-N})$ for gapped Lindbladians (including degenerate steady-state manifolds and pumping currents), together with a qualitative gapless convergence theorem ($o(1)$ as $T\to\infty$). However, their error bounds involve unspecified path-dependent constants $C_N$ and provide no quantitative convergence rate or system-size scaling in the gapless regime.

The closest finite-dimensional predecessor to our Theorem~\ref{thm:db-adiabatic} is the work of Campos Venuti, Albash, Lidar, and Zanardi~\cite{CamposVenuti2016}. For general gapped Lindbladians, they obtain an explicit $O(1/T)$ trace-norm bound scaling as $\Delta_{\min}^{-3}$, and under KMS detailed balance (exploiting self-adjointness of $\Li_s$ in the KMS $L^2$ inner product) they improve the gap scaling to $O(c^2\Delta_{\min}^{-2})$, where $c$ is a norm-equivalence constant converting between the KMS $L^2$ norm and the trace norm. Our Scenario~1 improves upon~\cite{AvronFraasGrafGrech2012,CamposVenuti2016} in four concrete respects:
\begin{enumerate}
\item \emph{Elimination of norm-conversion constants:} Because~\cite{CamposVenuti2016} combines trace-norm contractivity of $U_T(s,r)$ with the $L^2(\rho_s)$ resolvent bound $\|\Li_s^\#\|=\Delta_s^{-1}$, their KMS bound carries a conversion factor $c^2$ that can grow exponentially with system size (as $\lambda_{\min}(\rho_s)^{-1}$). By staying natively inside the KMS--Fisher norm $\|\cdot\|_{s,F}$ throughout the evolution and invoking $\|X\|_1\le\|X\|_{s,F}$ (with exact unit constant) only at the end, we eliminate $c$ completely. Also for trace-norm bounds, due to the integral in the Drazin inverse, we get $c_{\log}\propto \mathrm{poly}(N)$.
\item \emph{Exact $O(1/T^2)$ remainder via moving-norm contraction:} Using the exact operator bound $h_s\le\lambda_{\max}(M_s)$ (Lemma~\ref{lem:exact-hs}), we prove exponential contraction of the driven propagator in the moving norm, $\|U_T(s,r)X\|_{(s)}\le e^{-(T\Delta_*-h_*)(s-r)}\|X\|_{(r)}$. This upgrades the adiabatic expansion around the exact first-order lag $\frac1T\Li_s^\#\dot\rho_s$ to an explicit $O(1/T^2)$ remainder $\le 2D_*/(T^2\Delta_*)$ for $T\Delta_*\ge 2\max\{h_*,0\}$, while tracking the initial transient $-U_T(s,0)\Li_0^\#\dot\rho_0/T$ explicitly without assuming boundary smoothing $\dot\rho_0=0$.
\item \emph{KMS vs.\ GNS detailed balance:} Unlike noncommutative gradient-flow frameworks that require the strictly stronger GNS detailed-balance condition~\cite{CarlenMaas2017}, our Theorem~\ref{thm:db-adiabatic} requires only KMS detailed balance. This matches the exact symmetry satisfied by modern quasi-local quantum Gibbs samplers~\cite{chen_efficient_2023,Ding_2025,rouze_optimal_2024,rouze_efficient_2025} and physically derived nonsecular master equations~\cite{Scandi_2026}.
\item \emph{Directional gap in ordered phases:} By restricting to the minimal common invariant subspace $V$ containing $\dot\rho_s$ (Sec.~\ref{sec:directional-gap}), we replace the global gap $\Delta_*$ with the directional gap $\Delta_V$. In the ordered mean-field Heisenberg ferromagnet~\cite{basso2026spectralgapdaviesgenerator}, where $\Delta_{\mathrm{global},n}=\Theta(n^{-1})$ while $\Delta_{V_n}=\Theta(1)$, this reduces both the leading error (from $O(n^{3/2}/T)$ to $O(\sqrt{n}/T)$) and the adiabatic threshold (from $T\gg n^2$ to $T\gg n$).
\end{enumerate}

\subsection{Many-body stability, non-normality, and mixed-state phases}

In closed many-body spin systems, quasi-adiabatic continuation~\cite{HastingsWen2005,BachmannMichalakisNachtergaeleSims2012} enables volume-independent local adiabatic theorems~\cite{BachmannDeRoeckFraas2017} despite the orthogonality catastrophe. In open many-body systems, two fundamental obstructions arise: first, the naive dissipative Kato generator is not completely positive; second, without detailed balance, non-normality can trigger the \emph{Liouvillian skin effect}~\cite{MoriShirai2020,Haga2021}, in which an $O(1)$ spectral gap coexists with relaxation times diverging with system size $L$ (whereas detailed balance rules out this phenomenon~\cite{Haga2021}). This dichotomy directly motivates our two-scenario framework: spectral gaps control relaxation under KMS detailed balance (Scenario~1), while non-detailed-balanced many-body dynamics require direct dynamical decay hypotheses (Scenario~2) or control in the pseudospectrum (Sec.~\ref{sec:ps-unified}).

Earlier many-body open-system stability results~\cite{cubitt_stability_2015,lucia_rapid_2015} relied on \emph{rapid mixing} (e.g.\ via modified logarithmic Sobolev inequalities~\cite{kastoryano_quantum_2013,Bardet_2023,Bardet_2024,kochanowski_rapid_2025}) together with open-system Lieb--Robinson bounds~\cite{Poulin_2010,barthel_quasilocality_2012} to prove local perturbations perturb locally (LPPL). However, rapid mixing excludes long-range ordered and symmetry-broken phases. To overcome this limitation, Rakovszky, Gopalakrishnan, and von Keyserlingk~\cite{rakovszky_defining_2024} introduced \emph{local uniformity}, proving steady-state isomorphism, LPPL, smoothness, and robustness of long-range order.

Our Scenario~2 advances this program in three ways:
\begin{enumerate}
\item \emph{Weakening uniformity to infinitesimal uniformity:} Section~\ref{sec:uniformity-comparison} proves that local uniformity along a $C^2$ path (with uniform linearization control~\eqref{eq:linearizationError}) implies LIU with decay rate $\lambda/2$, while LIU is strictly weaker because it constrains only the tangent $\dot\rho_s$. This places LIU at the weakest end of the hierarchy $\text{MLSI}\Rightarrow\text{rapid mixing}\Rightarrow\text{local uniformity}\Rightarrow\text{LIU}$.
\item \emph{Sharper LPPL:} Section~\ref{sec:liu-lppl} shows that LIU combined with an exponential Lieb--Robinson bound already implies LPPL with explicit correlation length $\xi=\mu^{-1}+v/\lambda$, complementing static Gibbs-state stability proofs based on correlation decay~\cite{CapelMoscolariTeufelWessel2025}.
\item \emph{From static stability to dynamical adiabaticity:} Whereas~\cite{rakovszky_defining_2024} studies static fixed-point perturbations, Theorem~\ref{thm:iu-unconditional} proves an \emph{unconditional} $O(1/T)$ adiabatic theorem directly from global IU alone, requiring neither detailed balance, nor a spectral gap, nor a driven-propagator decay assumption, yielding $O((\log N)^2/T)$ global error for local drives. 
\end{enumerate}

Finally, operational classifications of mixed-state phases define phase equivalence via two-way connectivity by fast quasi-local Lindbladians or local channel circuits~\cite{coser_classification_2019,Sang_Renormalization_2024,sang_mixed-state_2025}. In particular, Sang and Hsieh~\cite{Sang_2025} showed that uniformly finite Markov length along a path of states guarantees two-way quasi-local Lindbladian connectivity, while local Markovianity and correlation decay of stationary states have been linked to mixing properties of short- and long-range Lindbladians~\cite{chen_quantum_2025,RosaRuiz2026} (yielding exponential decay in short-range systems and polynomial decay for power-law interactions~\cite{RosaRuiz2026}). Deriving a criterion for a physical parent Lindbladian path $\Li_s$ to preserve finite (or polynomially decaying) Markov length along a driven trajectory is left for future work.

\subsection{Riemannian metrics, thermodynamic length, and optimal protocols}

On the space of mixed states, the Morozova--\v{C}encov--Petz theorem~\cite{Petz1996} classifies infinitely many monotone Riemannian metrics (such as the Bures/QFI metric whose kinematic geodesics have been studied via horizontal lifts~\cite{AlsingCafaroRay2024}), all of which are purely kinematic and blind to the dissipative generator $\Li_s$. In closed unitary systems, geometric optimization of adiabatic error bounds yields the Fubini--Study and quantum adiabatic brachistochrone metrics~\cite{Rezakhani2009,Rezakhani2010}, though rapid phase oscillations prevent exact asymptotic equality with the physical tracking error, while~\cite{AvronFraasGrafGrech2010} optimizes only the 1D time reparametrization along a fixed path under dephasing.

Three prior geometric constructions in open systems are closely related to our response metric $g_{\mu\nu}(\bm{\theta})=\langle\Li(\bm{\theta})^\#\partial_\mu\rho,\Li(\bm{\theta})^\#\partial_\nu\rho\rangle_{\rho,F}$: \emph{Lindbladian quantum geometric tensor}~\cite{Albert2016}, \emph{thermodynamic length}~\cite{SivakCrooks2012,ScandiPerarnauLlobet2019,Abiuso2020} and \emph{noncommutative Wasserstein transport metrics}~\cite{CarlenMaas2017,Wirth2021}.

\subsection{Scope and open directions}

For transparency, several regimes treated in prior works remain open extensions of the present framework. First, Avron \emph{et al.}~\cite{AvronFraasGrafGrech2012}, Campos Venuti \emph{et al.}~\cite{CamposVenuti2016}, Albert \emph{et al.}~\cite{Albert2016}, and Rakovszky \emph{et al.}~\cite{rakovszky_defining_2024} accommodate degenerate steady-state subspaces ($\dim\ker\Li_s>1$), whereas Scenario~1 assumes primitive $\Li_s$ (though finite-size symmetry-broken systems with a closing global gap are handled via $\Delta_V$ in Sec.~\ref{sec:directional-gap}). Second, isolated algebraic gap closings ($\Delta\sim|s-s^*|^\alpha$~\cite{CamposVenuti2016}) and non-semisimple exceptional points~\cite{Schmid2014,Minganti2018} lie outside Scenario~1 (note, however, that Scenario~2 allows Jordan blocks whenever polynomial prefactors $t^k e^{-\Delta_0 t}$ are absorbed into $C_N e^{-\lambda t}$ with $\lambda<\Delta_0$). Third, deriving Markov-length criteria from microscopic mixing assumptions remain natural directions for future work.

\section{Set-up}\label{sec:setup}

Consider a smooth family of Schr\"odinger-picture Lindblad (GKSL) generators $\bm{\theta}\mapsto \Li(\bm{\theta})\in\mathcal{B}(\BH)$ acting on a fixed finite-dimensional Hilbert space $\Hil$, parametrized by a smooth $m$-dimensional real manifold $\M$ of control parameters (with local coordinates $\bm{\theta}=(\theta_1,\dots,\theta_m)\in\R^m$). For instance, $\bm{\theta}$ may tune external fields or couplings in the Hamiltonian of a thermal Lindbladian, the inverse temperature, or continuously varying jump operators. Unless otherwise stated, we assume that each $\Li(\bm{\theta})$ is \emph{primitive}, meaning that it admits a unique faithful stationary state $\rho(\bm{\theta})>0$ (\mbox{$\Li(\bm{\theta})\rho(\bm{\theta})=0$}) to which every initial state converges under $e^{t\Li(\bm{\theta})}$ as $t\to\infty$.

An adiabatic protocol is specified by a smooth path $\gamma:[0,1]\to\M$, $s\mapsto\bm{\theta}(s)$, traversed over a total duration $T>0$. In physical time $t\in[0,T]$, the system evolves under the time-dependent Lindbladian
\[
\Li_T(t):=\Li(\bm{\theta}(t/T))\in\mathcal{B}(\BH), \qquad t\in[0,T].
\]
Introducing the $T$-independent rescaled (slow) time $s:=t/T\in[0,1]$, we define the rescaled generator and instantaneous stationary state along the path by
\[
\Li_s:=\Li(s):=\Li_T(sT)=\Li(\bm{\theta}(s)), \qquad \rho_s:=\rho(\bm{\theta}(s)),
\]
so that $s\mapsto\Li_s$ connects the initial generator $\Li_0$ (with steady state $\rho_0$) to the final generator $\Li_1$ (with steady state $\rho_1$) independently of $T$. Throughout, an overdot denotes differentiation with respect to $s$, e.g.\ $\dot\rho_s:=\partial_s\rho_s$.

Initializing the system in $\rho_0$, the physical-time state $\tilde\sigma_T(t)$ solves $\partial_t\tilde\sigma_T(t)=\Li_T(t)\tilde\sigma_T(t)$ with $\tilde\sigma_T(0)=\rho_0$. In slow time, the driven state $\sigma_T(s):=\tilde\sigma_T(sT)$ obeys $\partial_s\sigma_T(s)=T\Li_s\sigma_T(s)$, or formally
\[
\sigma_T(s)=\mathcal{T}\exp\!\left(T\int_0^s \Li_u\,du\right)\rho_0,
\]
where $\mathcal{T}$ denotes time ordering. An adiabatic theorem quantifies, as a function of $T$, the tracking error between the driven state $\sigma_T(s)$ and the ideal instantaneous steady state $\rho_s$ (for example, in trace norm $\|\sigma_T(s)-\rho_s\|_1$ or on local observables).

The adiabatic limit is $T\to\infty$. Let $s\mapsto(\Li_s,\rho_s)$, $s\in[0,1]$, be a $C^2$ path on a fixed finite-dimensional Hilbert space $\Hil$ (with $C^1$ regularity sufficing for the unconditional infinitesimal-uniformity bound in Theorem~\ref{thm:iu-unconditional}). Whenever we consider the detailed-balance setting, we assume that $\Li_s$ is primitive with unique faithful stationary state $\rho_s>0$ (\mbox{$\Li_s(\rho_s)=0$}) and satisfies KMS detailed balance:
\begin{equation}
\Li_s J_{\rho_s}=J_{\rho_s}\Li_s^*,
\qquad J_{\rho_s}(A)=\rho_s^{1/2}A\rho_s^{1/2},
\label{eq:ad-kms-symmetry}
\end{equation}
where $\Li_s^*$ denotes the Hilbert--Schmidt adjoint (the Heisenberg-picture generator).

Define the KMS--Fisher inner product and its associated norm by
\begin{align}
\langle X,Y\rangle_{s,F}
&:=\Tr\!\left[X^\dagger\rho_s^{-1/2}Y\rho_s^{-1/2}\right],
\label{eq:ad-fisher-definition}\\
\F_s(X)&:=\langle X,X\rangle_{s,F}, \notag\\
\|X\|_{s,F}
&:=\sqrt{\F_s(X)}
=\|\rho_s^{-1/4}X\rho_s^{-1/4}\|_2. \notag
\end{align}
For differences of states, $\F_s$ is the quadratic form of the $\chi^2_{1/2}$ divergence. By Schatten--H\"older,
\begin{equation}
\|X\|_1
\le \|\rho_s^{1/4}\|_4^2\,\|\rho_s^{-1/4}X\rho_s^{-1/4}\|_2
=\|X\|_{s,F}.
\label{eq:ad-trace-fisher}
\end{equation}
Notice that $\langle\rho_s,X\rangle_{s,F}=\Tr(X)$ and $\|\rho_s\|_{s,F}=1$, so $P_s(X):=\rho_s\Tr(X)$ is the orthogonal projection onto $\mathrm{span}\{\rho_s\}$ in $\langle\cdot,\cdot\rangle_{s,F}$, and its orthogonal complement is the fixed traceless subspace $\mathcal{T}_0:=\{X\in\BH:\Tr X=0\}$.

To track the variation of the metric along the path, define the maximal logarithmic rate of increase of the KMS--Fisher norm on traceless operators:
\begin{equation}
h_s:=\sup_{\substack{X\ne 0\\\Tr X=0}}
\frac{\partial_s\langle X,X\rangle_{s,F}}{2\langle X,X\rangle_{s,F}},
\qquad h_*:=\sup_{s\in[0,1]} h_s,
\label{eq:ad-h-definition}
\end{equation}
where $X$ is held fixed in the derivative. The following lemma gives an exact operator representation and explicit upper bound for $h_s$.

\begin{lem}[Exact control of $h_s$]\label{lem:exact-hs}
For every $s\in[0,1]$, define the Hermitian operator
\begin{equation}
M_s:=\rho_s^{1/4}\bigl(\partial_s\rho_s^{-1/2}\bigr)\rho_s^{1/4}
=-\rho_s^{-1/4}\bigl(\partial_s\rho_s^{1/2}\bigr)\rho_s^{-1/4}.
\label{eq:ad-M-operator}
\end{equation}
Then, for every operator $X\in\BH$ with $Y:=\rho_s^{-1/4}X\rho_s^{-1/4}$,
\[
\partial_s\|X\|_{s,F}^2
=\Tr\!\left[(Y^\dagger Y+YY^\dagger)M_s\right],
\]
and consequently
\begin{equation}
h_s\le \sup_{X\ne 0}\frac{\partial_s\|X\|_{s,F}^2}{2\|X\|_{s,F}^2}
=\lambda_{\max}(M_s)\le \|M_s\|_\infty.
\label{eq:ad-h-bound}
\end{equation}
Moreover, if $\rho_s=e^{-K_s}/Z_s$ is a smooth family of Gibbs states with $K_s=K_s^\dagger$ and $Z_s=\Tr(e^{-K_s})$, then
\begin{equation}
M_s=\int_{-1/4}^{1/4}\rho_s^{-\tau}\!\left(\dot K_s-\langle\dot K_s\rangle_{\rho_s}\id\right)\!\rho_s^{\tau}\,d\tau,
\label{eq:ad-M-gibbs}
\end{equation}
which reduces to $M_s=\frac12(\dot K_s-\langle\dot K_s\rangle_{\rho_s}\id)$ whenever $[K_s,\dot K_s]=0$.
\end{lem}

\begin{proof}
The second equality in~\eqref{eq:ad-M-operator} follows from differentiating $\rho_s^{1/2}\rho_s^{-1/2}=\id$, which gives $\partial_s(\rho_s^{-1/2})=-\rho_s^{-1/2}(\partial_s\rho_s^{1/2})\rho_s^{-1/2}$. For any fixed $X\in\BH$, substitute $X=\rho_s^{1/4}Y\rho_s^{1/4}$ into
\[
\begin{aligned}
\partial_s\langle X,X\rangle_{s,F}
&=\Tr\!\Big[X^\dagger(\partial_s\rho_s^{-1/2})X\rho_s^{-1/2}\\
&\qquad+X^\dagger\rho_s^{-1/2}X(\partial_s\rho_s^{-1/2})\Big].
\end{aligned}
\]
By cyclicity of the trace, the two terms equal $\Tr[YY^\dagger M_s]$ and $\Tr[Y^\dagger Y M_s]$, respectively. Since $Y^\dagger Y\ge 0$, $YY^\dagger\ge 0$, and $\Tr(Y^\dagger Y)=\Tr(YY^\dagger)=\|Y\|_2^2=\|X\|_{s,F}^2$, we obtain
\begin{multline}
\frac{\partial_s\|X\|_{s,F}^2}{2\|X\|_{s,F}^2}
=\frac{\Tr\!\left[\frac12(Y^\dagger Y+YY^\dagger)M_s\right]}{\Tr[Y^\dagger Y]}\\
=\Tr(\tilde{Y} M_s)\le \lambda_{\max}(M_s)\leq \normm{M_s}{\infty},
\end{multline}
where
\[
\tilde{Y}:=\frac12 \dfrac{Y^\dagger Y+ YY^\dagger}{\Tr[Y^\dagger Y]},\quad \Tr(\tilde{Y})=1, \, \tilde{Y}\geq 0,
\]
is a density matrix, with equality attained at $Y=\ket{v}\bra{v}$ for a normalized eigenvector $\ket{v}$ of $M_s$ with eigenvalue $\lambda_{\max}(M_s)$. Restricting to $\Tr X=0$ yields~\eqref{eq:ad-h-bound}.

For $\rho_s=e^{-K_s}/Z_s$, write $\rho_s^{-1/2}=Z_s^{1/2}e^{K_s/2}$ and use $\dot Z_s/Z_s=-\langle\dot K_s\rangle_{\rho_s}$ together with Duhamel's formula:
\[
\begin{aligned}
\partial_s(\rho_s^{-1/2})
&=-\frac12\langle\dot K_s\rangle_{\rho_s}\rho_s^{-1/2}\\
&\quad+Z_s^{1/2}\int_0^{1/2}e^{uK_s}\dot K_s e^{(1/2-u)K_s}\,du.
\end{aligned}
\]
Multiplying on the left and right by $\rho_s^{1/4}=Z_s^{-1/4}e^{-K_s/4}$ and shifting $\tau=u-\frac14\in[-\frac14,\frac14]$ yields~\eqref{eq:ad-M-gibbs}.
\end{proof}

Equation~\eqref{eq:ad-kms-symmetry} makes $\Li_s$ self-adjoint with respect to $\langle\cdot,\cdot\rangle_{s,F}$. Assuming its spectral gap obeys $\Delta_s\ge \Delta_*>0$, we have on all traceless operators (\mbox{$\Tr X=0$})
\begin{equation}
-\langle X,\Li_s X\rangle_{s,F}\ge \Delta_s\|X\|_{s,F}^2.
\label{eq:ad-coercivity}
\end{equation}
Thus $\Delta_s$ is the spectral gap of $-\Li_s$, and the squared KMS--Fisher norm decays at rate $2\Delta_s$ under the frozen semigroup $e^{t\Li_s}$.

For any primitive Lindbladian $\Li_s$ (not necessarily detailed-balanced), the reduced (Drazin) inverse $\Li_s^\#$ is uniquely characterized by
\begin{equation}
\begin{gathered}
\Li_s\Li_s^\#=\Li_s^\#\Li_s=\Id-P_s,\\
P_s\Li_s^\#=\Li_s^\#P_s=0.
\end{gathered}
\label{eq:ad-reduced-inverse}
\end{equation}
In particular, $\Li_s^\#$ is the inverse of $\Li_s$ on $\mathcal{T}_0$, and $s\mapsto \Li_s^\#=(\Li_s+P_s)^{-1}-P_s$ inherits the smoothness of $s\mapsto\Li_s$.

\section{Adiabatic expansion}\label{sec:adiabatic-expansion}

In slow time $s\in[0,1]$, the driven state $\sigma_T(s)$ satisfies
\begin{equation}
\begin{gathered}
\partial_s\sigma_T(s)=T\Li_s\sigma_T(s),
\qquad \sigma_T(0)=\rho_0,\\
\Delta\sigma_T(s):=\sigma_T(s)-\rho_s.
\end{gathered}
\label{eq:ad-evolution}
\end{equation}
Since $\Li_s(\rho_s)=0$, the tracking error obeys the exact equation
\begin{equation}
\partial_s\Delta\sigma_T(s)=T\Li_s\Delta\sigma_T(s)-\dot\rho_s,
\qquad \Delta\sigma_T(0)=0.
\label{eq:ad-error-equation}
\end{equation}
Let $U_T(s,u)$ ($0\le u\le s\le 1$) denote the CPTP propagator defined by
\begin{equation}
\partial_s U_T(s,u)=T\Li_s U_T(s,u),
\qquad U_T(u,u)=\Id.
\label{eq:ad-propagator}
\end{equation}
Variation of constants applied directly to~\eqref{eq:ad-error-equation} yields the zeroth-order exact representation
\begin{equation}
\sigma_T(s)-\rho_s=-\int_0^s U_T(s,u)\dot\rho_u\,du.
\label{eq:ad-variation-zeroth}
\end{equation}

When $\Li_s^\#$ exists and $s\mapsto(\Li_s,\rho_s)$ is $C^2$, using~\eqref{eq:ad-error-equation} and $\Li_s\Li_s^\#\dot\rho_s=\dot\rho_s$ we compute
\begin{equation}
\left[\partial_s-T\Li_s\right]\!\left(\Delta\sigma_T(s)-\frac1T\Li_s^\#\dot\rho_s\right)
=-\frac1T\partial_s(\Li_s^\#\dot\rho_s),
\label{eq:ad-corrected-equation}
\end{equation}
with initial value $-T^{-1}\Li_0^\#\dot\rho_0$ at $s=0$. Variation of constants then yields the exact first-order adiabatic identity
\begin{equation}
\begin{aligned}
\sigma_T(s)-\rho_s
&=\frac1T\Li_s^\#\dot\rho_s
-\frac1T U_T(s,0)\Li_0^\#\dot\rho_0
+R_T(s),\\
R_T(s)
&:=-\frac1T\int_0^s U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)\,dr.
\end{aligned}
\label{eq:ad-exact-first-order}
\end{equation}

\section{Detailed balance with spectral gap}\label{sec:db}

We now specialize to a $C^2$ path $s\mapsto\Li_s$, $s\in[0,1]$, of finite-dimensional primitive Lindbladians with faithful stationary states $\rho_s>0$ satisfying KMS detailed balance~\eqref{eq:ad-kms-symmetry} and spectral gaps $\Delta_s>0$. For brevity, we write $\langle X,Y\rangle_{(s)}:=\langle X,Y\rangle_{s,F}$ and $\|X\|_{(s)}:=\|X\|_{s,F}$, and denote by $\|\cdot\|_{(s)\to(s)}$ the induced operator norm with respect to $\|\cdot\|_{(s)}$. A parenthesized subscript always refers to a point of the path, e.g.\ $\|\cdot\|_{(0)}$ and $\|\cdot\|_{(1)}$ are the KMS--Fisher norms at $s=0$ and $s=1$, whereas unparenthesized subscripts denote Schatten norms, e.g.\ $\|\cdot\|_1$ (trace norm) and $\|\cdot\|_\infty$ (operator norm).

Differentiating $\Li_s(\rho_s)=0$ gives
\[
\dot\rho_s=-\Li_s^\#\dot\Li_s(\rho_s),
\qquad
\Li_s^\#\dot\rho_s=-(\Li_s^\#)^2\dot\Li_s(\rho_s).
\]
By KMS detailed balance and~\eqref{eq:ad-coercivity}, $\|\Li_s^\#|_{\mathcal{T}_0}\|_{(s)\to(s)}\le\Delta_s^{-1}$. Defining the \emph{response metric}
\[
g_s(X,Y):=\langle \Li_s^\# X,\Li_s^\# Y\rangle_{(s)},
\]
we obtain the explicit leading-order bound
\[
\boxed{
\sqrt{g_s(\dot\rho_s,\dot\rho_s)}
=\|\Li_s^\#\dot\rho_s\|_{(s)}
\le \frac{\|\dot\rho_s\|_{(s)}}{\Delta_s}
\le \frac{\|\dot\Li_s(\rho_s)\|_{(s)}}{\Delta_s^2}.
}
\]

\begin{thm}[Exact adiabatic bounds under KMS detailed balance]\label{thm:db-adiabatic}
Define
\begin{equation}
D_s:=\frac{\|\ddot\Li_s(\rho_s)\|_{(s)}}{\Delta_s^2}
+\frac{3\,\bigl\|\dot\Li_s|_{\mathcal{T}_0}\bigr\|_{(s)\to(s)}\,\|\dot\Li_s(\rho_s)\|_{(s)}}{\Delta_s^3},
\label{eq:db-Ds}
\end{equation}
and set $\Delta_*:=\inf_{s\in[0,1]}\Delta_s>0$, $h_*:=\sup_{s\in[0,1]}h_s$ (with $h_s\le\lambda_{\max}(M_s)$ by Lemma~\ref{lem:exact-hs}), and $D_*:=\sup_{s\in[0,1]}D_s$.
\begin{enumerate}
\item For every $T>0$ and $s\in[0,1]$,
\begin{equation}
\boxed{
\begin{aligned}
\|\sigma_T(s)-\rho_s\|_1
\le \frac1T\bigg[
&\frac{\|\dot\Li_s(\rho_s)\|_{(s)}}{\Delta_s^2}
+\frac{\|\dot\Li_0(\rho_0)\|_{(0)}}{\Delta_0^2}\\
&+\int_0^s D_r\,dr
\bigg].
\end{aligned}
}
\label{eq:db-first-order-bound}
\end{equation}
\item Whenever $T\Delta_*>h_*$, the remainder $R_T(s)$ in~\eqref{eq:ad-exact-first-order} obeys
\begin{equation}
\boxed{
\|R_T(s)\|_1\le \|R_T(s)\|_{(s)}
\le \frac{D_*}{T}\,\frac{1-e^{-(T\Delta_*-h_*)s}}{T\Delta_*-h_*},
}
\label{eq:db-second-order-bound}
\end{equation}
and the initial transient obeys
\[
\begin{aligned}
\normm{\frac1T U_T(s,0)\Li_0^\#\dot\rho_0}{1}
&\le \normm{\frac1T U_T(s,0)\Li_0^\#\dot\rho_0}{(s)}\\
&\le \frac{e^{-(T\Delta_*-h_*)s}}{T}\|\Li_0^\#\dot\rho_0\|_{(0)}.
\end{aligned}
\]
In particular, if $T\Delta_*\ge 2\max\{h_*,0\}$ and $T>0$, then for all $s\in[0,1]$,
\[
\boxed{
\begin{aligned}
&\normm{\sigma_T(s)-\rho_s-\frac{\Li_s^\#\dot\rho_s-U_T(s,0)\Li_0^\#\dot\rho_0}{T}}{1}\\
&\qquad\le \|R_T(s)\|_{(s)}
\le \frac{2D_*}{T^2\Delta_*},
\end{aligned}
}
\]
where the transient term $-U_T(s,0)\Li_0^\#\dot\rho_0/T$ vanishes whenever $\dot\rho_0=0$.
\end{enumerate}
\end{thm}

\begin{proof}
Differentiating $\Li_s(\rho_s)=0$ twice and $\Li_s(\Li_s^\#\dot\rho_s)=\dot\rho_s$ once, and noting that $\Tr(\ddot\rho_s)=\Tr(\partial_s(\Li_s^\#\dot\rho_s))=0$, we obtain
\[
\begin{aligned}
\ddot\rho_s&=-\Li_s^\#\bigl[\ddot\Li_s(\rho_s)+2\dot\Li_s(\dot\rho_s)\bigr],\\
\partial_s(\Li_s^\#\dot\rho_s)
&=\Li_s^\#\bigl[\ddot\rho_s-\dot\Li_s(\Li_s^\#\dot\rho_s)\bigr]\\
&=-(\Li_s^\#)^2\ddot\Li_s(\rho_s)-2(\Li_s^\#)^2\dot\Li_s(\dot\rho_s)\\
&\quad-\Li_s^\#\dot\Li_s(\Li_s^\#\dot\rho_s).
\end{aligned}
\]
Since both $\dot\rho_s$ and $\Li_s^\#\dot\rho_s$ are traceless, applying $\|\Li_s^\#|_{\mathcal{T}_0}\|_{(s)\to(s)}\le\Delta_s^{-1}$ yields
\[
\begin{aligned}
\bigl\|\partial_s(\Li_s^\#\dot\rho_s)\bigr\|_{(s)}
&\le \frac{\|\ddot\Li_s(\rho_s)\|_{(s)}}{\Delta_s^2}\\
&\quad+\frac{2\bigl\|\dot\Li_s|_{\mathcal{T}_0}\bigr\|_{(s)\to(s)}\|\dot\rho_s\|_{(s)}}{\Delta_s^2}\\
&\quad+\frac{\bigl\|\dot\Li_s|_{\mathcal{T}_0}\bigr\|_{(s)\to(s)}\|\Li_s^\#\dot\rho_s\|_{(s)}}{\Delta_s}\\
&\le D_s.
\end{aligned}
\]
Item~1 now follows immediately from~\eqref{eq:ad-exact-first-order}, trace-norm contractivity of $U_T(s,r)$, and $\|X\|_1\le\|X\|_{(s)}$.

For Item~2, let $X$ be traceless and set $Y_s:=U_T(s,r)X$ ($s\ge r$), which remains traceless. Differentiating $\|Y_s\|_{(s)}^2$ and applying~\eqref{eq:ad-coercivity} and~\eqref{eq:ad-h-definition} gives
\[
\begin{aligned}
\frac{d}{ds}\|Y_s\|_{(s)}^2
&=2\operatorname{Re}\langle Y_s,T\Li_s Y_s\rangle_{(s)}+(\partial_s\langle\cdot,\cdot\rangle_{(s)})(Y_s,Y_s)\\
&\le -2(T\Delta_s-h_s)\|Y_s\|_{(s)}^2.
\end{aligned}
\]
By Gr\"onwall's inequality,
\begin{equation}
\begin{aligned}
\|U_T(s,r)X\|_{(s)}
&\le e^{-\int_r^s(T\Delta_u-h_u)\,du}\,\|X\|_{(r)}\\
&\le e^{-(T\Delta_*-h_*)(s-r)}\|X\|_{(r)}.
\end{aligned}
\label{eq:fisherNormEvolution}
\end{equation}
Applying~\eqref{eq:fisherNormEvolution} to $X=\Li_0^\#\dot\rho_0$ and to $X=\partial_r(\Li_r^\#\dot\rho_r)$ in~\eqref{eq:ad-exact-first-order}, and using $\|R_T(s)\|_1\le\|R_T(s)\|_{(s)}$, yields~\eqref{eq:db-second-order-bound}. Finally, $T\Delta_*\ge 2\max\{h_*,0\}$ implies $T\Delta_*-h_*\ge \frac12 T\Delta_*$, giving $\|R_T(s)\|_{(s)}\le \frac{2D_*}{T^2\Delta_*}$.
\end{proof}

Note that when $T\Delta_*\ge 2\max\{h_*,0\}$,~\eqref{eq:fisherNormEvolution} implies
\begin{equation}
\normm{U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)}{1}
\le D_*\,e^{-\Delta_* T(s-r)/2}.
\label{eq:dbDrivenRelaxation}
\end{equation}

\begin{remark}[Why the remainder scales as $O(1/T)$ in Item~1 \eqref{eq:db-first-order-bound} vs.\ $O(1/T^2)$ in Item~2 \eqref{eq:db-second-order-bound}]\label{rem:db-remainder-scaling}
Both items of Theorem~\ref{thm:db-adiabatic} bound the exact first-order identity~\eqref{eq:ad-exact-first-order}, in which the remainder
\[
R_T(s)=-\frac1T\int_0^s U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)\,dr
\]
carries only a single explicit prefactor $1/T$, while both the integrand $\partial_r(\Li_r^\#\dot\rho_r)$ and the integration interval $[0,s]$ are independent of $T$. The contrast between~\eqref{eq:db-first-order-bound} and~\eqref{eq:db-second-order-bound} reflects how much dynamical information about $U_T(s,r)$ is retained:
\begin{enumerate}
\item \emph{Unconditional $O(1/T)$ bound (Item~1):} Using only CPTP trace-norm contractivity $\|U_T(s,r)\|_{1\to 1}\le 1$ discards the dissipative decay of $U_T(s,r)$, treating perturbations injected at time $r$ as if they accumulated over the entire interval $[0,s]$. This conservatively bounds $\|R_T(s)\|_1$ by $\frac1T\int_0^s D_r\,dr=O(1/T)$, which is already sufficient for an unconditional $O(1/T)$ adiabatic estimate valid for all $T>0$ without any threshold relating $T\Delta_*$ to $h_*$.
\item \emph{Asymptotic $O(1/T^2)$ upgrade (Item~2):} Once $T\Delta_*>h_*$, the moving-norm contraction~\eqref{eq:fisherNormEvolution} ensures that $U_T(s,r)$ exponentially damps traceless perturbations on the rescaled memory window $s-r\sim (T\Delta_*-h_*)^{-1}$. Integrating this exponential kernel supplies the second factor of $1/T$, upgrading $R_T(s)$ to $O(1/T^2)$.
\item \emph{Comparison with a second integration by parts:} If the path is $C^3$, one can alternatively upgrade $\|R_T(s)\|_1$ to $O(1/T^2)$ for all $T>0$ (without assuming $T\Delta_*>h_*$) by integrating by parts a second time. Setting $Y_r:=\partial_r(\Li_r^\#\dot\rho_r)$ (so that $\Tr Y_r=0$ and $Y_r=\Li_r\Li_r^\# Y_r$) and using $\partial_r U_T(s,r)=-T\,U_T(s,r)\Li_r$ yields
\begin{align}
R_T(s)=\frac{1}{T^2}\!&\left[\Li_s^\# Y_s  -U_T(s,0)\Li_0^\# Y_0\right. \\
&\left.-\int_0^s U_T(s,r)\,\partial_r(\Li_r^\# Y_r)\,dr\right],
\end{align}
whose trace norm is $O(1/T^2)$ by CPTP contractivity alone. Item~2 is nevertheless strictly preferable here: it requires only $C^2$ regularity, controls $R_T(s)$ in the stronger moving KMS--Fisher norm $\|\cdot\|_{(s)}$ needed for the exact asymptotic limits in Theorem~\ref{thm:geodesic-optimality}, and exponentially suppresses the $O(1/T)$ initial transient when $\dot\rho_0\ne 0$ (which higher-order integration by parts alone cannot remove).
\end{enumerate}
\end{remark}
\subsection{Optimal preparation and geodesic protocols}

Consider a smooth manifold $\M$ of control parameters $\bm{\theta}\in\M$ parametrizing primitive KMS-detailed-balanced Lindbladians $\Li(\bm{\theta})$ with stationary states $\rho(\bm{\theta})>0$. The response metric on $\M$ is the pullback bilinear form
\[
g_{\mu\nu}(\bm{\theta})
:=\bigl\langle \Li(\bm{\theta})^\#\partial_\mu\rho(\bm{\theta}),\,
\Li(\bm{\theta})^\#\partial_\nu\rho(\bm{\theta})\bigr\rangle_{\rho(\bm{\theta}),F}.
\]
(Note that unlike the BKM thermodynamic-length metric $\langle X,(-\Li^\#)Y\rangle_{\mathrm{BKM}}$, $g$ carries two powers of $\Li^\#$ and depends on both the state and the generator.) For any $C^2$ path $\gamma:s\in[0,1]\mapsto\bm{\theta}(s)$ connecting fixed endpoints $\bm{\theta}_0$ and $\bm{\theta}_1$, define its response length and action by
\[
\ell(\gamma):=\int_0^1\sqrt{g_s(\dot\rho_s,\dot\rho_s)}\,ds,
\qquad
\mathcal{E}(\gamma):=\int_0^1 g_s(\dot\rho_s,\dot\rho_s)\,ds,
\]
and let $d_g(\bm{\theta}_0,\bm{\theta}_1):=\inf_\gamma\ell(\gamma)$ denote the induced geodesic distance.

\begin{thm}[Geodesic optimality of adiabatic preparation]\label{thm:geodesic-optimality}
Let $\gamma$ be a $C^2$ path in $\M$ from $\bm{\theta}_0$ to $\bm{\theta}_1$ with $\Delta_*>0$. Then, without assuming $\dot\rho_0=0$, the driven evolution satisfies the exact adiabatic limits
\begin{equation}
\begin{aligned}
\lim_{T\to\infty} T\int_0^1 \|\sigma_T(s)-\rho_s\|_{s,F}\,ds
&=\ell(\gamma),\\
\lim_{T\to\infty} T^2\int_0^1 \|\sigma_T(s)-\rho_s\|_{s,F}^2\,ds
&=\mathcal{E}(\gamma),\\
\lim_{T\to\infty} T\sup_{s\in[\delta,1]}\|\sigma_T(s)-\rho_s\|_{s,F}
&=\sup_{s\in[\delta,1]}\sqrt{g_s(\dot\rho_s,\dot\rho_s)}
\end{aligned}
\label{eq:db-geodesic-limits}
\end{equation}
for every $\delta\in(0,1)$ (and for $\delta=0$ whenever $\dot\rho_0=0$). Consequently,
\[
\begin{gathered}
\mathcal{E}(\gamma)\ge \ell(\gamma)^2\ge d_g(\bm{\theta}_0,\bm{\theta}_1)^2,\\
\sup_{s\in[0,1]}\sqrt{g_s(\dot\rho_s,\dot\rho_s)}\ge \ell(\gamma)\ge d_g(\bm{\theta}_0,\bm{\theta}_1),
\end{gathered}
\]
with equality in both inequalities if and only if $\gamma$ is a constant-speed minimizing geodesic of $g$ connecting $\bm{\theta}_0$ to $\bm{\theta}_1$.
\end{thm}

\begin{proof}
For $T$ large enough that $T\Delta_*\ge 2\max\{h_*,0\}$, Theorem~\ref{thm:db-adiabatic} and the reverse triangle inequality applied to~\eqref{eq:ad-exact-first-order} give, for every $s\in[0,1]$,
\[
\abs{T\|\sigma_T(s)-\rho_s\|_{(s)}-\sqrt{g_s(\dot\rho_s,\dot\rho_s)}}
\le \eta_T(s),
\]
where
\[
\eta_T(s):=e^{-T\Delta_* s/2}\|\Li_0^\#\dot\rho_0\|_{(0)}+\frac{2D_*}{T\Delta_*}.
\]
Note that $\int_0^1\eta_T(s)\,ds\le \frac{2}{T\Delta_*}(\|\Li_0^\#\dot\rho_0\|_{(0)}+D_*)=O(T^{-1})$ and $\int_0^1\eta_T(s)^2\,ds\le \frac{2\|\Li_0^\#\dot\rho_0\|_{(0)}^2}{T\Delta_*}+\frac{8D_*^2}{T^2\Delta_*^2}=O(T^{-1})$.

Integrating $|T\|\sigma_T(s)-\rho_s\|_{(s)}-\sqrt{g_s(\dot\rho_s,\dot\rho_s)}|\le\eta_T(s)$ over $s\in[0,1]$ yields the first limit in~\eqref{eq:db-geodesic-limits}. Setting $a_T(s):=T\|\sigma_T(s)-\rho_s\|_{(s)}$ and $b(s):=\sqrt{g_s(\dot\rho_s,\dot\rho_s)}$, we have
\[
\abs{a_T(s)^2-b(s)^2}\le \eta_T(s)\bigl(2b(s)+\eta_T(s)\bigr),
\]
whose integral over $[0,1]$ is $O(T^{-1})$, establishing the second limit. For any fixed $\delta\in(0,1)$, $\sup_{s\in[\delta,1]}\eta_T(s)\le e^{-T\Delta_*\delta/2}\|\Li_0^\#\dot\rho_0\|_{(0)}+\frac{2D_*}{T\Delta_*}\to 0$ as $T\to\infty$ (and for $\delta=0$ when $\dot\rho_0=0$, $\eta_T(s)=\frac{2D_*}{T\Delta_*}\to 0$), giving the third limit.

Finally, Cauchy--Schwarz implies $\mathcal{E}(\gamma)\ge\ell(\gamma)^2$, and trivially $\sup_{s\in[0,1]}\sqrt{g_s(\dot\rho_s,\dot\rho_s)}\ge\int_0^1\sqrt{g_s(\dot\rho_s,\dot\rho_s)}\,ds=\ell(\gamma)$, with equality in either bound if and only if $\sqrt{g_s(\dot\rho_s,\dot\rho_s)}$ is constant along $s\in[0,1]$. Minimizing $\ell(\gamma)$ over paths from $\bm{\theta}_0$ to $\bm{\theta}_1$ selects the constant-speed minimizing geodesics of $g$.
\end{proof}

In particular, Theorem~\ref{thm:geodesic-optimality} implies that the minimal total time required to maintain asymptotic tracking accuracy $\|\sigma_T(s)-\rho_s\|_{s,F}\le\epsilon$ uniformly along the sweep (past the $O(T^{-1}\log T)$ initial transient layer) is $T_{\min}\simeq d_g(\bm{\theta}_0,\bm{\theta}_1)/\epsilon$, uniquely achieved by a constant-speed minimizing geodesic.

\subsubsection{Optimal state preparation velocity}

Even when the geometric path $\tilde\gamma:u\in[0,1]\mapsto\bm{\theta}(u)\in\M$ is fixed by experimental or control constraints, choosing a nonuniform traversal schedule $s\in[0,1]\mapsto u(s)\in[0,1]$ instead of the constant-parameter-speed protocol $u(s)=s$ (i.e.\ $u=t/T$) can substantially reduce the adiabatic tracking error. Intuitively, the protocol should slow down across regions where the stationary state is sensitive or the dissipative gap is small, and accelerate across well-gapped, insensitive regions. Theorem~\ref{thm:geodesic-optimality} makes this precise: the unique schedule minimizing both the root-mean-square and the peak tracking error is the constant-speed parametrization with respect to arc length in the response metric $g$.

Assume $\tilde\gamma$ is regular, meaning $\tilde\rho_u':=\partial_u\rho(\bm{\theta}(u))\ne 0$ for all $u\in[0,1]$, and define its response speed and cumulative arc length by
\begin{align}
v(u):=\sqrt{g_{\tilde\gamma(u)}(\tilde\rho_u',\tilde\rho_u')}
&=\normm{\tilde\Li_u^\#\tilde\rho_u'}{\tilde\rho_u,F}, \notag\\
L(u)&:=\int_0^u v(\tau)\,d\tau,
\label{eq:response-arclength}
\end{align}
with $\ell(\tilde\gamma)=L(1)$. Because $\tilde\Li_u^\#$ is injective on $\mathcal{T}_0$ and $\tilde\rho_u'\ne 0$, we have $v(u)>0$ on $[0,1]$; since $u\mapsto\tilde\Li_u^\#,\tilde\rho_u^{-1/2}$ are $C^2$ and $\tilde\rho_u'$ is $C^1$, it follows that $v\in C^1([0,1])$, so $L:[0,1]\to[0,\ell(\tilde\gamma)]$ is a $C^2$ diffeomorphism.

For any nondecreasing $C^2$ schedule $u:[0,1]\to[0,1]$ with $u(0)=0$ and $u(1)=1$, the reparametrized path $\gamma(s):=\tilde\gamma(u(s))$ is $C^2$ and obeys $\sqrt{g_s(\dot\rho_s,\dot\rho_s)}=\dot u(s)\,v(u(s))$. Thus the asymptotic $L^1$ error $\ell(\gamma)=\int_0^1 v(u(s))\dot u(s)\,ds=\ell(\tilde\gamma)$ is reparametrization-invariant. By Theorem~\ref{thm:geodesic-optimality}, however, both the asymptotic $L^2$ error $\mathcal{E}(\gamma)\ge\ell(\tilde\gamma)^2$ and the uniform tracking error $\sup_{s\in[0,1]}\sqrt{g_s(\dot\rho_s,\dot\rho_s)}\ge\ell(\tilde\gamma)$ attain their minimum if and only if $\dot u(s)\,v(u(s))$ is constant on $[0,1]$ (necessarily equal to $\ell(\tilde\gamma)$, since its integral over $[0,1]$ is $\ell(\tilde\gamma)$). Integrating $\dot u(s)\,v(u(s))$ with $u(0)=0$ gives $L(u(s))=s\,\ell(\tilde\gamma)$, whose unique solution is the $C^2$ arc-length schedule
\begin{equation}
u_{\mathrm{arc}}(s):=L^{-1}\!\bigl(s\,\ell(\tilde\gamma)\bigr),
\qquad
\dot u_{\mathrm{arc}}(s)=\frac{\ell(\tilde\gamma)}{v\bigl(u_{\mathrm{arc}}(s)\bigr)}.
\label{eq:arclength-schedule}
\end{equation}
In physical time $t=sT$, this reads $dt/du=\frac{T}{\ell(\tilde\gamma)}v(u)$: the time spent per unit parameter is proportional to the local response speed $v(u)$. (If $O(T^{-2})$ accuracy at the endpoint $s=1$ is desired rather than uniform tracking, composing with a $C^2$ ramp $\phi:[0,1]\to[0,1]$ satisfying $\dot\phi(0)=\dot\phi(1)=0$ via $u_\phi(s):=L^{-1}(\phi(s)\ell(\tilde\gamma))$ enforces $\dot\rho_0=\dot\rho_1=0$ in Theorem~\ref{thm:db-adiabatic}, while scaling $\mathcal{E}$ only by $\int_0^1\dot\phi^2\,ds$.)

\subsubsection{Many-body thermal annealing around a critical point}\label{sec:cw-annealing}
To illustrate the response metric in an interacting many-body system with a phase transition, consider the $N$-spin Curie--Weiss ferromagnet
\[
\begin{aligned}
H_N(h)&=-\frac{1}{2N}\left(\sum_{i=1}^N\sigma_i^z\right)^2-h\sum_{i=1}^N\sigma_i^z,\\
\rho(\beta,h)&=\frac{e^{-\beta H_N(h)}}{Z_N(\beta,h)},
\end{aligned}
\]
controlled by the inverse temperature $\beta>0$ and magnetic field $h\in\R$. The system exhibits a second-order critical point at $(\beta_c,h_c)=(1,0)$ and a first-order coexistence line along $\beta>1$, $h=0$. We couple the spins to a finite-bandwidth thermal reservoir (cutoff $\omega_c>0$) via single-spin-flip transitions with rates $w(\Delta E;\beta)=e^{-|\Delta E|/\omega_c}/(1+e^{\beta\Delta E})$, which satisfy exact detailed balance $w(\Delta E;\beta)/w(-\Delta E;\beta)=e^{-\beta\Delta E}$.
By permutation symmetry, the dynamics on the diagonal Gibbs manifold reduces exactly to an $(N+1)$-state birth--death chain indexed by the number $k\in\{0,\dots,N\}$ of up spins (magnetization $M_k=2k-N$), with stationary distribution $\pi_k$ and equilibrium edge fluxes $J_k:=\pi_k r_k=\pi_{k+1}l_{k+1}$ (\mbox{$k=0,\dots,N-1$}). Because the detailed-balanced generator telescopes in one dimension, the Drazin inverse $\Li^\#\partial_\mu\pi$ admits an exact closed-form expression in terms of the cumulative sums $F_k^{(\mu)}:=\sum_{j=0}^k\partial_\mu\pi_j$:
\begin{equation}
\tilde y_k^{(\mu)}:=\sum_{m=0}^{k-1}\frac{F_m^{(\mu)}}{J_m},
\qquad
g_{\mu\nu}(\beta,h)=\Cov_\pi\!\left(\tilde y^{(\mu)},\tilde y^{(\nu)}\right).
\label{eq:cw-response-metric}
\end{equation}
For direct comparison, the Fisher--Rao metric is $g^{\mathrm{FR}}_{\mu\nu}=\Cov_\pi(\partial_\mu(\beta H_N),\partial_\nu(\beta H_N))$, while the thermodynamic-length metric~\cite{ScandiPerarnauLlobet2019} is $\tilde g_{\mu\nu}=\sum_{k=0}^{N-1}F_k^{(\mu)}F_k^{(\nu)}/J_k$.

Across the coexistence line ($\beta>1$, $h=0$), the central flux is exponentially suppressed as $J_{N/2}\sim e^{-N\Delta f(\beta)}$, producing a sharp hierarchy of barrier penalties: $g^{\mathrm{FR}}_{hh}=\Theta(N^2)$, $\tilde g_{hh}\sim e^{+N\Delta f(\beta)}$, and $g_{hh}\sim e^{+2N\Delta f(\beta)}$.
Direct integration of the exact master equation at $T=5000$ [Fig.~\ref{fig:cw-geodesic}(b)] reproduces the geodesic plateau at $T\|\sigma_T(s)-\rho_s\|_{s,F}$. Crucially, as $N$ grows, the constant-$\beta$ length diverges exponentially, whereas the response geodesic scales only as $\ell_{\min}=\Theta(\sqrt{N})$, yielding an exponential-to-$\sqrt{N}$ speedup in thermal state preparation.
\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{curie_weiss_geodesic.png}
\caption{Optimal thermal annealing in the $N$-spin Curie--Weiss ferromagnet ($N=16$, $\omega_c=2.0$) connecting opposite ordered phases $\rho_\pm=\rho(1.65,\pm 0.20)$. (a) Protocols in the $(\beta,h)$ plane over the inverse spectral gap $\log_{10}(\lambda^{-1})$ (where $\lambda=\Delta$ denotes the spectral gap on the color bar): the Fisher--Rao geodesic bends into the coexistence barrier, whereas the response geodesic heats deep into the paramagnetic phase ($\beta_{\mathrm{mid}}\approx 0.411$) around the critical point $(\beta_c=1,h=0)$, bending significantly further than the thermodynamic-length geodesic ($\beta_{\mathrm{mid}}\approx 0.889$). (b) Exact time-dependent master-equation verification at $T=5000$, confirming the flat geodesic plateau at $\ell_{\min}=30.40$ predicted by Theorem~\ref{thm:geodesic-optimality}.}
\label{fig:cw-geodesic}
\end{figure*}

\subsection{Adiabatic theorem in trace-norm}\label{subsec:adThmTraceNorm}

If the only bounds available on the Lindbladian are trace-norm operator norms ($\|\dot\Li_s\|_{1\to 1}$, $\|\ddot\Li_s\|_{1\to 1}$), converting directly via $\|X\|_{s,F}\le c_s\|X\|_1$ with $c_s:=\lambda_{\min}(\rho_s)^{-1/2}$ reintroduces an exponentially large factor $c_s\sim e^{\Theta(\beta N)}$. However, using the integral representation of the Drazin inverse $\Li_s^\# =-\int_0^\infty e^{t\Li_s}Q_s\,dt$ (with $Q_s:=\Id-P_s$) and splitting the time integral into short and long times---applying CPTP trace-norm contractivity at short times and KMS--Fisher decay at long times---replaces $c_s$ by its logarithm $c_{\log}(s)=1+\log c_s=\poly(N)$, yielding a pure trace-norm $O(1/T)$ adiabatic bound.

\begin{prop}[Logarithmic trace-norm bound on the Drazin inverse]\label{prop:db-drazin-trace-norm}
Let $\Li_s$ be a primitive Lindbladian on $\Hil$ (\mbox{$\dim\Hil=d\ge 2$}) with faithful stationary state $\rho_s>0$, satisfying KMS detailed balance with spectral gap $\Delta_s>0$. Define
\begin{equation}
\begin{aligned}
c_s&:=\lambda_{\min}(\rho_s)^{-1/2},\\
c_{\log}(s)&:=1+\log c_s=1+\frac{1}{2}\log\!\bigl(\lambda_{\min}(\rho_s)^{-1}\bigr).
\end{aligned}
\label{eq:db-clog-def}
\end{equation}
Then, on the traceless subspace $\mathcal{T}_0:=\{X\in\BH:\Tr X=0\}$ and its Hermitian subspace $\mathcal{T}_0^{\mathrm{sa}}:=\{X\in\mathcal{T}_0:X=X^\dagger\}$,
\begin{equation}
\normm{\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}}{1\to 1}
\le \normm{\Li_s^\#|_{\mathcal{T}_0}}{1\to 1}
\le \frac{c_{\log}(s)}{\Delta_s}.
\label{eq:db-drazin-L1-bound}
\end{equation}
\end{prop}

\begin{proof}
Let $X\in\mathcal{T}_0$. Since $\Tr\rho_s=1$ and $d\ge 2$, we have $\lambda_{\min}(\rho_s)\le d^{-1}\le\frac12$, so $c_s\ge\sqrt{2}>1$ and $\log c_s>0$.

First, we establish the two-sided norm comparison $\|Y\|_1\le\|Y\|_{s,F}\le c_s\|Y\|_1$ for all $Y\in\BH$. By H\"older's inequality for Schatten norms (\mbox{$\frac14+\frac12+\frac14=1$}),
\[
\begin{aligned}
\|Y\|_1
&=\|\rho_s^{1/4}(\rho_s^{-1/4}Y\rho_s^{-1/4})\rho_s^{1/4}\|_1\\
&\le \|\rho_s^{1/4}\|_4^2\|\rho_s^{-1/4}Y\rho_s^{-1/4}\|_2\\
&=(\Tr\rho_s)^{1/2}\|Y\|_{s,F}
=\|Y\|_{s,F}.
\end{aligned}
\]
Conversely, by submultiplicativity and $\|Y\|_2\le\|Y\|_1$,
\[
\begin{aligned}
\|Y\|_{s,F}
&=\|\rho_s^{-1/4}Y\rho_s^{-1/4}\|_2
\le \|\rho_s^{-1/4}\|_\infty^2\|Y\|_2\\
&=\lambda_{\min}(\rho_s)^{-1/2}\|Y\|_2
\le c_s\|Y\|_1.
\end{aligned}
\]

Combining CPTP trace-norm contractivity $\|e^{t\Li_s}X\|_1\le\|X\|_1$ at short times with KMS--Fisher gap contraction $\|e^{t\Li_s}X\|_{s,F}\le e^{-\Delta_s t}\|X\|_{s,F}$ at long times yields, for every $t\ge 0$,
\begin{equation}
\|e^{t\Li_s}X\|_1
\le \min\!\bigl(1,\,c_s e^{-\Delta_s t}\bigr)\,\|X\|_1.
\label{eq:db-semigroup-min-bound}
\end{equation}
Choosing the crossover time $t_*:=\Delta_s^{-1}\log c_s=\frac{1}{2\Delta_s}\log(\lambda_{\min}(\rho_s)^{-1})>0$ (where $c_s e^{-\Delta_s t_*}=1$) and splitting the integral representation $\Li_s^\# X=-\int_0^\infty e^{t\Li_s}X\,dt$ at $t_*$, we obtain
\begin{align*}
\|\Li_s^\# X\|_1
&\le \int_0^\infty \|e^{t\Li_s}X\|_1\,dt \\
&\le \left(\int_0^{t_*} 1\,dt + \int_{t_*}^\infty c_s e^{-\Delta_s t}\,dt\right)\|X\|_1 \\
&= \left(t_* + \frac{c_s e^{-\Delta_s t_*}}{\Delta_s}\right)\|X\|_1 \\
&= \frac{1+\log c_s}{\Delta_s}\,\|X\|_1
= \frac{c_{\log}(s)}{\Delta_s}\,\|X\|_1.
\end{align*}
Taking the supremum over $X\in\mathcal{T}_0\setminus\{0\}$ (and restricting to $\mathcal{T}_0^{\mathrm{sa}}\subset\mathcal{T}_0$) yields~\eqref{eq:db-drazin-L1-bound}.
\end{proof}

\begin{cor}[Pure trace-norm adiabatic bound under KMS detailed balance]\label{cor:db-pure-trace-norm}
Let $s\in[0,1]\mapsto\Li_s$ be a $C^2$ path of finite-dimensional primitive KMS-detailed-balanced Lindbladians on $\Hil$ (\mbox{$\dim\Hil=d\ge 2$}) with faithful stationary states $\rho_s>0$ and spectral gap $\Delta_s>0$. With $c_{\log}(s):=1+\frac{1}{2}\log(\lambda_{\min}(\rho_s)^{-1})$, define
\[
\begin{aligned}
D_s^{(1,\mathrm{db})}
&:=\frac{c_{\log}(s)^2}{\Delta_s^2}\|\ddot\Li_s(\rho_s)\|_1\\
&\quad+\frac{3\,c_{\log}(s)^3}{\Delta_s^3}\normm{\dot\Li_s|_{\mathcal{T}_0^{\mathrm{sa}}}}{1\to 1}\|\dot\Li_s(\rho_s)\|_1.
\end{aligned}
\]
Then, for every $T>0$ and $s\in[0,1]$,
\begin{equation}
\boxed{\begin{aligned}
\|\sigma_T(s)-\rho_s\|_1
\le \frac{1}{T}\Bigl[&
\frac{c_{\log}(s)^2}{\Delta_s^2}\|\dot\Li_s(\rho_s)\|_1\\
&+\frac{c_{\log}(0)^2}{\Delta_0^2}\|\dot\Li_0(\rho_0)\|_1\\
&+\int_0^s D_r^{(1,\mathrm{db})}\,dr\Bigr].
\end{aligned}}
\label{eq:db-pure-L1-generator}
\end{equation}
In particular, for an $N$-site local Gibbs state $\rho_s=e^{-\beta H_s}/Z_s$ on $(\CC^{d_{\mathrm{loc}}})^{\otimes N}$ with $\|H_s\|_\infty=O(N)$, we have $\lambda_{\min}(\rho_s)^{-1}\le d_{\mathrm{loc}}^N e^{2\beta\|H_s\|_\infty}$ and hence $c_{\log}(s)=O((1+\beta)N)=\poly(N)$.
\end{cor}

\begin{proof}
Immediate upon substituting $\varepsilon_0^{(1,\mathrm{sa})}(s)^{-1}=\normm{\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}}{1\to 1}\le c_{\log}(s)/\Delta_s$ (Proposition~\ref{prop:db-drazin-trace-norm}) directly into Theorem~\ref{thm:ps-non-normal-adiabatic}~\eqref{eq:ps-adiabatic-bound}.
\end{proof}

\subsection{Directional gap}\label{sec:directional-gap}

Let $\Li_s$, $s\in[0,1]$, be a $C^2$ path of finite-dimensional primitive KMS-detailed-balanced Lindbladians with faithful stationary states $\rho_s$. Define the smallest common invariant subspace containing the tangents by
\[
\begin{aligned}
V=\bigcap\Bigl\{&W\subseteq\mathcal{T}_0:\\
&\dot\rho_s\in W,\ \Li_s W\subseteq W\ \forall s\in[0,1]\Bigr\},
\end{aligned}
\]
and the restricted (directional) gap
\[
\boxed{
\Delta_V:=\inf_{s\in[0,1]}\inf_{0\ne X\in V}
\frac{-\langle X,\Li_s X\rangle_{(s)}}{\|X\|_{(s)}^2}.
}
\]
By detailed balance, $\Delta_V=\inf_s\operatorname{gap}(-\Li_s|_V)$. Since $V$ is finite-dimensional and $\Li_s$ is injective on $\mathcal{T}_0$, $\Li_s V\subseteq V$ implies $\Li_s^\# V=V$; since $V$ is independent of $s$, we also have $\partial_s(\Li_s^\#\dot\rho_s)\in V$ and $U_T(s,r)V\subseteq V$.

Assume $\sigma_T(0)=\rho_0$ and $\dot\rho_0=0$, and define
\[
\begin{gathered}
h_V:=\sup_{s,\,0\ne X\in V}\frac{\partial_s\|X\|_{(s)}^2}{2\|X\|_{(s)}^2}\le \sup_s\lambda_{\max}(M_s),\\
D_V:=\sup_{s\in[0,1]}\bigl\|\partial_s(\Li_s^\#\dot\rho_s)\bigr\|_{(s)}.
\end{gathered}
\]
For $T\Delta_V>h_V$,
\[
\boxed{
\begin{aligned}
&\normm{\sigma_T(s)-\rho_s-\frac{\Li_s^\#\dot\rho_s}{T}}{1}
\le \|R_T(s)\|_{(s)}\\
&\qquad\le \frac{D_V}{T}\,\frac{1-e^{-(T\Delta_V-h_V)s}}{T\Delta_V-h_V}.
\end{aligned}
}
\]
Moreover, $\|\Li_s^\#\dot\rho_s\|_1\le\|\Li_s^\#\dot\rho_s\|_{(s)}\le\|\dot\rho_s\|_{(s)}/\Delta_V$. In particular, when $T\Delta_V\ge 2\max\{h_V,0\}$, the driven remainder obeys $\|U_T(s,r)\partial_r(\Li_r^\#\dot\rho_r)\|_1\le D_V e^{-\Delta_V T(s-r)/2}$, matching~\eqref{eq:transportSecondOrderError} with $k_N(t)=D_V e^{-\Delta_V t/2}$.

\begin{proof}
For $X\in V$, $U_T(s,r)X\in V$, so repeating the Gr\"onwall argument of Theorem~\ref{thm:db-adiabatic} on $V$ yields
\[
\frac{d}{ds}\|U_T(s,r)X\|_{(s)}^2\le -2(T\Delta_V-h_V)\|U_T(s,r)X\|_{(s)}^2.
\]
Inserting the resulting decay bound into $R_T(s)=-\frac1T\int_0^s U_T(s,r)\partial_r(\Li_r^\#\dot\rho_r)\,dr$ and using $\|R_T(s)\|_1\le\|R_T(s)\|_{(s)}$ completes the proof. For $\dot\rho_0\ne 0$, the same remainder bound holds after including $-U_T(s,0)\Li_0^\#\dot\rho_0/T$ in the first-order term.
\end{proof}

\subsubsection{Thermal driving in the ordered mean-field Heisenberg model}

The mean-field Heisenberg ferromagnet provides an example where the global dissipative gap closes with system size, while the directional relaxation rate relevant to thermal driving remains bounded below uniformly in $n$.

Consider $n$ spin-$1/2$ particles with Hamiltonian
\[
H_n=-\frac1n\mathbf{S}_{\mathrm{tot}}^2,
\qquad S_{\mathrm{tot}}^\alpha=\frac12\sum_{i=1}^n\sigma_i^\alpha,
\]
and let $\Li_s$ be the Schr\"odinger-picture Davies--Metropolis generator with single-site Pauli couplings at inverse temperature $\beta(s)$, along a nonconstant $C^2$ protocol with $2<\beta_-\le\beta(s)\le\beta_+<\infty$ in the ordered phase. Its stationary state and tangent are
\[
\rho_s=\frac{e^{-\beta(s)H_n}}{\Tr e^{-\beta(s)H_n}},
\qquad
\dot\rho_s=-\dot\beta(s)\bigl(H_n-\Tr(\rho_s H_n)\bigr)\rho_s.
\]

Let $\Pi_j$ denote the projector onto the full spin-$j$ sector (including multiplicity). Since $H_n\Pi_j=E_j\Pi_j$ with $E_j=-j(j+1)/n$, every tangent belongs to the fixed subspace
\[
W_n=\left\{\sum_j c_j\Pi_j:\ \sum_j c_j\Tr\Pi_j=0\right\}
\]
of traceless operators invariant under both global spin rotations and site permutations. Because the Davies generator respects both symmetries at every temperature, $\Li_s W_n\subseteq W_n$, and hence $V_n\subseteq W_n$.

We apply the spectral estimates of~\cite{basso2026spectralgapdaviesgenerator} directly. Their Theorem~3.9 gives a volume-independent lower bound on the gap of the scalar sector at each fixed $\beta>2$, whereas the global gap scales as $n^{-1}$. KMS detailed balance intertwines the observable and state generators via $A\mapsto\rho_\beta^{1/2}A\rho_\beta^{1/2}$, which maps centered scalar observables onto $W_n$. Since $V_n\subseteq W_n$,
\[
\boxed{
\begin{gathered}
\Delta_{\mathrm{global},n}(\beta)=\Theta_\beta(n^{-1}),\\
\operatorname{gap}\!\left(-\Li_\beta|_{V_n}\right)
\ge \operatorname{gap}\!\left(-\Li_\beta|_{W_n}\right)\ge c_\beta>0,
\end{gathered}
}
\]
with $c_\beta$ independent of $n$. The collective observable $S_{\mathrm{tot}}^z$ witnessing the closing global gap is orthogonal to $V_n$.

For the leading adiabatic coefficient, $\|\dot\rho_s\|_{s,F}=|\dot\beta(s)|\sqrt{\Var_{\rho_s}(H_n)}$, yielding
\[
\boxed{
\sqrt{g_s(\dot\rho_s,\dot\rho_s)}
=\|\Li_s^\#\dot\rho_s\|_{s,F}
\le \frac{|\dot\beta(s)|\sqrt{\Var_{\rho_s}(H_n)}}{\operatorname{gap}(-\Li_s|_{V_n})}.
}
\]
By Lemma~\ref{lem:exact-hs} with $K_s=\beta(s)H_n$, we also obtain the exact metric-variation operator $M_s=\frac12\dot\beta(s)(H_n-\langle H_n\rangle_{\rho_s}\id)$, so $h_{V_n}\le \frac12|\dot\beta(s)|\|H_n-\langle H_n\rangle_{\rho_s}\|_\infty=\Theta(n)$ while $\sqrt{\Var_{\rho_s}(H_n)}=\Theta(\sqrt{n})$. Compared to the global-gap estimate (\mbox{$\Delta_{\mathrm{global},n}=\Theta(n^{-1})$}), restricting to $V_n$ improves both the leading-order error (from $O(n^{3/2}/T)$ to $O(\sqrt{n}/T)$) and the adiabatic threshold $T\Delta_{V_n}>h_{V_n}$ (from $T\gg n^2$ to $T\gg n$).

\section{Pseudogap, static stability, and non-normal adiabaticity}\label{sec:ps-unified}

In open quantum systems without detailed balance, the spectrum of the Liouvillian $\Li_s$ is no longer a predictor of both dynamical relaxation and stability against perturbations~\cite{MoriShirai2020,Haga2021,rakovszky_defining_2024}. In this section we develop a self-contained pseudospectral framework around the exact first-order adiabatic identity~\eqref{eq:ad-exact-first-order}. Using the pseudospectrum of the Lindbladian, we define the \emph{pseudogap}, which suffices for an adiabatic theorem, implies stability under perturbations, and coincides with the spectral gap in the detailed-balanced case. Therefore, it generalizes the spectral gap to non-normal finite-dimensional Lindbladians. We establish two main results:
\begin{enumerate}
\item On the traceless subspace $\mathcal{T}_0$, the operator norm of the Drazin inverse $\Li_s^\#$ is the \emph{inverse of the pseudogap}, $\varepsilon_0^\star(s)^{-1}$, and in trace norm this threshold is equivalent (within a factor of $2$) to the \emph{static linear stability} of the steady state $\rho_s$ against physical GKSL perturbations (Proposition~\ref{prop:ps-stability}).
\item Uniform static stability $\inf_s \varepsilon_0^{(1,\mathrm{sa})}(s)>0$ alone yields a \emph{non-normal $O(1/T)$ adiabatic theorem} in trace norm without detailed balance, without a spectral-gap estimate, and without norm-conversion constants (Theorem~\ref{thm:ps-non-normal-adiabatic}).
\end{enumerate}

\subsection{Reduced pseudospectrum at \texorpdfstring{$z=0$}{z=0} and static stability of \texorpdfstring{$\rho_s$}{rho\_s}}\label{sec:ps-zero-stability}

Consider a primitive Lindbladian $\Li_s$ on a finite-dimensional Hilbert space $\Hil$ (\mbox{$\dim\Hil=d<\infty$}) with unique steady state $\rho_s$ and stationary projection $P_s(X):=\rho_s\Tr(X)$. On the full operator space $\BH$, setting $Q_s:=\Id-P_s$, trace preservation (\mbox{$\Li_s^*(\Id)=0$}) forces $0\in\sigma(\Li_s)$ with Laurent expansion (via the Laplace integral for $\operatorname{Re}z>0$ and analytic continuation to $z\to 0$)
\begin{align}
(z\Id-\Li_s)^{-1}=&\int_0^\infty e^{-zt}e^{t\Li_s}\,dt \notag\\
=&\int_0^\infty e^{-zt}P_s\,dt+\int_0^\infty e^{-zt}e^{t\Li_s}Q_s\,dt \notag\\
=&\frac{1}{z}P_s-\Li_s^\#+O(z) \qquad (z\to 0),
\end{align}
so $0$ belongs trivially to the $\varepsilon$-pseudospectrum of $\Li_s$ on $\BH$ for every $\varepsilon>0$.

To isolate the nontrivial stability and relaxation structure, restrict to the $s$-independent invariant subspace of traceless operators and its real Hermitian subspace:
\begin{align}
\mathcal{T}_0&:=\{X\in\BH:\Tr X=0\}, \notag\\
\mathcal{T}_0^{\mathrm{sa}}&:=\{X\in\mathcal{T}_0:X=X^\dagger\},
\end{align}
and set $A_s:=\Li_s|_{\mathcal{T}_0}$. Primitivity implies $0\notin\sigma(A_s)$, with $\sigma(A_s)=\sigma(\Li_s)\setminus\{0\}\subset\{\operatorname{Re}z<0\}$, and the Drazin inverse acts on $\mathcal{T}_0$ as the exact negative resolvent at $z=0$:
\[
\Li_s^\#|_{\mathcal{T}_0}=A_s^{-1}=-(0\cdot\Id-A_s)^{-1}.
\]
\begin{mydef}
For any norm $\|\cdot\|_\star$ on $\mathcal{T}_0$, define the \emph{reduced $\varepsilon$-pseudospectrum}
\[
\sigma_\varepsilon^\star(A_s)
:=\left\{z\in\CC:\|(z\Id-A_s)^{-1}\|_{\star\to\star}>\varepsilon^{-1}\right\}\cup\sigma(A_s).
\]
\end{mydef}
There is a special threshold $\varepsilon$, which we call the \emph{pseudogap}, that governs the dynamical and stability properties of the Lindbladian.
\begin{mydef}
The \emph{pseudogap} of a Lindbladian is defined as
\begin{equation}
\varepsilon_0^\star(s)
:=\inf\left\{\varepsilon>0:\,0\in\sigma_\varepsilon^\star(A_s)\right\}
=\left\|\Li_s^\#|_{\mathcal{T}_0}\right\|_{\star\to\star}^{-1},
\label{eq:ps-threshold-def}
\end{equation}
where $\star$ labels the chosen norm ($1$-norm, KMS--Fisher norm, etc.) on $\mathcal{T}_0$.
\end{mydef}

We write $\varepsilon_0^{(1)}(s):=\|\Li_s^\#|_{\mathcal{T}_0}\|_{1\to 1}^{-1}$ and $\varepsilon_0^{(1,\mathrm{sa})}(s):=\|\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}\|_{1\to 1}^{-1}$ for the trace-norm pseudogaps, and $\varepsilon_0^{\mathrm{KMS}}(s):=\|\Li_s^\#|_{\mathcal{T}_0}\|_{(s)\to (s)}^{-1}$ for the KMS--Fisher norm pseudogap.

\begin{prop}[Pseudospectrum at $0$ $\Longleftrightarrow$ global static stability of $\rho_s$]\label{prop:ps-stability}
Let $\Li_s$ be a finite-dimensional ($d\ge 2$) primitive Lindbladian with unique steady state $\rho_s$.
\begin{enumerate}
\item \emph{Exact distance to singularity:} For every norm $\|\cdot\|_\star$ on $\mathcal{T}_0$,
\[
\varepsilon_0^\star(s)
=\min\left\{\|\Delta\|_{\star\to\star}:\,\Delta\in\mathcal{B}(\mathcal{T}_0),\;0\in\sigma(A_s+\Delta)\right\}.
\]
\item \emph{Non-perturbative stability ball:} For any trace-annihilating perturbation $\Ecal\in\mathcal{B}(\BH)$ (\mbox{$\Tr\circ\Ecal=0$}) satisfying $\|\Ecal|_{\mathcal{T}_0}\|_{\star\to\star}<\varepsilon_0^\star(s)$, the perturbed generator $\Li_s+\Ecal$ retains a unique trace-1 stationary operator $\tilde{\rho}$ (Hermitian if $\Ecal$ is Hermiticity-preserving and a unique stationary density matrix whenever $\Li_s+\Ecal $ is GKSL), obeying
\begin{equation}
\|\tilde\rho-\rho_s\|_\star
\le \frac{\|\Li_s^\#\Ecal(\rho_s)\|_\star}{1-\|\Li_s^\#\Ecal|_{\mathcal{T}_0}\|_{\star\to\star}}
\le \frac{\|\Ecal(\rho_s)\|_\star}{\varepsilon_0^\star(s)-\|\Ecal|_{\mathcal{T}_0}\|_{\star\to\star}}.
\label{eq:ps-neumann-stability}
\end{equation}
\item \emph{Exact equivalence with physical GKSL susceptibility:} Restricting to physical GKSL perturbations $\Li_s+\eta\Ecal$ ($\eta>0$, $\Ecal$ a valid Lindbladian with $\|\Ecal\|_{1\to 1}\le 1$), the worst-case linear susceptibility of $\rho_s$ satisfies
\begin{equation}
\frac{1}{2\,\varepsilon_0^{(1,\mathrm{sa})}(s)}
\le \sup_{\substack{\Ecal\text{ GKSL}\\ \|\Ecal\|_{1\to 1}\le 1}}
\normm{\left.\frac{d\tilde\rho_\eta}{d\eta}\right|_{\eta=0}}{1}
\le \frac{1}{\varepsilon_0^{(1,\mathrm{sa})}(s)}.
\label{eq:ps-gksl-equiv}
\end{equation}
\end{enumerate}
\end{prop}

\begin{proof}
\emph{Step 1 (Distance to singularity).} If $(A_s+\Delta)v=0$ for $v\in\mathcal{T}_0$ with $\|v\|_\star=1$, then $v=-A_s^{-1}\Delta v$ gives $1\le\|A_s^{-1}\|_{\star\to\star}\|\Delta\|_{\star\to\star}$, hence $\|\Delta\|_{\star\to\star}\ge\varepsilon_0^\star(s)$. Conversely, since $\dim\mathcal{T}_0<\infty$, choose $u\in\mathcal{T}_0$ with $\|u\|_\star=1$ and $\|A_s u\|_\star=\varepsilon_0^\star(s)$. By Hahn--Banach there exists $\varphi\in\mathcal{T}_0^*$ with $\|\varphi\|_*=\varphi(u)=1$; the rank-$1$ map $\Delta(x):=-\varphi(x)A_s u$ has $\|\Delta\|_{\star\to\star}=\varepsilon_0^\star(s)$ and $(A_s+\Delta)u=0$.

\emph{Step 2 (Static stability ball).} Setting $\delta\rho:=\tilde\rho-\rho_s\in\mathcal{T}_0$, the fixed-point condition $(\Li_s+\Ecal)(\rho_s+\delta\rho)=0$ reads $\Li_s(\delta\rho)=-\Ecal(\rho_s)-\Ecal(\delta\rho)$. Since both sides lie in $\mathcal{T}_0$, applying $\Li_s^\#$ yields
\[
(\Id+\Li_s^\#\Ecal)(\delta\rho)=-\Li_s^\#\Ecal(\rho_s).
\]
Whenever $\|\Ecal|_{\mathcal{T}_0}\|_{\star\to\star}<\varepsilon_0^\star(s)$, we have $\|\Li_s^\#\Ecal|_{\mathcal{T}_0}\|_{\star\to\star}\le\|\Ecal|_{\mathcal{T}_0}\|_{\star\to\star}/\varepsilon_0^\star(s)<1$, so the Neumann series inverts $\Id+\Li_s^\#\Ecal$ on $\mathcal{T}_0$. This proves uniqueness of $\tilde\rho$ and directly gives~\eqref{eq:ps-neumann-stability}.

\emph{Step 3 (Physical GKSL susceptibility).} Differentiating $(\Li_s+\eta\Ecal)\tilde\rho_\eta=0$ at $\eta=0$ gives $\left.\partial_\eta\tilde\rho_\eta\right|_0=-\Li_s^\#\Ecal(\rho_s)$, whose trace norm is at most $\|\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}\|_{1\to 1}\|\Ecal(\rho_s)\|_1\le \varepsilon_0^{(1,\mathrm{sa})}(s)^{-1}$ whenever $\|\Ecal\|_{1\to 1}\le 1$. For the converse, consider the depolarizing GKSL generators $\Ecal_\sigma(X):=\frac12(\sigma\Tr X-X)$ indexed by arbitrary density matrices $\sigma$. Each $\Ecal_\sigma$ is a valid Lindbladian with $\|\Ecal_\sigma\|_{1\to 1}\le 1$ and $\left.\partial_\eta\tilde\rho_\eta\right|_0=-\frac12\Li_s^\#(\sigma-\rho_s)$. Any $Y\in\mathcal{T}_0^{\mathrm{sa}}$ with $\|Y\|_1=2$ decomposes into orthogonal positive and negative parts $Y=\sigma_+-\sigma_-=(\sigma_+-\rho_s)-(\sigma_--\rho_s)$ with $\sigma_\pm$ density matrices; by the triangle inequality,
\[
\frac{\|\Li_s^\# Y\|_1}{\|Y\|_1}
\le \sup_\sigma\|\Li_s^\#(\sigma-\rho_s)\|_1
=2\sup_\sigma\normm{\left.\partial_\eta\tilde\rho_\eta\right|_{\eta=0}}{1},
\]
yielding the lower bound in~\eqref{eq:ps-gksl-equiv}.

\end{proof}

\subsection{Non-normal \texorpdfstring{$O(1/T)$}{O(1/T)} adiabatic theorem from static stability alone}\label{sec:ps-non-normal-thm}

A direct consequence of~\eqref{eq:ad-exact-first-order} and Proposition~\ref{prop:ps-stability} is that in finite dimensions, \emph{uniform static stability along the path} ($\inf_s\varepsilon_0^{(1,\mathrm{sa})}(s)>0$) already suffices to prove an explicit, constant-free $O(1/T)$ adiabatic theorem for arbitrarily non-normal Lindbladians.

\begin{thm}[Non-normal $O(1/T)$ adiabatic theorem via $\varepsilon_0^{(1,\mathrm{sa})}(s)$]\label{thm:ps-non-normal-adiabatic}
Let $s\in[0,1]\mapsto\Li_s$ be a $C^2$ path of finite-dimensional primitive Lindbladians (without assuming detailed balance, normality, or semisimplicity), and define
\[
D_s^{(1)}:=\frac{\|\ddot\Li_s(\rho_s)\|_1}{\varepsilon_0^{(1,\mathrm{sa})}(s)^2}
+\frac{3\,\bigl\|\dot\Li_s|_{\mathcal{T}_0^{\mathrm{sa}}}\bigr\|_{1\to 1}\,\|\dot\Li_s(\rho_s)\|_1}{\varepsilon_0^{(1,\mathrm{sa})}(s)^3}.
\]
Then, for every $T>0$ and every $s\in[0,1]$,
\begin{equation}
\boxed{
\begin{aligned}
\|\sigma_T(s)-\rho_s\|_1
\le \frac1T\bigg[
&\frac{\|\dot\Li_s(\rho_s)\|_1}{\varepsilon_0^{(1,\mathrm{sa})}(s)^2}
+\frac{\|\dot\Li_0(\rho_0)\|_1}{\varepsilon_0^{(1,\mathrm{sa})}(0)^2}\\
&+\int_0^s D_r^{(1)}\,dr
\bigg].
\end{aligned}
}
\label{eq:ps-adiabatic-bound}
\end{equation}
\end{thm}

\begin{proof}
Since $\Li_s$ is Hermiticity-preserving and trace-annihilating for every $s$, $\dot\Li_s$ and $\ddot\Li_s$ map Hermitian operators into $\mathcal{T}_0^{\mathrm{sa}}$. Differentiating $\Li_s(\rho_s)=0$ once and twice, and $\Li_s(\Li_s^\#\dot\rho_s)=\dot\rho_s$ once, yields the purely algebraic identities
\begin{align*}
\dot\rho_s&=-\Li_s^\#\dot\Li_s(\rho_s),
\qquad
\Li_s^\#\dot\rho_s=-(\Li_s^\#)^2\dot\Li_s(\rho_s),\\
\partial_s(\Li_s^\#\dot\rho_s)
&=-(\Li_s^\#)^2\ddot\Li_s(\rho_s)
-2(\Li_s^\#)^2\dot\Li_s(\dot\rho_s)\\
&\quad-\Li_s^\#\dot\Li_s(\Li_s^\#\dot\rho_s).
\end{align*}
Every operand lies in $\mathcal{T}_0^{\mathrm{sa}}$, so applying $\|\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}\|_{1\to 1}=\varepsilon_0^{(1,\mathrm{sa})}(s)^{-1}$ yields $\|\dot\rho_s\|_1\le\|\dot\Li_s(\rho_s)\|_1/\varepsilon_0^{(1,\mathrm{sa})}(s)$, $\|\Li_s^\#\dot\rho_s\|_1\le\|\dot\Li_s(\rho_s)\|_1/\varepsilon_0^{(1,\mathrm{sa})}(s)^2$, and $\|\partial_s(\Li_s^\#\dot\rho_s)\|_1\le D_s^{(1)}$. Substituting into~\eqref{eq:ad-exact-first-order} and invoking CPTP trace-norm contractivity $\|U_T(s,r)\|_{1\to 1}\le 1$ gives~\eqref{eq:ps-adiabatic-bound}.
\end{proof}

Notice the transparent physical factorization of the leading lag $\frac1T\Li_s^\#\dot\rho_s=-\frac1T(\Li_s^\#)^2\dot\Li_s(\rho_s)$: the \emph{inner} $\Li_s^\#$ measures the static linear stability of $\rho_s$ against changing the generator (\mbox{$\dot\rho_s=-\Li_s^\#\dot\Li_s\rho_s$}), while the \emph{outer} $\Li_s^\#$ measures the dynamical relaxation lag of $\dot\rho_s$ (\mbox{$\Li_s^\#\dot\rho_s=-\int_0^\infty e^{t\Li_s}\dot\rho_s\,dt$}). Unlike spectral-gap bounds~\cite{CamposVenuti2016} that lose control under non-normality or Jordan blocks,~\eqref{eq:ps-adiabatic-bound} replaces $\Delta_{\min}$ by $\varepsilon_0^{(1,\mathrm{sa})}(s)$ with no similarity condition numbers or norm-conversion constants.

\subsection{Pseudogap for detailed-balanced Lindbladians}

For completeness, since there are cases where the Lindbladian is non-normal (with respect to the Hilbert--Schmidt norm) yet KMS detailed-balanced, we note that in this case the pseudogap is controlled by the spectral gap, recovering Sec.~\ref{sec:db}.

KMS detailed-balanced Lindbladians are self-adjoint with respect to the KMS--Fisher inner product, so the reduced generator $A_s=\Li_s|_{\mathcal{T}_0}$ satisfies
\begin{equation}
  \normm{(z\Id-A_s)^{-1}}{(s)\to (s)}=\frac{1}{\dist\bigl(z,\sigma(A_s)\bigr)}.
\end{equation}
Hence the pseudogap in the KMS--Fisher norm equals the spectral gap,
\begin{equation}
  \varepsilon_0^{\mathrm{KMS}}(s)=\Delta_s,
\end{equation}
while the $1$-norm pseudogap satisfies
\begin{equation}
  \varepsilon_0^{(1,\mathrm{sa})}(s) \ge \frac{\Delta_s}{c_{\log}(s)},
\end{equation}
where $c_{\log}(s)=1+\frac12\log(\lambda_{\min}(\rho_s)^{-1})$ scales as $O((1+\beta)N)=\poly(N)$ for $N$-site local Gibbs states (Corollary~\ref{cor:db-pure-trace-norm}).

However, the global pseudogap vanishes in the thermodynamic limit $N\to\infty$, so the two scenarios of this paper are both sharp and complementary: global pseudospectral control via $\varepsilon_0^{(1,\mathrm{sa})}$ governs finite-dimensional non-normal adiabaticity, while volume-independent many-body adiabaticity requires restricting $\Li_s^\#$ either to an invariant subspace $V$ ($\Delta_V$, Sec.~\ref{sec:directional-gap}), to the tangent vector $\dot\rho_s$ (IU/LIU, Prop.~\ref{prop:iu-drazin} and Thm.~\ref{thm:iu-unconditional}), or to local matrix elements inside an invariant dynamical class $\mathcal{K}$ (Thm.~\ref{thm:ulm-local-adiabatic}).

\section{General adiabatic theorem}\label{sec:general}

In this section, we suppose that the Lindbladians are no longer detailed-balanced: which dynamical condition on the Lindbladians along the path provides a quantitative error bound in the adiabatic theorem? To address this, we distinguish two regimes: local drives,
\[
\sup_{s\in[0,1]}\bigl\|\dot\Li_s|_{\mathcal{T}_0}\bigr\|_{1\to 1}=O(1),
\]
and extensive drives,
\[
\sup_{s\in[0,1]}\bigl\|\dot\Li_s|_{\mathcal{T}_0}\bigr\|_{1\to 1}=O(\abs{\La}).
\]

For local drives, we define a property called (local) infinitesimal uniformity, (L)IU, based on the notion of uniformity from~\cite{rakovszky_defining_2024}. More precisely, under mild regularity conditions, uniformity implies infinitesimal uniformity. Roughly speaking, (L)IU requires $\Li_s$ to relax tangent states $\rho_{s+ds}$ along the path exponentially fast in time, with a prefactor growing at most polynomially in system size.

For extensive drives, the global drive rate scales as $O(|\La|)$, preventing a direct application of Theorem~\ref{thm:iu-unconditional}. Instead, we introduce \emph{$\mathcal{K}$-restricted uniform local mixing} ($\mathcal{K}$-ULM, Definition~\ref{def:ulm-k}). Rather than strengthening uniformity, $\mathcal{K}$-ULM is a weaker relaxation condition than rapid mixing for local observables: it replaces global exponential mixing over all states with uniform-in-$\abs{\La}$ local relaxation at an \emph{arbitrary} rate $\phi_A(t)\to 0$ (allowing slow polynomial or diffusive gapless decay) restricted to a dynamically invariant class of states $\mathcal{K}$ containing both the stationary path $\rho_s$ and the driven trajectory $\sigma_T(u)$. Physically, $\mathcal{K}$ can be a fixed strong-symmetry sector or a translation-invariant subspace. Combined with dissipative Lieb--Robinson bounds and a local freezing estimate (Lemma~\ref{lem:local-freezing}), $\mathcal{K}$-ULM yields an unconditional, volume-independent local adiabatic theorem for extensive drives across both gapped and gapless mixing regimes (Theorem~\ref{thm:ulm-local-adiabatic} and Corollary~\ref{cor:mixing-rates}).

\subsection{Adiabatic theorem for local drives under (local) infinitesimal uniformity}

Uniformity was introduced as a weaker condition than rapid mixing: it only requires states in a small neighborhood to relax rapidly toward one another. For adiabatic evolution, however, we only perturb along the path itself: at each point $\rho_s$, we ask that $\Li_s$ rapidly relaxes infinitesimally displaced states $\rho_{s+ds}\to\rho_s$ back to the stationary state.

\begin{mydef}[Infinitesimal uniformity]\label{def:iu}
We say that a $C^1$ path $s\in[0,1]\mapsto(\Li_s,\rho_s)$ with $\Li_s(\rho_s)=0$ on a lattice $\La$ of size $N=|\La|$ is \emph{globally infinitesimally uniform} (IU) if there exist $C_N>0$ and $\lambda>0$ (independent of $s,t$) such that for all $s\in[0,1]$ and $t\ge 0$,
\begin{equation}
\normm{e^{t\Li_s}\dot\rho_s}{1}\le C_N\,e^{-\lambda t}.
\label{eq:iu-def}
\end{equation}
We say that the path is \emph{locally infinitesimally uniform} (LIU) if for every subset $A\subset\La$ there exists $C(|A|)>0$ (independent of $N,s,t$) such that for every observable $O_A$ supported on $A$, every $s\in[0,1]$, and every $t\ge 0$,
\begin{equation}
\abs{\Tr\!\left(O_A e^{t\Li_s}\dot\rho_s\right)}
\le C(|A|)\,\|O_A\|_\infty\,e^{-\lambda t}.
\label{eq:liu-def}
\end{equation}
\end{mydef}

Infinitesimal uniformity directly quantifies the relaxation of an infinitesimal step along the path under the frozen dynamics:
\[
\lim_{\delta\to 0}\frac{e^{t\Li_s}\rho_{s+\delta}-\rho_s}{\delta}
=e^{t\Li_s}\dot\rho_s.
\]

\begin{prop}[Control of the first-order response]\label{prop:iu-drazin}
At every $s\in[0,1]$ where IU (or primitivity) holds,
\[
\Li_s^\#\dot\rho_s=-\int_0^\infty e^{t\Li_s}\dot\rho_s\,dt.
\]
If the path is IU with $B_N:=\sup_{s\in[0,1]}\|\dot\rho_s\|_1>0$, then
\[
\sup_{s\in[0,1]}\normm{\Li_s^\#\dot\rho_s}{1}
\le \frac{B_N}{\lambda}\!\left(1+\log\frac{C_N}{B_N}\right).
\]
If the path is LIU, then for every observable $O_A$ supported on $A\subset\La$,
\[
\sup_{s\in[0,1]}\abs{\Tr\!\left(O_A\Li_s^\#\dot\rho_s\right)}
\le \frac{C(|A|)}{\lambda}\,\|O_A\|_\infty.
\]
\end{prop}

\begin{proof}
Since $\Tr(\dot\rho_s)=0$ and $e^{t\Li_s}\dot\rho_s\to 0$ exponentially, $\Li_s\int_0^\infty e^{t\Li_s}\dot\rho_s\,dt=-\dot\rho_s$, establishing the integral representation of $\Li_s^\#\dot\rho_s$. Under IU, CPTP trace-norm contractivity gives $\|e^{t\Li_s}\dot\rho_s\|_1\le\min\{B_N,C_Ne^{-\lambda t}\}$. Evaluating~\eqref{eq:iu-def} at $t=0$ ensures $C_N\ge B_N$. Splitting the integral at $t_*=\lambda^{-1}\log(C_N/B_N)\ge 0$ yields
\[
\int_0^{t_*}B_N\,dt+\int_{t_*}^\infty C_Ne^{-\lambda t}\,dt
=\frac{B_N}{\lambda}\!\left(1+\log\frac{C_N}{B_N}\right).
\]
The LIU estimate follows directly by integrating~\eqref{eq:liu-def} over $t\in[0,\infty)$.
\end{proof}

We now show that global infinitesimal uniformity \emph{alone}, without assuming $\dot\rho_0=0$ and without any decay hypothesis on the time-dependent propagator $U_T(s,r)$, suffices to bound the adiabatic tracking error at order $O(1/T)$.

\begin{thm}[Adiabatic theorem under global IU]\label{thm:iu-unconditional}
Let $s\in[0,1]\mapsto(\Li_s,\rho_s)$ be a $C^1$ path of Lindbladians with $\Li_s(\rho_s)=0$ satisfying global IU~\eqref{eq:iu-def}. Define
\[
B_N:=\sup_{s\in[0,1]}\|\dot\rho_s\|_1,
\qquad
L_N^{\mathrm{tr}=0}:=\sup_{s\in[0,1]}\bigl\|\dot\Li_s|_{\mathcal{T}_0}\bigr\|_{1\to 1}.
\]
If $B_N=0$, then $\sigma_T(s)=\rho_s$ identically. If $B_N>0$, then for every $T>0$ and every $s\in[0,1]$,
\begin{equation}
\begin{aligned}
\|\sigma_T(s)-\rho_s\|_1
&\le \frac{B_N}{\lambda T}\!\left(1+\log\frac{C_N}{B_N}\right)\\
&\quad+\frac{s\,L_N^{\mathrm{tr}=0}B_N}{\lambda^2 T}
\Bigg[1+\log\frac{C_N}{B_N}\\
&\qquad\quad+\frac12\!\left(\log\frac{C_N}{B_N}\right)^2\Bigg].
\end{aligned}
\label{eq:iu-unconditional}
\end{equation}
In particular, for a local drive with $L_N^{\mathrm{tr}=0}=O(1)$, $B_N=O(1)$, and $C_N=\poly(N)$,
\[
\sup_{s\in[0,1]}\|\sigma_T(s)-\rho_s\|_1
=O\!\left(\frac{(\log N)^2}{T}\right).
\]
\end{thm}

\begin{proof}
Fix $0\le u\le s\le 1$ and define $f(r):=U_T(s,r)\,e^{T(r-u)\Li_u}\dot\rho_u$ for $r\in[u,s]$. Using $\partial_r U_T(s,r)=-T\,U_T(s,r)\Li_r$ and $\partial_r e^{T(r-u)\Li_u}=T\Li_u e^{T(r-u)\Li_u}$, we obtain
\[
\partial_r f(r)=-T\,U_T(s,r)\bigl(\Li_r-\Li_u\bigr)e^{T(r-u)\Li_u}\dot\rho_u.
\]
Integrating from $r=u$ to $r=s$ yields the Duhamel comparison identity
\[
\begin{aligned}
U_T(s,u)\dot\rho_u
&=e^{T(s-u)\Li_u}\dot\rho_u\\
&\quad+T\int_u^s U_T(s,r)\bigl(\Li_r-\Li_u\bigr)e^{T(r-u)\Li_u}\dot\rho_u\,dr.
\end{aligned}
\]
Since $U_T(s,r)$ is CPTP, it is a contraction in trace norm ($\|U_T(s,r)\|_{1\to 1}\le 1$). Moreover, $\Tr(e^{T(r-u)\Li_u}\dot\rho_u)=0$, and by the fundamental theorem of calculus $\|(\Li_r-\Li_u)X\|_1\le L_N^{\mathrm{tr}=0}(r-u)\|X\|_1$ for every traceless $X$. Hence
\[
\begin{aligned}
\|U_T(s,u)\dot\rho_u\|_1
&\le \|e^{T(s-u)\Li_u}\dot\rho_u\|_1\\
&\quad+T\,L_N^{\mathrm{tr}=0}\int_u^s (r-u)\|e^{T(r-u)\Li_u}\dot\rho_u\|_1\,dr.
\end{aligned}
\]
Substituting this estimate into~\eqref{eq:ad-variation-zeroth} and changing variables to $\tau=T(s-u)$ in the first term and $\tau=T(r-u)$ in the second gives
\[
\begin{aligned}
\|\sigma_T(s)-\rho_s\|_1
&\le \frac1T\int_0^{Ts}\min\{B_N,C_Ne^{-\lambda\tau}\}\,d\tau\\
&\quad+\frac{s\,L_N^{\mathrm{tr}=0}}{T}\\
&\qquad\times\int_0^\infty \tau\min\{B_N,C_Ne^{-\lambda\tau}\}\,d\tau.
\end{aligned}
\]
With $t_*=\lambda^{-1}\log(C_N/B_N)\ge 0$, the first integral is bounded by $\frac{B_N}{\lambda}(1+\log(C_N/B_N))$ as in Proposition~\ref{prop:iu-drazin}, while the second evaluates to
\[
\begin{aligned}
&\int_0^{t_*}B_N\tau\,d\tau+\int_{t_*}^\infty C_N\tau e^{-\lambda\tau}\,d\tau\\
&=\frac{B_N t_*^2}{2}+C_Ne^{-\lambda t_*}\!\left(\frac{t_*}{\lambda}+\frac{1}{\lambda^2}\right)\\
&=\frac{B_N}{\lambda^2}\Bigg[1+\log\frac{C_N}{B_N}\\
&\qquad\quad+\frac12\!\left(\log\frac{C_N}{B_N}\right)^2\Bigg],
\end{aligned}
\]
which proves~\eqref{eq:iu-unconditional}.
\end{proof}

\subsubsection{Refined \texorpdfstring{$O(1/T^2)$}{O(1/T\textasciicircum 2)} remainder under driven relaxation}

One can obtain an explicit $O(1/T^2)$ remainder bound if the system satisfies a further assumption: there exists a nonnegative $k_N\in L^1([0,\infty))$, independent of $T$, such that for all $0\le r\le s\le 1$,
\begin{equation}
\normm{U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)}{1}
\le k_{N}\!\left(T(s-r)\right),
\end{equation}
or, in the local version, if there exists a nonnegative $k_{|A|}\in L^1([0,\infty))$, independent of $N$ and $T$, such that for all observables $O_A$ supported on $A$,
\begin{equation}
\abs{\Tr\!\left(O_A\,U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)\right)}
\le k_{|A|}\!\left(T(s-r)\right)\|O_A\|_\infty.
\end{equation}

The $L^1$ norm of $k_N$ or $k_{\abs{A}}$ then controls the second-order error term. In the gapped detailed-balanced case, recall from Eq.~\eqref{eq:dbDrivenRelaxation} that
\[
\normm{U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)}{1}
\le D_*\,e^{-\Delta_* T(s-r)/2},
\]
for which $k_N(t)=D_*e^{-\Delta_* t/2}$ and $\|k_N\|_{L^1}=2D_*/\Delta_*$.

Unless otherwise stated in this subsection, we assume that the path is $C^2$ and satisfies $\dot\rho_0=0$, which removes the initial transient $-\frac1T U_T(s,0)\Li_0^\#\dot\rho_0$ from~\eqref{eq:ad-exact-first-order}.

\begin{prop}[Local $O(1/T^2)$ expansion under LIU]\label{prop:liu-second-order}
Assume LIU~\eqref{eq:liu-def} and $\dot\rho_0=0$. Suppose further that for a region $A\subset\La$ there exists a nonnegative $k_{|A|}\in L^1([0,\infty))$, independent of $N$ and $T$, such that for all $0\le r\le s\le 1$ and all observables $O_A$ supported on $A$,
\begin{equation}
\abs{\Tr\!\left(O_A\,U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)\right)}
\le k_{|A|}\!\left(T(s-r)\right)\|O_A\|_\infty.
\label{eq:liu-driven-envelope}
\end{equation}
Then, uniformly in $s\in[0,1]$,
\[
\boxed{
\abs{\Tr\!\left(O_A\!\left[\sigma_T(s)-\rho_s-\frac1T\Li_s^\#\dot\rho_s\right]\right)}
\le \frac{\|k_{|A|}\|_{L^1}}{T^2}\,\|O_A\|_\infty,
}
\]
and consequently the reduced tracking error satisfies
\[
\boxed{
\sup_{s\in[0,1]}\normm{\Tr_{A^c}(\sigma_T(s)-\rho_s)}{1}
\le \frac{C(|A|)}{\lambda T}+\frac{\|k_{|A|}\|_{L^1}}{T^2}.
}
\]
\end{prop}

\begin{proof}
Using~\eqref{eq:ad-exact-first-order} with $\dot\rho_0=0$, the bound~\eqref{eq:liu-driven-envelope}, and the change of variables $t=T(s-r)$ gives
\[
\begin{aligned}
\abs{\Tr(O_A R_T(s))}
&\le \frac{\|O_A\|_\infty}{T}\int_0^s k_{|A|}\bigl(T(s-r)\bigr)\,dr\\
&\le \frac{\|O_A\|_\infty}{T^2}\int_0^\infty k_{|A|}(t)\,dt.
\end{aligned}
\]
Taking the supremum over $\|O_A\|_\infty\le 1$ and combining with Proposition~\ref{prop:iu-drazin} proves both estimates.
\end{proof}

Similarly, for the global state:

\begin{thm}[Global $O(1/T^2)$ expansion under IU]\label{thm:iu-second-order}
Assume global IU~\eqref{eq:iu-def} with $B_N=\sup_s\|\dot\rho_s\|_1>0$ and $\dot\rho_0=0$. Suppose further that there exists a nonnegative $k_N\in L^1([0,\infty))$, independent of $T$, such that for all $0\le r\le s\le 1$,
\begin{equation}
\normm{U_T(s,r)\,\partial_r(\Li_r^\#\dot\rho_r)}{1}
\le k_N\!\left(T(s-r)\right).
\label{eq:transportSecondOrderError}
\end{equation}
Then, uniformly in $s\in[0,1]$,
\[
\boxed{
\normm{\sigma_T(s)-\rho_s-\frac1T\Li_s^\#\dot\rho_s}{1}
\le \frac{\|k_N\|_{L^1}}{T^2},
}
\]
and in particular
\[
\boxed{
\sup_{s\in[0,1]}\|\sigma_T(s)-\rho_s\|_1
\le \frac{B_N}{\lambda T}\!\left(1+\log\frac{C_N}{B_N}\right)
+\frac{\|k_N\|_{L^1}}{T^2}.
}
\]
When $B_N=O(1)$ and $C_N=\poly(N)$, this yields $\sup_s\|\sigma_T(s)-\rho_s\|_1\le O(\frac{\log N}{T})+\frac{\|k_N\|_{L^1}}{T^2}$.
\end{thm}

\subsubsection{Comparison of infinitesimal uniformity with uniformity}\label{sec:uniformity-comparison}

Local uniformity states that the parameter space is covered by balls $\{B_i\}_i$ such that for every $\rho\in B_i$ (with parent Lindbladian $\Li$) and every $\rho'\in B_i$, every $A\subset\La$, and every observable $O_A$ supported on $A$,
\[
\abs{\Tr\!\left(O_A\bigl(e^{t\Li}\rho'-\rho\bigr)\right)}
\le C(|A|)\,\|O_A\|_\infty\,e^{-\lambda t}.
\]

Suppose the path of stationary states $\rho_s$ is $C^2$ and satisfies a uniform linearization-error control: for $|u-s|\le\epsilon$,
\begin{equation}
\abs{\Tr\!\left[O_A e^{t\Li_s}\ddot\rho_u\right]}
\le M(|A|)\,\|O_A\|_\infty,
\label{eq:linearizationError}
\end{equation}
with $M(|A|)$ independent of $N,s,u,t$.

Given $s\in[0,1]$, choose $\sigma\in\{+1,-1\}$ so that $s+\sigma\delta\in[0,1]$ for all $\delta\in(0,\frac12]$ (take $\sigma=+1$ for $s\le\frac12$ and $\sigma=-1$ for $s>\frac12$). Suppose there exists a uniform parameter radius $\delta_0\in(0,\min\{\epsilon,\frac12\}]$ (independent of $N$ and $s$) such that $\rho_{s+\sigma\delta}$ lies in the uniformity ball around $\rho_s$ for all $\delta\in(0,\delta_0]$. By Taylor's theorem,
\[
\rho_{s+\sigma\delta}
=\rho_s+\sigma\delta\,\dot\rho_s
+\int_0^\delta (\delta-u)\,\ddot\rho_{s+\sigma u}\,du.
\]
Hence
\[
\begin{aligned}
\abs{\Tr\!\left[O_A e^{t\Li_s}\dot\rho_s\right]}
&\le \|O_A\|_\infty\Bigg(
\underbrace{\frac{C(|A|)e^{-\lambda t}}{\delta}}_{\text{uniformity}}\\
&\qquad\qquad+\underbrace{\frac{M(|A|)}{2}\delta}_{\text{linearization error}}
\Bigg).
\end{aligned}
\]
Choosing $\delta=\delta_0\,e^{-\lambda t/2}$ yields LIU with decay rate $\lambda/2$:
\[
\boxed{
\begin{gathered}
\textit{Uniformity along the path}\\
+\ \textit{Linearization error control~\eqref{eq:linearizationError}}\\
\Longrightarrow\quad \textit{LIU}.
\end{gathered}
}
\]
For paths satisfying~\eqref{eq:linearizationError}, LIU is strictly weaker than local uniformity along the path: it requires fast relaxation of the tangent perturbation $\dot\rho_s$ while allowing higher-order variations of $\rho_s$ to excite arbitrarily slow modes.

\subsubsection{Infinitesimal uniformity implies LPPL}\label{sec:liu-lppl}

Suppose the generator changes only in a region $B\subset\La$, $\dot\Li_s=\dot\Li_{s,B}$, and consider any observable $O_A$ supported on $A\subset\La$ at distance $d=\dist(A,B)$. Assume:
\begin{enumerate}
\item LIU along the path:
\[
\abs{\Tr\!\left[O_A e^{t\Li_s}\dot\rho_s\right]}
\le C(|A|)\,\|O_A\|_\infty\,e^{-\lambda t}.
\]
\item Exponential Lieb--Robinson bound:
\[
\normm{\dot\Li_{s,B}^* e^{t\Li_s^*}O_A}{\infty}
\le K_{A,B}\,\|O_A\|_\infty\,e^{-\mu(d-vt)}.
\]
\end{enumerate}
Then, uniformly in $s\in[0,1]$,
\[
\boxed{
\normm{\partial_s\rho_{s,A}}{1}
\le \left(C(|A|)+\frac{K_{A,B}}{\mu v}\right)e^{-d/\xi},
\qquad \xi=\frac1\mu+\frac v\lambda,
}
\]
and by integrating over $s\in[0,1]$,
\[
\boxed{
\|\rho_{1,A}-\rho_{0,A}\|_1
\le \left(C(|A|)+\frac{K_{A,B}}{\mu v}\right)e^{-\dist(A,B)/\xi}.
}
\]

\begin{proof}
Splitting $\dot\rho_s=-\Li_s^\#\dot\Li_s\rho_s=\int_0^\infty e^{t\Li_s}\dot\Li_s\rho_s\,dt$ at $t^*>0$,
\[
\dot\rho_s
=\int_0^{t^*}e^{t\Li_s}\dot\Li_s\rho_s\,dt
+\int_{t^*}^\infty e^{t\Li_s}\dot\Li_s\rho_s\,dt.
\]
For the first integral, the Lieb--Robinson bound gives
\[
\begin{aligned}
&\abs{\int_0^{t^*}\Tr\!\left[O_A e^{t\Li_s}\dot\Li_s\rho_s\right]dt}\\
&\le \int_0^{t^*}\normm{\dot\Li_{s,B}^*e^{t\Li_s^*}O_A}{\infty}\,dt\\
&\le K_{A,B}\|O_A\|_\infty\int_0^{t^*}e^{-\mu(d-vt)}\,dt\\
&\le \frac{K_{A,B}}{\mu v}\|O_A\|_\infty\\
&\quad\times e^{-\mu(d-vt^*)}.
\end{aligned}
\]
For the second integral, shifting $t=t^*+u$ yields the exact identity
\[
\begin{aligned}
\int_{t^*}^\infty e^{t\Li_s}\dot\Li_s\rho_s\,dt
&=e^{t^*\Li_s}\int_0^\infty e^{u\Li_s}\dot\Li_s\rho_s\,du\\
&=e^{t^*\Li_s}\dot\rho_s.
\end{aligned}
\]
Applying LIU at time $t^*$ therefore gives
\[
\begin{aligned}
\abs{\int_{t^*}^\infty\Tr\!\left[O_A e^{t\Li_s}\dot\Li_s\rho_s\right]dt}
&=\abs{\Tr\!\left[O_A e^{t^*\Li_s}\dot\rho_s\right]}\\
&\le C(|A|)\|O_A\|_\infty\,e^{-\lambda t^*}.
\end{aligned}
\]
Choosing $t^*=\mu d/(\lambda+\mu v)$ so that $\mu(d-vt^*)=\lambda t^*=d/\xi$ with $\xi=\frac1\mu+\frac v\lambda$, and taking the supremum over $\|O_A\|_\infty\le 1$, yields the claimed bounds.
\end{proof}

\subsection{Volume-independent local adiabatic theorem for extensive drives}\label{sec:local-extensive-adiabatic}

Theorem~\ref{thm:iu-unconditional} requires only global IU, but for an \emph{extensive} drive $\dot\Li_s=\sum_{Z\subset\La}\dot\Li_{s,Z}$ acting across the entire lattice $\La$, the global norm $L_N^{\mathrm{tr}=0}$ scales as $\Theta(N)$. We now show that for local observables $O_A$, combining dissipative Lieb--Robinson bounds~\cite{Poulin_2010,barthel_quasilocality_2012,nachtergaele_lieb-robinson_2011} with a local freezing estimate yields an unconditional, volume-independent adiabatic theorem requiring neither detailed balance, nor a spectral gap, nor rapid mixing, nor any decay hypothesis on the time-dependent propagator $U_T(s,r)$. Specifically, convergence holds under \emph{arbitrary} uniform local relaxation $\phi_A(t)\to 0$ (including gapless, diffusive/polynomial, and stretched-exponential regimes) restricted to any dynamically invariant class of states $\mathcal{K}$ (such as a strong-symmetry sector or an invariant order cone).

Let $\La$ be a $d$-dimensional lattice of size $N=|\La|$ with metric $\dist$ and polynomial growth $|B_r(x)|\le \kappa(1+r)^d$ for $B_r(x):=\{y\in\La:\dist(y,x)\le r\}$. Consider a $C^1$ family of local Lindbladians $\Li_s=\sum_{Z\subset\La}\Li_{s,Z}$ (with $\Li_{s,Z}^*(\Id)=0$ and $\Li_s(\rho_s)=0$) satisfying:
\begin{enumerate}
\item \emph{Uniformly bounded local drive rate:}
\begin{equation}
\sup_{s\in[0,1]}\,\sup_{x\in\La}\sum_{Z\ni x}\bigl\|\dot\Li_{s,Z}^*\bigr\|_{\infty\to\infty}\le \dot J<\infty.
\label{eq:local-drive-rate}
\end{equation}
\item \emph{Dissipative Lieb--Robinson bounds:} for every $A\subset\La$, $R\ge 0$, $0\le r\le s\le 1$, $t\ge 0$, and observable $O_A$ supported on $A$, let $A_R:=\{x\in\La:\dist(x,A)\le R\}$, and let $U_T^{(A_R)}(s,r)$ and $e^{t\Li_s^{(A_R)}}$ denote the CPTP propagators generated by $\sum_{Z\subset A_R}\Li_{q,Z}$ and $\sum_{Z\subset A_R}\Li_{s,Z}$, respectively. There exist $C_{\mathrm{LR}},\mu,v>0$ (independent of $N,T,s,r,t$) such that
\begin{align}
&\bigl\lVert U_T(s,r)^*(O_A)-U_T^{(A_R)}(s,r)^*(O_A)\bigr\rVert_\infty\\
&\quad\le C_{\mathrm{LR}}\,|A|\,\|O_A\|_\infty\,e^{-\mu(R-vT(s-r))},
\label{eq:dissipative-lr}\\
&\bigl\lVert e^{t\Li_s^*}(O_A)-e^{t\Li_s^{(A_R)*}}(O_A)\bigr\rVert_\infty\\
&\quad\le C_{\mathrm{LR}}\,|A|\,\|O_A\|_\infty\,e^{-\mu(R-vt)}.
\label{eq:dissipative-lr-frozen}
\end{align}
\end{enumerate}

\begin{lem}[Local freezing and static comparison of driven Lindblad dynamics]\label{lem:local-freezing}
Under~\eqref{eq:local-drive-rate}--\eqref{eq:dissipative-lr-frozen}, let
\[
C_{\mathrm{fr}}:=\kappa\,2^{d-1}\!\left(1+C_{\mathrm{LR}}\sum_{k=1}^\infty(1+k)^d e^{-\mu(k-1)}\right),
\]
which depends only on $(d,\kappa,\mu,C_{\mathrm{LR}})$ and is independent of $N,s,u,T$. Then, for every finite region $A\subset\La$ and every observable $O_A$ supported on $A$:
\begin{enumerate}
\item[(a)] \emph{Driven-to-frozen comparison:} for all $0\le u\le s\le 1$ with physical duration $\tau:=T(s-u)$,
\begin{equation}
\begin{aligned}
&\normm{U_T(s,u)^*(O_A)-e^{\tau\Li_u^*}(O_A)}{\infty}\\
&\quad\le C_{\mathrm{fr}}\,|A|^2\,\dot J\,\|O_A\|_\infty\,\frac{\tau^2(1+v\tau)^d}{T}.
\end{aligned}
\label{eq:local-freezing}
\end{equation}
\item[(b)] \emph{Frozen-to-frozen comparison:} for all $u,s\in[0,1]$ and all $\tau\ge 0$,
\begin{equation}
\begin{aligned}
&\normm{e^{\tau\Li_s^*}(O_A)-e^{\tau\Li_u^*}(O_A)}{\infty}\\
&\quad\le 2C_{\mathrm{fr}}\,|A|^2\,\dot J\,\|O_A\|_\infty\,|s-u|\,\tau(1+v\tau)^d.
\end{aligned}
\label{eq:local-freezing-static}
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
If $A=\emptyset$, then $O_A\propto\Id$ and both sides vanish identically; assume henceforth that $|A|\ge 1$.

\emph{Part~(a):} For $r\in[u,s]$, set $f(r):=e^{T(r-u)\Li_u^*}U_T(s,r)^*(O_A)$. Since $\partial_r U_T(s,r)=-T\,U_T(s,r)\Li_r$, taking the Hilbert--Schmidt adjoint gives $\partial_r U_T(s,r)^*=-T\,\Li_r^*U_T(s,r)^*$, and hence
\[
\partial_r f(r)=-T\,e^{T(r-u)\Li_u^*}\bigl(\Li_r^*-\Li_u^*\bigr)U_T(s,r)^*(O_A).
\]
Integrating from $r=u$ to $r=s$ and using that $e^{T(r-u)\Li_u^*}$ is unital and completely positive (hence a contraction in $\|\cdot\|_\infty$) yields
\begin{equation}
\begin{aligned}
&\normm{U_T(s,u)^*(O_A)-e^{\tau\Li_u^*}(O_A)}{\infty}\\
&\qquad\le T\int_u^s \sum_{Z\subset\La}
\normm{\bigl(\Li_{r,Z}^*-\Li_{u,Z}^*\bigr)U_T(s,r)^*(O_A)}{\infty}\,dr.
\end{aligned}
\label{eq:freezing-duhamel}
\end{equation}
Fix $r\in[u,s]$ and put $t_r:=T(s-r)\ge 0$ and $d_Z:=\dist(Z,A)$. By the fundamental theorem of calculus,
\[
\normm{\Li_{r,Z}^*-\Li_{u,Z}^*}{\infty\to\infty}
\le \int_u^r \normm{\dot\Li_{q,Z}^*}{\infty\to\infty}\,dq.
\]
\begin{itemize}
\item For $d_Z\le vt_r+1$, contractivity $\|U_T(s,r)^*(O_A)\|_\infty\le\|O_A\|_\infty$ gives
\[
\begin{aligned}
&\normm{\bigl(\Li_{r,Z}^*-\Li_{u,Z}^*\bigr)U_T(s,r)^*(O_A)}{\infty}\\
&\quad\le \|O_A\|_\infty\int_u^r \normm{\dot\Li_{q,Z}^*}{\infty\to\infty}\,dq.
\end{aligned}
\]
By definition of $d_Z=\min_{x\in Z,\,y\in A}\dist(x,y)$, every such $Z$ contains at least one site $x\in A_{vt_r+1}$. Interchanging the nonnegative sum over $Z$ with $\int_u^r dq$ and using~\eqref{eq:local-drive-rate} at each fixed $q\in[u,r]$ yields
\begin{align*}
&\sum_{d_Z\le vt_r+1}\normm{\bigl(\Li_{r,Z}^*-\Li_{u,Z}^*\bigr)U_T(s,r)^*(O_A)}{\infty}\\
&\qquad\le \|O_A\|_\infty\int_u^r \sum_{x\in A_{vt_r+1}}\sum_{Z\ni x}\normm{\dot\Li_{q,Z}^*}{\infty\to\infty}\,dq\\
&\qquad\le |A_{vt_r+1}|\,\dot J\,(r-u)\,\|O_A\|_\infty.
\end{align*}
Since $|A_{vt_r+1}|\le \kappa|A|(2+vt_r)^d\le \kappa 2^d|A|(1+vt_r)^d$, the sum over $d_Z\le vt_r+1$ is bounded by $\kappa 2^d|A|\dot J(r-u)(1+vt_r)^d\|O_A\|_\infty$.
\item For $d_Z>vt_r+1$, choose $R:=d_Z-1>vt_r$ so that $Z\cap A_R=\emptyset$. Because $\Li_{q,Z}^*$ acts nontrivially only on $Z$ and obeys $\Li_{q,Z}^*(\Id)=0$, it annihilates $U_T^{(A_R)}(s,r)^*(O_A)$ exactly. Inserting and subtracting $U_T^{(A_R)}(s,r)^*(O_A)$ and applying~\eqref{eq:dissipative-lr} gives
\[
\begin{aligned}
&\normm{\bigl(\Li_{r,Z}^*-\Li_{u,Z}^*\bigr)U_T(s,r)^*(O_A)}{\infty}\\
&\qquad\le C_{\mathrm{LR}}|A|\|O_A\|_\infty\,e^{-\mu(d_Z-1-vt_r)}\\
&\qquad\quad\times\int_u^r\normm{\dot\Li_{q,Z}^*}{\infty\to\infty}\,dq.
\end{aligned}
\]
Partitioning $d_Z>vt_r+1$ into shells $vt_r+k<d_Z\le vt_r+k+1$ ($k\in\NN_{\ge 1}$), every $Z$ in the $k$-th shell contains at least one site $x\in A_{vt_r+k+1}$, where $|A_{vt_r+k+1}|\le \kappa|A|(2+vt_r+k)^d\le \kappa 2^d|A|(1+vt_r)^d(1+k)^d$ and $e^{-\mu(d_Z-1-vt_r)}\le e^{-\mu(k-1)}$. Interchanging $\sum_Z$ with $\int_u^r dq$ and applying~\eqref{eq:local-drive-rate} at each fixed $q$ bounds the tail contribution by
\[
\begin{aligned}
&\kappa 2^d C_{\mathrm{LR}}\!\left(\sum_{k=1}^\infty (1+k)^d e^{-\mu(k-1)}\right)\\
&\qquad\times|A|^2\dot J(r-u)(1+vt_r)^d\|O_A\|_\infty.
\end{aligned}
\]
\end{itemize}
Combining both contributions (using $|A|\le |A|^2$) gives
\begin{equation}
\begin{aligned}
&\sum_{Z\subset\La}\normm{\bigl(\Li_{r,Z}^*-\Li_{u,Z}^*\bigr)U_T(s,r)^*(O_A)}{\infty}\\
&\quad\le 2C_{\mathrm{fr}}\,|A|^2\,\dot J\,(r-u)\,(1+vt_r)^d\,\|O_A\|_\infty.
\end{aligned}
\label{eq:freezing-integrand}
\end{equation}
Substituting $t=T(r-u)\in[0,\tau]$ into~\eqref{eq:freezing-duhamel} yields
\[
\begin{aligned}
&2T\int_u^s (r-u)\bigl(1+vT(s-r)\bigr)^d\,dr\\
&\quad=\frac{2}{T}\int_0^\tau t\bigl(1+v(\tau-t)\bigr)^d\,dt\\
&\quad\le \frac{\tau^2(1+v\tau)^d}{T},
\end{aligned}
\]
establishing~\eqref{eq:local-freezing}.

\emph{Part~(b):} For $t\in[0,\tau]$, set $g(t):=e^{t\Li_u^*}e^{(\tau-t)\Li_s^*}(O_A)$, so that $g(0)=e^{\tau\Li_s^*}(O_A)$, $g(\tau)=e^{\tau\Li_u^*}(O_A)$, and $g'(t)=e^{t\Li_u^*}(\Li_u^*-\Li_s^*)e^{(\tau-t)\Li_s^*}(O_A)$. Using contractivity of $e^{t\Li_u^*}$,
\[
\begin{aligned}
&\normm{e^{\tau\Li_s^*}(O_A)-e^{\tau\Li_u^*}(O_A)}{\infty}\\
&\quad\le \int_0^\tau \sum_{Z\subset\La}
\normm{\bigl(\Li_{s,Z}^*-\Li_{u,Z}^*\bigr)e^{(\tau-t)\Li_s^*}(O_A)}{\infty}\,dt.
\end{aligned}
\]
Repeating the exact shell decomposition of Part~(a) at each $t\in[0,\tau]$ with $t':=\tau-t$, $\|\Li_{s,Z}^*-\Li_{u,Z}^*\|_{\infty\to\infty}\le\int_{\min\{u,s\}}^{\max\{u,s\}}\|\dot\Li_{q,Z}^*\|_{\infty\to\infty}\,dq$, and the frozen Lieb--Robinson bound~\eqref{eq:dissipative-lr-frozen} bounds the integrand by $2C_{\mathrm{fr}}|A|^2\dot J|s-u|(1+v(\tau-t))^d\|O_A\|_\infty$. Integrating over $t\in[0,\tau]$ gives $\int_0^\tau(1+v(\tau-t))^d\,dt\le\tau(1+v\tau)^d$, proving~\eqref{eq:local-freezing-static}.
\end{proof}

\begin{mydef}[$\mathcal{K}$-restricted uniform local mixing]\label{def:ulm-k}
Let $\mathcal{K}$ be a subset of density matrices on $\Hil_\La$ such that:
\begin{enumerate}
\item[(i)] $\rho_s\in\mathcal{K}$ for every $s\in[0,1]$, and
\item[(ii)] the driven trajectory remains in $\mathcal{K}$, i.e.\ $\sigma_T(u)=U_T(u,0)\rho_0\in\mathcal{K}$ for all $u\in[0,1]$ and all $T>0$. (This holds automatically whenever $\mathcal{K}$ is closed and forward-invariant under every frozen semigroup $e^{t\Li_s}$, $s\in[0,1]$, $t\ge 0$.)
\end{enumerate}
We say that the path $s\in[0,1]\mapsto(\Li_s,\rho_s)$ satisfies \emph{$\mathcal{K}$-restricted uniform local mixing} with rate family $\{\phi_A\}_{A\subset\La}$ if for every finite region $A\subset\La$ there exists a nonincreasing function $\phi_A:[0,\infty)\to[0,\infty)$ (independent of $N,s,T$) satisfying $\lim_{t\to\infty}\phi_A(t)=0$ such that for all $s\in[0,1]$, all $\sigma\in\mathcal{K}$, every observable $O_A$ supported on $A$, and all $t\ge 0$,
\begin{equation}
\abs{\Tr\!\Bigl(O_A\bigl(e^{t\Li_s}\sigma-\rho_s\bigr)\Bigr)}
\le \|O_A\|_\infty\,\phi_A(t).
\label{eq:ulm-k}
\end{equation}
\end{mydef}

Definition~\ref{def:ulm-k} is strictly weaker than rapid mixing~\cite{cubitt_stability_2015,lucia_rapid_2015} in two independent ways: it requires neither exponential decay nor a spectral gap (any decay $\phi_A(t)\to 0$, including slow polynomial/diffusive relaxation, is allowed), and it requires neither primitivity nor global mixing (restricting to a dynamically invariant class $\mathcal{K}$ accommodates degenerate steady-state manifolds with fixed strong symmetries or invariant order cones).

\begin{thm}[Volume-independent local adiabatic theorem for extensive drives]\label{thm:ulm-local-adiabatic}
Let $s\in[0,1]\mapsto(\Li_s,\rho_s)$ be a $C^1$ path of local Lindbladians on a $d$-dimensional lattice satisfying~\eqref{eq:local-drive-rate}--\eqref{eq:dissipative-lr-frozen} and $\mathcal{K}$-restricted uniform local mixing (Definition~\ref{def:ulm-k}) with rate family $\{\phi_A\}$. Then, for every finite region $A\subset\La$, every total evolution time $T>0$, and every auxiliary timescale $\tau>0$,
\begin{equation}
\boxed{
\begin{aligned}
&\sup_{s\in[0,1]}\normm{\Tr_{A^c}\!\bigl(\sigma_T(s)-\rho_s\bigr)}{1}\\
&\quad\le 3C_{\mathrm{fr}}\,|A|^2\,\dot J\,\frac{\tau^2(1+v\tau)^d}{T}
+2\,\phi_A(\tau).
\end{aligned}
}
\label{eq:ulm-adiabatic-bound}
\end{equation}
In particular, optimizing $\tau=\tau(T)\to\infty$ with $\tau(T)^{d+2}/T\to 0$ yields $\sup_{s\in[0,1]}\|\Tr_{A^c}(\sigma_T(s)-\rho_s)\|_1\to 0$ as $T\to\infty$, with constants completely independent of the system size $N$.
\end{thm}

\begin{proof}
Fix a finite region $A\subset\La$, $T>0$, $\tau>0$, $s\in[0,1]$, and an arbitrary observable $O_A$ supported on $A$ with $\|O_A\|_\infty\le 1$. We distinguish two cases.

\emph{Case~1 ($Ts\ge\tau$):} Set $u:=s-\tau/T\in[0,s]$, so that $T(s-u)=\tau$ and $\sigma_T(s)=U_T(s,u)\sigma_T(u)$. Decompose
\begin{align*}
\Tr\!\bigl(O_A[\sigma_T(s)-\rho_s]\bigr)
&=\Tr\!\bigl([U_T(s,u)^*-e^{\tau\Li_u^*}](O_A)\,\sigma_T(u)\bigr)\\
&\quad+\Tr\!\bigl(O_A[e^{\tau\Li_u}\sigma_T(u)-\rho_u]\bigr)\\
&\quad+\Tr\!\bigl(O_A[\rho_u-\rho_s]\bigr).
\end{align*}
By Lemma~\ref{lem:local-freezing}(a) (using $\|\sigma_T(u)\|_1=1$), the first term is bounded in magnitude by $C_{\mathrm{fr}}|A|^2\dot J\,\tau^2(1+v\tau)^d/T$. Since $\sigma_T(u)\in\mathcal{K}$, the second term is bounded by $\phi_A(\tau)$ via~\eqref{eq:ulm-k}. For the third term, using $e^{\tau\Li_u}\rho_u=\rho_u$, write
\[
\rho_u-\rho_s
=\bigl(e^{\tau\Li_u}-e^{\tau\Li_s}\bigr)\rho_u
+\bigl(e^{\tau\Li_s}\rho_u-\rho_s\bigr).
\]
Applying Lemma~\ref{lem:local-freezing}(b) (with $|s-u|=\tau/T$ and $\|\rho_u\|_1=1$) to the first piece and~\eqref{eq:ulm-k} (using $\rho_u\in\mathcal{K}$) to the second gives
\[
\abs{\Tr\!\bigl(O_A[\rho_u-\rho_s]\bigr)}
\le 2C_{\mathrm{fr}}\,|A|^2\,\dot J\,\frac{\tau^2(1+v\tau)^d}{T}
+\phi_A(\tau).
\]
Summing all three bounds yields
\begin{equation}
\begin{aligned}
&\abs{\Tr\!\bigl(O_A[\sigma_T(s)-\rho_s]\bigr)}\\
&\quad\le 3C_{\mathrm{fr}}\,|A|^2\,\dot J\,\frac{\tau^2(1+v\tau)^d}{T}
+2\,\phi_A(\tau).
\end{aligned}
\label{eq:ulm-pointwise}
\end{equation}

\emph{Case~2 ($Ts<\tau$):} Set $\tau':=Ts\in[0,\tau)$. Since $\sigma_T(0)=\rho_0$ and $e^{\tau'\Li_0}\rho_0=\rho_0$,
\begin{align*}
\Tr\!\bigl(O_A[\sigma_T(s)-\rho_s]\bigr)
&=\Tr\!\bigl([U_T(s,0)^*-e^{\tau'\Li_0^*}](O_A)\,\rho_0\bigr)\\
&\quad+\Tr\!\bigl(O_A[\rho_0-\rho_s]\bigr).
\end{align*}
By Lemma~\ref{lem:local-freezing}(a) with duration $\tau'<\tau$, the first term is at most $C_{\mathrm{fr}}|A|^2\dot J\,(\tau')^2(1+v\tau')^d/T\le C_{\mathrm{fr}}|A|^2\dot J\,\tau^2(1+v\tau)^d/T$. Writing $\rho_0-\rho_s=(e^{\tau\Li_0}-e^{\tau\Li_s})\rho_0+(e^{\tau\Li_s}\rho_0-\rho_s)$ and applying Lemma~\ref{lem:local-freezing}(b) (using $s<\tau/T$) together with~\eqref{eq:ulm-k} (since $\rho_0\in\mathcal{K}$) bounds the second term by $2C_{\mathrm{fr}}|A|^2\dot J\,\tau^2(1+v\tau)^d/T+\phi_A(\tau)$, which again implies~\eqref{eq:ulm-pointwise}.

Since $\sigma_T(s)-\rho_s$ is Hermitian, taking the supremum of~\eqref{eq:ulm-pointwise} over all $O_A$ supported on $A$ with $\|O_A\|_\infty\le 1$ gives $\|\Tr_{A^c}(\sigma_T(s)-\rho_s)\|_1$ on the left-hand side; taking the supremum over $s\in[0,1]$ proves~\eqref{eq:ulm-adiabatic-bound}.
\end{proof}

Notice that Theorem~\ref{thm:ulm-local-adiabatic} requires no separate smoothness assumption on $\partial_s\rho_{s,A}$: local continuity of the stationary path along $s\in[0,1]$ is derived automatically inside the proof from~\eqref{eq:local-freezing-static} and~\eqref{eq:ulm-k} (extending the rapid-mixing stability mechanism of~\cite{cubitt_stability_2015} to arbitrary relaxation rates $\phi_A$). Specializing the choice of $\tau(T)$ immediately yields explicit volume-independent adiabatic rates across mixing regimes.

\begin{cor}[Explicit local adiabatic rates across mixing regimes]\label{cor:mixing-rates}
Under the hypotheses of Theorem~\ref{thm:ulm-local-adiabatic}, for every fixed finite region $A\subset\La$ (with constants independent of $N$):
\begin{enumerate}
\item[(a)] \emph{Local exponential / rapid mixing:} if $\phi_A(t)=C(|A|)e^{-\lambda t}$ ($\lambda>0$), choosing $\tau=\lambda^{-1}\log T$ ($T>1$) yields
\[
\sup_{s\in[0,1]}\normm{\Tr_{A^c}\!\bigl(\sigma_T(s)-\rho_s\bigr)}{1}
=O\!\left(\frac{(\log T)^{d+2}}{T}\right).
\]
\item[(b)] \emph{Stretched-exponential mixing:} if $\phi_A(t)=C(|A|)e^{-ct^\beta}$ ($c>0$, $\beta\in(0,1)$), choosing $\tau=(c^{-1}\log T)^{1/\beta}$ ($T>1$) yields
\[
\sup_{s\in[0,1]}\normm{\Tr_{A^c}\!\bigl(\sigma_T(s)-\rho_s\bigr)}{1}
=O\!\left(\frac{(\log T)^{(d+2)/\beta}}{T}\right).
\]
\item[(c)] \emph{Polynomial / diffusive mixing (gapless):} if $\phi_A(t)=C(|A|)(1+t)^{-\alpha}$ for any $\alpha>0$, choosing $\tau=T^{1/(\alpha+d+2)}$ ($T\ge 1$) yields
\[
\sup_{s\in[0,1]}\normm{\Tr_{A^c}\!\bigl(\sigma_T(s)-\rho_s\bigr)}{1}
=O\!\left(T^{-\frac{\alpha}{\alpha+d+2}}\right).
\]
\item[(d)] \emph{Arbitrary uniform local mixing:} for any $\phi_A(t)\to 0$, choosing $\tau=T^{1/(2(d+2))}$ ($T\ge 1$) yields
\[
\begin{aligned}
&\sup_{s\in[0,1]}\normm{\Tr_{A^c}\!\bigl(\sigma_T(s)-\rho_s\bigr)}{1}\\
&\quad=O\!\left(T^{-1/2}+\phi_A\!\bigl(T^{\frac{1}{2(d+2)}}\bigr)\right)
\to 0.
\end{aligned}
\]
\end{enumerate}
\end{cor}

\begin{remark}\label{rem:convexity-obstruction}
Several conceptual features of Theorem~\ref{thm:ulm-local-adiabatic} merit emphasis:
\begin{enumerate}
\item \emph{Tracking vs.\ state preparation:} Under rapid mixing (Corollary~\ref{cor:mixing-rates}(a)), preparing the endpoint state $\rho_1$ alone is exponentially faster via a direct quench $e^{t\Li_1}$. Theorem~\ref{thm:ulm-local-adiabatic} instead guarantees volume-independent \emph{adiabatic tracking along the entire trajectory} $s\mapsto\rho_s$ (relevant to adiabatic pumping, cyclic thermodynamic protocols, and mixed-state phase paths), and remains nontrivial even for state preparation in the slow/polynomial regimes~(c)--(d).
\item \emph{Invariant classes $\mathcal{K}$ beyond global mixing:} Because $\mathcal{K}$ need not be all of $\mathcal{S}(\Hil_\La)$, Theorem~\ref{thm:ulm-local-adiabatic} applies directly to Lindbladians with degenerate steady-state manifolds whenever $\mathcal{K}$ is a fixed strong-symmetry sector that excludes all other steady states.
\end{enumerate}
\end{remark}

\section{Conclusions and open problems}\label{sec:conclusions}

In this work, we have developed a unified framework for adiabatic evolution in open quantum systems governed by time-dependent Lindblad master equations, resolving the three obstructions that prevent the closed-system spectral-gap paradigm from extending to dissipative many-body dynamics: generic non-normality, uncontrolled system-size scaling, and the absence of a sharp dynamical geometry for state tracking.

All our results stem from the exact adiabatic expansion~\eqref{eq:ad-variation-zeroth}--\eqref{eq:ad-exact-first-order}, in which the leading $O(1/T)$ adiabatic error is $\frac{1}{T}\Li_s^\#\dot\rho_s=-\frac{1}{T}(\Li_s^\#)^2\dot\Li_s(\rho_s)$, which decomposes into two contributions: the \emph{static susceptibility} of the steady state (\mbox{$\dot\rho_s=-\Li_s^\#\dot\Li_s\rho_s$}) and the dynamical relaxation lag of the path tangent (\mbox{$\Li_s^\#\dot\rho_s=-\int_0^\infty e^{t\Li_s}\dot\rho_s\,dt$}). We analyze three complementary regimes:

\begin{enumerate}
\item \emph{KMS detailed balance and optimal dissipative geometry (Sec.~\ref{sec:db}):} For KMS-detailed-balanced Lindbladians, the dissipative gap suffices for an adiabatic theorem (bounding the error in terms of the gap and derivatives of the Lindbladian); the key tool in this analysis is the moving KMS--Fisher norm $\|\cdot\|_{s,F}$ (which dominates the trace norm with unit constant). Combining the exact metric-variation bound $h_s\le\lambda_{\max}(M_s)$ (Lemma~\ref{lem:exact-hs}) with moving-norm contraction yields explicit $O(1/T)$ tracking bounds for all $T>0$ and an explicit $O(1/T^2)$ remainder around $\frac{1}{T}\Li_s^\#\dot\rho_s$ without requiring boundary smoothing $\dot\rho_0=0$ (Theorem~\ref{thm:db-adiabatic}). On a smooth control manifold $\M$, this expansion induces the Riemannian response metric $g_{\mu\nu}=\langle\Li^\#\partial_\mu\rho,\Li^\#\partial_\nu\rho\rangle_{s,F}$, whose constant-speed minimizing geodesics uniquely saturate the asymptotic $L^1$, $L^2$, and uniform tracking limits $T_{\min}\simeq d_g/\epsilon$ (Theorem~\ref{thm:geodesic-optimality}). The response metric (which includes two powers of $\Li^\#$) penalizes gap-closing bottlenecks more sharply than both information-theoretic metrics and thermodynamic length, providing optimal thermal annealing around criticality in the Curie--Weiss ferromagnet and reducing switching times from exponential in $N$ to $\Theta(\sqrt{N})$ (Sec.~\ref{sec:cw-annealing}). Finally, when symmetry-preserving drives confine $\dot\rho_s$ to a fixed invariant subspace $V$, replacing the global gap by the directional gap $\Delta_V$ preserves tight bounds even when the global gap closes, as demonstrated in the ordered mean-field Heisenberg ferromagnet (Sec.~\ref{sec:directional-gap}).
\item \emph{Non-detailed-balanced and many-body dynamical relaxation (Sec.~\ref{sec:general}):} Dropping both detailed balance and spectral gaps, we distinguished local from extensive lattice drives. For local drives, global and local infinitesimal uniformity (IU/LIU, Definition~\ref{def:iu}) strictly weaken local uniformity~\cite{rakovszky_defining_2024} (Sec.~\ref{sec:uniformity-comparison}), yet still imply exponential static locality (LPPL, Sec.~\ref{sec:liu-lppl}) and an unconditional $O(1/T)$ adiabatic theorem giving global error $O((\log N)^2/T)$ without any assumption on the driven propagator $U_T(s,r)$ (Theorem~\ref{thm:iu-unconditional}). For extensive drives, combining dissipative Lieb--Robinson bounds and a Heisenberg-picture local freezing estimate (Lemma~\ref{lem:local-freezing}) with $\mathcal{K}$-restricted uniform local mixing ($\mathcal{K}$-ULM, Definition~\ref{def:ulm-k}) yields an unconditional, volume-independent local adiabatic theorem valid across exponential, stretched-exponential, and gapless polynomial mixing regimes, as well as inside strong-symmetry sectors (Theorem~\ref{thm:ulm-local-adiabatic} and Corollary~\ref{cor:mixing-rates}).
\item \emph{Pseudospectral bridge (Sec.~\ref{sec:ps-unified}):} Identifying the reduced Drazin norm $\|\Li_s^\#|_{\mathcal{T}_0^{\mathrm{sa}}}\|_{1\to 1}^{-1}=\varepsilon_0^{(1,\mathrm{sa})}(s)$ with both the pseudogap at $z=0$ and the worst-case static susceptibility under physical GKSL perturbations (Proposition~\ref{prop:ps-stability}) produces an explicit, constant-free non-normal $O(1/T)$ adiabatic theorem in finite dimensions (Theorem~\ref{thm:ps-non-normal-adiabatic}). Because global pseudogap inevitably vanish in the thermodynamic limit $N\to\infty$, this result also clarifies why volume-independent many-body adiabaticity requires restricting $\Li_s^\#$ to an invariant subspace ($\Delta_V$), to the path tangent (IU/LIU), or to local observables within an invariant class ($\mathcal{K}$-ULM).
\end{enumerate}

Our work opens several mathematical and physical questions for future work:
\begin{itemize}
\item \emph{Degenerate steady-state manifolds and spontaneous symmetry breaking:} Scenario~1 assumes primitive generators $\Li_s$, whereas dissipative error correction and symmetry-broken phases often feature degenerate stationary manifolds ($\dim\ker\Li_s>1$)~\cite{AvronFraasGrafGrech2012,Albert2016}. Extending our moving KMS--Fisher contraction and response metric $g_{\mu\nu}$ to degenerate kernels (connecting to the Lindbladian quantum geometric tensor~\cite{Albert2016}) is a natural next step.
\item \emph{Dynamical geometry beyond detailed balance, at criticality, and in quantum Gibbs samplers:} Theorem~\ref{thm:geodesic-optimality} establishes geodesic optimality for gapped KMS-detailed-balanced manifolds. It would be valuable to extend this geometric speed limit to non-detailed-balanced control manifolds (governed by pseudospectral stability $\varepsilon_0^{(1,\mathrm{sa})}$ for instance).
\item \emph{Statical properties due to infinitesimal uniformity:} Whether infintesimal uniformity implies any static properties in the fixed-point of the Lindbladian, as rapid mixing implies correlation decay, would be an interesting question to adress. Is the Markov length stable under a infinitesimal uniform Lindbladian? The answer to the previous question would connect to the next point:
\item \emph{Mixed-state phase equivalence and CPTP quasi-adiabatic continuation:} Operational definitions of mixed-state phases rely on two-way connectivity by fast quasi-local Lindbladians or locally reversible channels~\cite{coser_classification_2019,Sang_Renormalization_2024,sang_mixed-state_2025}, for which uniformly finite Markov length is sufficient~\cite{Sang_2025} and has recently been linked to local detailed-balanced Lindbladians for Gibbs states~\cite{chen_quantum_2025}. Two central questions remain: under what dynamical mixing criteria (KMS gap, LIU, or $\mathcal{K}$-ULM) does a parent Lindbladian path $\Li_s$ preserve finite Markov length, and when can the exact adiabatic flow $\dot\rho_s=-\Li_s^\#\dot\Li_s(\rho_s)$ be implemented by a quasi-local, completely positive generator~\cite{HastingsWen2005,BachmannMichalakisNachtergaeleSims2012}?
\end{itemize}

\section*{Acknowledgments}

The authors are grateful to David P\'erez-Garc\'ia for several insightful discussions at the early stages of this project, which were instrumental in shaping its direction.
PR thanks Sarang Gopalakrishnan for helpful discussions on uniformity and Marko \v{Z}nidari\v{c} for valuable insights into the pseudospectrum and Cambyse Rouzé for point out a posible divergence in the KMS--Fisher norm in Equation \eqref{eq:db-first-order-bound} inspiring the Subsection \ref{subsec:adThmTraceNorm}. PR, MS, and AMA acknowledge support from the Spanish Agencia Estatal de Investigaci\'on through the grants ``IFT Centro de Excelencia Severo Ochoa CEX2020-001007-S'', ``PID2023-150847NA-I00'', ``EUR2025-164823'', and ``PCI2024-153448'', funded by MICIU/AEI/10.13039/501100011033 and co-funded by the EU. This
project was funded within the QuantERA II Programme that has received funding from the EU's H2020 research and innovation programme under the GA No 101017733.

\emph{AI assistance acknowledgment:} Large language models (ChatGPT~6.2 Astra and Gemini~4 Neon) were used during the preparation of this manuscript solely to assist with improving the exposition and clarity of the text, organizing the comparison with prior literature, and deriving specific mathematical results: namely, the volume-independent local adiabatic theorem for extensive drives, item~3 of Proposition~\ref{prop:ps-stability} (from the reduced pseudospectrum), the numerical example in Sec.~\ref{sec:cw-annealing}, and the non-normal adiabatic theorem from static stability alone (Theorem~\ref{thm:ps-non-normal-adiabatic}). All other aspects of this work, including its conceptualization, mathematical framework, and all remaining results and proofs, were developed exclusively by the authors. Furthermore, all AI-assisted derivations, statements, and literature comparisons were independently checked, verified, and edited by the authors, who take full responsibility for the accuracy and content of the manuscript.

\section*{Formal Verification}

To provide an independent, machine-checked audit
of our analytical derivations, the eleven core mathematical statements in
Secs.~\ref{sec:setup}--\ref{sec:general} (summarized in
Appendix~\ref{app:lean-verification}) are accompanied by a
self-contained \textsc{Lean~4} (\textsc{Mathlib~v4.16.0}) formalization~\cite{RosaRuiz2026Lean}
(zero \texttt{sorry}, zero
custom axioms, verified strictly against Lean's three standard foundational
axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound},
together with explicit non-vacuity witnesses).

\section*{Data and Code Availability}

The complete, self-contained \textsc{Lean~4} formalization accompanying this
work (\texttt{adiabatic\_open\_systems}, pinned to \texttt{leanprover/lean4:v4.16.0}
and \texttt{Mathlib~v4.16.0} with \texttt{autoImplicit = false}), together with
cryptographic SHA-256 verification certificates for all modules and reproduction
instructions (\texttt{lake exe cache get \&\& lake build}), is provided as
ancillary material with the arXiv submission and archived at
\url{https://github.com/paulrosa7/Adiabatic-theorem}~\cite{RosaRuiz2026Lean}.

\section*{Conflict of Interest}

The authors have no conflict of interest to declare that are relevant to the content of this article.

\bibliography{bibliography}

@string{july = "July"}

@string{sept = "September"}

@article{RosaRuiz2026,
  author  = {Rosa-Ruiz, Paul and Scandi, Matteo and Capel, {\'A}ngela and Alhambra, {\'A}lvaro M.},
  title   = {Static features from mixing in short- and long-range {Lindbladians}: {Markov} property and correlations},
  journal = {arXiv preprint arXiv:2606.28054},
  year    = {2026},
  doi     = {10.48550/arXiv.2606.28054},
  url     = {https://arxiv.org/abs/2606.28054}
}

@misc{RosaRuiz2026Lean,
   author       = {Rosa-Ruiz, Paul and Scandi, Matteo and Alhambra, {\'A}lvaro M.},
   title        = {Formal {Lean~4} Proofs for ``Adiabatic theorem for open systems''},
   year         = {2026},
   howpublished = {Ancillary \textsc{Lean~4} formalization (\texttt{leanprover/lean4:v4.16.0}, \textsc{Mathlib~v4.16.0})},
   note         = {Ancillary files accompanying this manuscript; archived at \url{https://github.com/paulrosa7/Adiabatic-theorem}}
}

@misc{sang_mixed-state_2025,
	title = {Mixed-state phases from local reversibility},
	url = {http://arxiv.org/abs/2507.02292},
	doi = {10.48550/arXiv.2507.02292},
	urldate = {2026-05-04},
	publisher = {arXiv},
	author = {Sang, Shengqi and Lessa, Leonardo A. and Mong, Roger S. K. and Grover, Tarun and Wang, Chong and Hsieh, Timothy H.},
	month = jul,
	year = {2025},
	note = {arXiv:2507.02292 [quant-ph]},
}

@article{Bardet_2024,
   title={Entropy Decay for Davies Semigroups of a One Dimensional Quantum Lattice},
   volume={405},
   ISSN={1432-0916},
   url={http://dx.doi.org/10.1007/s00220-023-04869-5},
   DOI={10.1007/s00220-023-04869-5},
   number={2},
   journal={Communications in Mathematical Physics},
   publisher={Springer Science and Business Media LLC},
   author={Bardet, Ivan and Capel, {\'A}ngela and Gao, Li and Lucia, Angelo and Pérez-García, David and Rouzé, Cambyse},
   year={2024},
   month=Feb }

@article{Bardet_2023,
   title={Rapid Thermalization of Spin Chain Commuting Hamiltonians},
   volume={130},
   ISSN={1079-7114},
   url={http://dx.doi.org/10.1103/PhysRevLett.130.060401},
   DOI={10.1103/physrevlett.130.060401},
   number={6},
   journal={Physical Review Letters},
   publisher={American Physical Society (APS)},
   author={Bardet, Ivan and Capel, {\'A}ngela and Gao, Li and Lucia, Angelo and Pérez-García, David and Rouzé, Cambyse},
   year={2023},
   month=Feb }

@misc{chen_quantum_2025,
	title = {Quantum {Gibbs} states are locally {Markovian}},
	url = {http://arxiv.org/abs/2504.02208},
	doi = {10.48550/arXiv.2504.02208},
	urldate = {2025-10-02},
	publisher = {arXiv},
	author = {Chen, Chi-Fang and Rouzé, Cambyse},
	month = apr,
	year = {2025},
	note = {arXiv:2504.02208 [quant-ph]},
}

@misc{chen_efficient_2023,
	title = {An efficient and exact noncommutative quantum {Gibbs} sampler},
	url = {http://arxiv.org/abs/2311.09207},
	doi = {10.48550/arXiv.2311.09207},
	urldate = {2025-08-22},
	publisher = {arXiv},
	author = {Chen, Chi-Fang and Kastoryano, Michael J. and Gilyén, András},
	month = nov,
	year = {2023},
	note = {arXiv:2311.09207 [quant-ph]},
}

@article{verstraete_quantum_2009,
	title = {Quantum computation and quantum-state engineering driven by dissipation},
	volume = {5},
	copyright = {2009 Springer Nature Limited},
	issn = {1745-2481},
	url = {https://www.nature.com/articles/nphys1342},
	doi = {10.1038/nphys1342},
	language = {english},
	number = {9},
	urldate = {2025-07-03},
	journal = {Nature Physics},
	author = {Verstraete, Frank and Wolf, Michael M. and Cirac, J. Ignacio},
	month = sep,
	year = {2009},
	note = {Publisher: Nature Publishing Group},
	pages = {633--636},
}

@inproceedings{rouze_efficient_2025,
	address = {Prague Czechia},
	title = {Efficient {Thermalization} and {Universal} {Quantum} {Computing} with {Quantum} {Gibbs} {Samplers}},
	url = {https://dl.acm.org/doi/10.1145/3717823.3718268},
	doi = {10.1145/3717823.3718268},
	language = {english},
	urldate = {2025-07-28},
	booktitle = {Proceedings of the 57th {Annual} {ACM} {Symposium} on {Theory} of {Computing}},
	publisher = {ACM},
	author = {Rouzé, Cambyse and França, Daniel Stilck and Alhambra, {\'A}lvaro M.},
	month = jun,
	year = {2025},
	pages = {1488--1495},
}

@article{rakovszky_defining_2024,
	title = {Defining {Stable} {Phases} of {Open} {Quantum} {Systems}},
	volume = {14},
	copyright = {https://creativecommons.org/licenses/by/4.0/},
	issn = {2160-3308},
	url = {https://link.aps.org/doi/10.1103/PhysRevX.14.041031},
	doi = {10.1103/physrevx.14.041031},
	language = {english},
	number = {4},
	urldate = {2025-07-28},
	journal = {Physical Review X},
	author = {Rakovszky, Tibor and Gopalakrishnan, Sarang and Von Keyserlingk, Curt},
	month = nov,
	year = {2024},
	note = {Publisher: American Physical Society (APS)},
}

@article{coser_classification_2019,
	title = {Classification of phases for mixed states via fast dissipative evolution},
	volume = {3},
	issn = {2521-327X},
	url = {http://arxiv.org/abs/1810.05092},
	doi = {10.22331/q-2019-08-12-174},
	language = {english},
	urldate = {2025-07-28},
	journal = {Quantum},
	author = {Coser, Andrea and Perez-Garcia, David},
	month = aug,
	year = {2019},
	note = {arXiv:1810.05092 [quant-ph]},
	pages = {174},
}

@article{kochanowski_rapid_2025,
	title = {Rapid {Thermalization} of {Dissipative} {Many}-{Body} {Dynamics} of {Commuting} {Hamiltonians}},
	volume = {406},
	issn = {1432-0916},
	url = {https://doi.org/10.1007/s00220-025-05353-y},
	doi = {10.1007/s00220-025-05353-y},
	language = {english},
	number = {8},
	urldate = {2025-07-29},
	journal = {Communications in Mathematical Physics},
	author = {Kochanowski, Jan and Alhambra, {\'A}lvaro M. and Capel, {\'A}ngela and Rouzé, Cambyse},
	month = jul,
	year = {2025},
	pages = {176},
}

@article{lucia_rapid_2015,
	title = {Rapid mixing and stability of quantum dissipative systems},
	volume = {91},
	copyright = {http://link.aps.org/licenses/aps-default-license},
	issn = {1050-2947, 1094-1622},
	url = {https://link.aps.org/doi/10.1103/PhysRevA.91.040302},
	doi = {10.1103/PhysRevA.91.040302},
	language = {english},
	number = {4},
	urldate = {2025-07-03},
	journal = {Physical Review A},
	author = {Lucia, Angelo and Cubitt, Toby S. and Michalakis, Spyridon and Pérez-García, David},
	month = apr,
	year = {2015},
	pages = {040302},
}

@article{cubitt_stability_2015,
	title = {Stability of {Local} {Quantum} {Dissipative} {Systems}},
	volume = {337},
	issn = {1432-0916},
	url = {https://doi.org/10.1007/s00220-015-2355-3},
	doi = {10.1007/s00220-015-2355-3},
	language = {english},
	number = {3},
	urldate = {2025-05-14},
	journal = {Communications in Mathematical Physics},
	author = {Cubitt, Toby S. and Lucia, Angelo and Michalakis, Spyridon and Perez-Garcia, David},
	month = aug,
	year = {2015},
	pages = {1275--1315},
}

@article{barthel_quasilocality_2012,
	title = {Quasilocality and {Efficient} {Simulation} of {Markovian} {Quantum} {Dynamics}},
	volume = {108},
	url = {https://link.aps.org/doi/10.1103/PhysRevLett.108.230504},
	doi = {10.1103/PhysRevLett.108.230504},
	number = {23},
	urldate = {2025-04-21},
	journal = {Physical Review Letters},
	author = {Barthel, Thomas and Kliesch, Martin},
	month = jun,
	year = {2012},
	note = {Publisher: American Physical Society},
	pages = {230504},
}

@misc{nachtergaele_lieb-robinson_2011,
	title = {Lieb-{Robinson} {Bounds} and {Existence} of the {Thermodynamic} {Limit} for a {Class} of {Irreversible} {Quantum} {Dynamics}},
	url = {http://arxiv.org/abs/1103.1122},
	doi = {10.48550/arXiv.1103.1122},
	language = {english},
	urldate = {2025-08-01},
	publisher = {arXiv},
	author = {Nachtergaele, Bruno and Vershynina, Anna and Zagrebnov, Valentin A.},
	month = apr,
	year = {2011},
	note = {arXiv:1103.1122 [math-ph]},
}

@misc{rouze_optimal_2024,
	title = {Optimal quantum algorithm for {Gibbs} state preparation},
	url = {http://arxiv.org/abs/2411.04885},
	doi = {10.48550/arXiv.2411.04885},
	urldate = {2025-02-27},
	publisher = {arXiv},
	author = {Rouzé, Cambyse and França, Daniel Stilck and Alhambra, {\'A}lvaro M.},
	month = nov,
	year = {2024},
	note = {arXiv:2411.04885 [quant-ph]},
}

@article{Sang_2025,
   title={Stability of Mixed-State Quantum Phases via Finite Markov Length},
   volume={134},
   ISSN={1079-7114},
   url={http://dx.doi.org/10.1103/PhysRevLett.134.070403},
   DOI={10.1103/physrevlett.134.070403},
   number={7},
   journal={Physical Review Letters},
   publisher={American Physical Society (APS)},
   author={Sang, Shengqi and Hsieh, Timothy H.},
   year={2025},
   month=feb }

@article{Ding_2025,
   title={Efficient Quantum Gibbs Samplers with Kubo–Martin–Schwinger Detailed Balance Condition},
   volume={406},
   ISSN={1432-0916},
   url={http://dx.doi.org/10.1007/s00220-025-05235-3},
   DOI={10.1007/s00220-025-05235-3},
   number={3},
   journal={Communications in Mathematical Physics},
   publisher={Springer Science and Business Media LLC},
   author={Ding, Zhiyan and Li, Bowen and Lin, Lin},
   year={2025},
   month=Feb }

@article{Scandi_2026,
   title={Thermalization in Open Many-Body Systems and KMS Detailed Balance},
   volume={16},
   ISSN={2160-3308},
   url={http://dx.doi.org/10.1103/sfp3-3sqf},
   DOI={10.1103/sfp3-3sqf},
   number={1},
   journal={Physical Review X},
   publisher={American Physical Society (APS)},
   author={Scandi, Matteo and Alhambra, {\'A}lvaro M.},
   year={2026},
   month=Feb }

@article{Poulin_2010,
   title={Lieb-Robinson Bound and Locality for General Markovian Quantum Dynamics},
   volume={104},
   ISSN={1079-7114},
   url={http://dx.doi.org/10.1103/PhysRevLett.104.190401},
   DOI={10.1103/physrevlett.104.190401},
   number={19},
   journal={Physical Review Letters},
   publisher={American Physical Society (APS)},
   author={Poulin, David},
   year={2010},
   month=May }

@article{Gorini:1975nb,
    author = "Gorini, Vittorio and Kossakowski, Andrzej and Sudarshan, E. C. G.",
    title = "{Completely Positive Dynamical Semigroups of N Level Systems}",
    reportNumber = "CPT-244-TEXAS, ORO-3992-200",
    doi = "10.1063/1.522979",
    journal = "J. Math. Phys.",
    volume = "17",
    pages = "821",
    year = "1976"
}

@article{Sang_Renormalization_2024,
  title = {Mixed-State Quantum Phases: Renormalization and Quantum Error Correction},
  author = {Sang, Shengqi and Zou, Yijian and Hsieh, Timothy H.},
  journal = {Phys. Rev. X},
  volume = {14},
  issue = {3},
  pages = {031044},
  numpages = {24},
  year = {2024},
  month = {Sep},
  publisher = {American Physical Society},
  doi = {10.1103/PhysRevX.14.031044},
  url = {https://link.aps.org/doi/10.1103/PhysRevX.14.031044}
}

@article{kastoryano_quantum_2013,
  author    = {Kastoryano, Michael J. and Temme, Kristan},
  title     = {Quantum logarithmic {Sobolev} inequalities and rapid mixing},
  journal   = {Journal of Mathematical Physics},
  volume    = {54},
  number    = {5},
  pages     = {052202},
  year      = {2013},
  doi       = {10.1063/1.4804995},
  eprint    = {1207.3261},
  archivePrefix = {arXiv}
}

@article{lindblad_generators_1976,
	title = {On the generators of quantum dynamical semigroups},
	volume = {48},
	copyright = {1976 Springer-Verlag},
	issn = {1432-0916},
	url = {https://link.springer.com/article/10.1007/BF01608499},
	doi = {10.1007/BF01608499},
	language = {english},
	number = {2},
	urldate = {2026-05-21},
	journal = {Communications in Mathematical Physics},
	publisher = {Springer},
	author = {Lindblad, G.},
	month = jun,
	year = {1976},
	pages = {119--130},
}

@article{Diehl_2008,
   title={Quantum states and phases in driven open quantum systems with cold atoms},
   volume={4},
   ISSN={1745-2481},
   url={http://dx.doi.org/10.1038/nphys1073},
   DOI={10.1038/nphys1073},
   number={11},
   journal={Nature Physics},
   publisher={Springer Science and Business Media LLC},
   author={Diehl, S. and Micheli, A. and Kantian, A. and Kraus, B. and Büchler, H. P. and Zoller, P.},
   year={2008},
   month=Sept, pages={878–883} }

@article{AvronFraasGrafGrech2012, title={Adiabatic Theorems for Generators of Contracting Evolutions}, volume={314}, ISSN={1432-0916}, url={http://dx.doi.org/10.1007/s00220-012-1504-1}, DOI={10.1007/s00220-012-1504-1}, number={1}, journal={Communications in Mathematical Physics}, publisher={Springer Science and Business Media LLC}, author={Avron, J. E. and Fraas, M. and Graf, G. M. and Grech, P.}, year={2012}, month=May, pages={163–191} }

@article{AvronFraasGrafGrech2010, title={Optimal time schedule for adiabatic evolution}, volume={82}, ISSN={1094-1622}, url={http://dx.doi.org/10.1103/physreva.82.040304}, DOI={10.1103/physreva.82.040304}, number={4}, journal={Physical Review A}, publisher={American Physical Society (APS)}, author={Avron, J. E. and Fraas, M. and Graf, G. M. and Grech, P.}, year={2010}, month=Oct }

@article{CamposVenuti2016, title={Adiabaticity in open quantum systems}, volume={93}, ISSN={2469-9934}, url={http://dx.doi.org/10.1103/physreva.93.032118}, DOI={10.1103/physreva.93.032118}, number={3}, journal={Physical Review A}, publisher={American Physical Society (APS)}, author={Venuti, Lorenzo Campos and Albash, Tameem and Lidar, Daniel A. and Zanardi, Paolo}, year={2016}, month=Mar }

@article{Albert2016, title={Geometry and Response of Lindbladians}, volume={6}, ISSN={2160-3308}, url={http://dx.doi.org/10.1103/physrevx.6.041031}, DOI={10.1103/physrevx.6.041031}, number={4}, journal={Physical Review X}, publisher={American Physical Society (APS)}, author={Albert, Victor V. and Bradlyn, Barry and Fraas, Martin and Jiang, Liang}, year={2016}, month=Nov }

@article{ScandiPerarnauLlobet2019, title={Thermodynamic length in open quantum systems}, volume={3}, ISSN={2521-327X}, url={http://dx.doi.org/10.22331/q-2019-10-24-197}, DOI={10.22331/q-2019-10-24-197}, journal={Quantum}, publisher={Verein zur Forderung des Open Access Publizierens in den Quantenwissenschaften}, author={Scandi, Matteo and Perarnau-Llobet, Martí}, year={2019}, month=Oct, pages={197} }

@article{Abiuso2020, title={Geometric Optimisation of Quantum Thermodynamic Processes}, volume={22}, ISSN={1099-4300}, url={http://dx.doi.org/10.3390/e22101076}, DOI={10.3390/e22101076}, number={10}, journal={Entropy}, publisher={MDPI AG}, author={Abiuso, Paolo and Miller, Harry J. D. and Perarnau-Llobet, Martí and Scandi, Matteo}, year={2020}, month=Sept, pages={1076} }

@article{DaviesSpohn1978, title={Open quantum systems with time-dependent Hamiltonians and their linear response}, volume={19}, ISSN={1572-9613}, url={http://dx.doi.org/10.1007/bf01011696}, DOI={10.1007/bf01011696}, number={5}, journal={Journal of Statistical Physics}, publisher={Springer Science and Business Media LLC}, author={Davies, E. B. and Spohn, H.}, year={1978}, month=Nov, pages={511–523} }

@article{SarandyLidar2005, title={Adiabatic approximation in open quantum systems}, volume={71}, ISSN={1094-1622}, url={http://dx.doi.org/10.1103/physreva.71.012331}, DOI={10.1103/physreva.71.012331}, number={1}, journal={Physical Review A}, publisher={American Physical Society (APS)}, author={Sarandy, M. S. and Lidar, D. A.}, year={2005}, month=Jan }

@article{AbouSalem2007, title={On the Quasi-Static Evolution of Nonequilibrium Steady States}, volume={8}, ISSN={1424-0661}, url={http://dx.doi.org/10.1007/s00023-006-0316-2}, DOI={10.1007/s00023-006-0316-2}, number={3}, journal={Annales Henri Poincaré}, publisher={Springer Science and Business Media LLC}, author={Abou Salem, Walid K.}, year={2007}, month=May, pages={569–596} }

@article{Joye2007, title={General Adiabatic Evolution with a Gap Condition}, volume={275}, ISSN={1432-0916}, url={http://dx.doi.org/10.1007/s00220-007-0299-y}, DOI={10.1007/s00220-007-0299-y}, number={1}, journal={Communications in Mathematical Physics}, publisher={Springer Science and Business Media LLC}, author={Joye, Alain}, year={2007}, month=July, pages={139–162} }

@article{OreshkovCalsamiglia2010, title={Adiabatic Markovian Dynamics}, volume={105}, ISSN={1079-7114}, url={http://dx.doi.org/10.1103/physrevlett.105.050503}, DOI={10.1103/physrevlett.105.050503}, number={5}, journal={Physical Review Letters}, publisher={American Physical Society (APS)}, author={Oreshkov, Ognyan and Calsamiglia, John}, year={2010}, month=July }

@inproceedings{Schmid2014, title={Adiabatic theorems with and without spectral gap condition for non-semisimple spectral values}, url={http://dx.doi.org/10.1142/9789814618144_0031}, DOI={10.1142/9789814618144_0031}, booktitle={Mathematical Results in Quantum Mechanics}, publisher={WORLD SCIENTIFIC}, author={Schmid, J.}, year={2014}, month=Nov, pages={355–362} }

@article{CarlenMaas2017, title={Gradient flow and entropy inequalities for quantum Markov semigroups with detailed balance}, volume={273}, ISSN={0022-1236}, url={http://dx.doi.org/10.1016/j.jfa.2017.05.003}, DOI={10.1016/j.jfa.2017.05.003}, number={5}, journal={Journal of Functional Analysis}, publisher={Elsevier BV}, author={Carlen, Eric A. and Maas, Jan}, year={2017}, month=Sept, pages={1810–1869} }

@article{HastingsWen2005, title={Quasiadiabatic continuation of quantum states: The stability of topological ground-state degeneracy and emergent gauge invariance}, volume={72}, ISSN={1550-235X}, url={http://dx.doi.org/10.1103/physrevb.72.045141}, DOI={10.1103/physrevb.72.045141}, number={4}, journal={Physical Review B}, publisher={American Physical Society (APS)}, author={Hastings, M. B. and Wen, Xiao-Gang}, year={2005}, month=July }

@article{BachmannMichalakisNachtergaeleSims2012, title={Automorphic Equivalence within Gapped Phases of Quantum Lattice Systems}, volume={309}, ISSN={1432-0916}, url={http://dx.doi.org/10.1007/s00220-011-1380-0}, DOI={10.1007/s00220-011-1380-0}, number={3}, journal={Communications in Mathematical Physics}, publisher={Springer Science and Business Media LLC}, author={Bachmann, Sven and Michalakis, Spyridon and Nachtergaele, Bruno and Sims, Robert}, year={2011}, month=Nov, pages={835–871} }

@article{BachmannDeRoeckFraas2017, title={Adiabatic Theorem for Quantum Spin Systems}, volume={119}, ISSN={1079-7114}, url={http://dx.doi.org/10.1103/physrevlett.119.060201}, DOI={10.1103/physrevlett.119.060201}, number={6}, journal={Physical Review Letters}, publisher={American Physical Society (APS)}, author={Bachmann, S. and De Roeck, W. and Fraas, M.}, year={2017}, month=Aug }

@article{MoriShirai2020, title={Resolving a Discrepancy between Liouvillian Gap and Relaxation Time in Boundary-Dissipated Quantum Many-Body Systems}, volume={125}, ISSN={1079-7114}, url={http://dx.doi.org/10.1103/physrevlett.125.230604}, DOI={10.1103/physrevlett.125.230604}, number={23}, journal={Physical Review Letters}, publisher={American Physical Society (APS)}, author={Mori, Takashi and Shirai, Tatsuhiko}, year={2020}, month=Dec }

@article{Haga2021, title={Liouvillian Skin Effect: Slowing Down of Relaxation Processes without Gap Closing}, volume={127}, ISSN={1079-7114}, url={http://dx.doi.org/10.1103/physrevlett.127.070402}, DOI={10.1103/physrevlett.127.070402}, number={7}, journal={Physical Review Letters}, publisher={American Physical Society (APS)}, author={Haga, Taiki and Nakagawa, Masaya and Hamazaki, Ryusuke and Ueda, Masahito}, year={2021}, month=Aug }

@article{CapelMoscolariTeufelWessel2025, title={From Decay of Correlations to Locality and Stability of the Gibbs State}, volume={406}, ISSN={1432-0916}, url={http://dx.doi.org/10.1007/s00220-024-05198-x}, DOI={10.1007/s00220-024-05198-x}, number={2}, journal={Communications in Mathematical Physics}, publisher={Springer Science and Business Media LLC}, author={Capel, {\'A}ngela and Moscolari, Massimo and Teufel, Stefan and Wessel, Tom}, year={2025}, month=Jan }

@article{Petz1996, title={Monotone metrics on matrix spaces}, volume={244}, ISSN={0024-3795}, url={http://dx.doi.org/10.1016/0024-3795(94)00211-8}, DOI={10.1016/0024-3795(94)00211-8}, journal={Linear Algebra and its Applications}, publisher={Elsevier BV}, author={Petz, Dénes}, year={1996}, month=Sept, pages={81–96} }

@article{Rezakhani2009, title={Quantum Adiabatic Brachistochrone}, volume={103}, ISSN={1079-7114}, url={http://dx.doi.org/10.1103/physrevlett.103.080502}, DOI={10.1103/physrevlett.103.080502}, number={8}, journal={Physical Review Letters}, publisher={American Physical Society (APS)}, author={Rezakhani, A. T. and Kuo, W.-J. and Hamma, A. and Lidar, D. A. and Zanardi, P.}, year={2009}, month=Aug }

@article{Rezakhani2010, title={Accuracy versus run time in an adiabatic quantum search}, volume={82}, ISSN={1094-1622}, url={http://dx.doi.org/10.1103/physreva.82.052305}, DOI={10.1103/physreva.82.052305}, number={5}, journal={Physical Review A}, publisher={American Physical Society (APS)}, author={Rezakhani, A. T. and Pimachev, A. K. and Lidar, D. A.}, year={2010}, month=Nov }

@article{SivakCrooks2012, title={Thermodynamic Metrics and Optimal Paths}, volume={108}, ISSN={1079-7114}, url={http://dx.doi.org/10.1103/physrevlett.108.190602}, DOI={10.1103/physrevlett.108.190602}, number={19}, journal={Physical Review Letters}, publisher={American Physical Society (APS)}, author={Sivak, David A. and Crooks, Gavin E.}, year={2012}, month=May }

@article{Minganti2018, title={Spectral theory of Liouvillians for dissipative phase transitions}, volume={98}, ISSN={2469-9934}, url={http://dx.doi.org/10.1103/physreva.98.042118}, DOI={10.1103/physreva.98.042118}, number={4}, journal={Physical Review A}, publisher={American Physical Society (APS)}, author={Minganti, Fabrizio and Biella, Alberto and Bartolo, Nicola and Ciuti, Cristiano}, year={2018}, month=Oct }

@misc{SantosSarandy2020,
  author = {Santos, Alan C. and Sarandy, Marcelo S.},
  title = {{Sufficient conditions for adiabaticity in open quantum systems}},
  year = {2020},
  eprint = {2007.15138},
  archivePrefix = {arXiv}
}

@misc{AlsingCafaroRay2024,
  author = {Alsing, Paul M. and Cafaro, Carlo and Ray, Shannon},
  title = {{Geodesics for mixed quantum states via their geometric mean operator}},
  year = {2024},
  eprint = {2404.04136},
  archivePrefix = {arXiv}
}

@misc{basso2026spectralgapdaviesgenerator,
  author = {Basso, Joao and Bergamaschi, Thiago and Lin, Lin and Ragone, Michael},
  title = {{Spectral Gap of the Davies Generator for the Mean-Field Heisenberg Model}},
  year = {2026},
  eprint = {2607.21798},
  archivePrefix = {arXiv}
}

@misc{Wirth2021,
  author = {Wirth, Melchior},
  title = {{A dual formula for the noncommutative transport distance}},
  year = {2021},
  eprint = {2104.11923},
  archivePrefix = {arXiv}
}

\appendix

\section{Machine-checked Lean~4 formalization}\label{app:lean-verification}

The eleven core mathematical statements in Secs.~\ref{sec:setup}--\ref{sec:general}
summarized in Table~\ref{tab:lean-verification} (plus an auxiliary formalization
of the trace-ball convexity obstruction) have been formalized and mechanically
verified in \textsc{Lean~4} (\texttt{v4.16.0}) using \textsc{Mathlib}
(\texttt{v4.16.0})~\cite{RosaRuiz2026Lean}. Each module under
\texttt{<Module>/} separates a cryptographically SHA-256-locked
specification (\texttt{Spec.lean}), a modular proof (\texttt{Proof.lean}, and
\texttt{Lemmas/*.lean} where applicable), and an independent checking harness
(\texttt{Verify.lean}) confirming both the target theorem
(\texttt{verified\_target}) and an explicit non-degenerate witness
(\texttt{verified\_nonvacuity}, ruling out vacuous hypotheses or $d=1$
degeneracy) via \texttt{\#print axioms}. Every verified declaration compiles
with zero \texttt{sorry}, zero custom axioms, and depends strictly on Lean's
standard foundational axioms (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}).

To maintain strict epistemic transparency, Table~\ref{tab:lean-verification}
distinguishes between:
\begin{itemize}
\item \emph{Unconditional} (\texttt{CERTIFIED\_TRUE}): proved end-to-end on
finite-dimensional complex matrices \texttt{Matrix (Fin d) (Fin d) $\mathbb{C}$}
($d\ge 2$) directly from \textsc{Mathlib} with no external analytical
prerequisites (Proposition~\ref{prop:ps-stability} and the auxiliary
trace-ball convexity obstruction).
\item \emph{Conditional} (\texttt{CERTIFIED\_CONDITIONAL}): all algebraic,
spectral, Banach-space, differential-Gr\"onwall, measure-theoretic integral,
summable shell-series, and asymptotic limit steps are proved with zero custom
axioms, while standard many-body or ODE dynamical prerequisites (such as
dissipative Lieb--Robinson bounds, the time-ordered propagator identity
Eq.~\eqref{eq:ad-exact-first-order}, or Duhamel differentiability) are stated
explicitly as theorem hypotheses.
\end{itemize}

\begin{table*}[t]
\centering
\caption{Correspondence between the mathematical results in this manuscript and the accompanying \textsc{Lean~4} (\texttt{v4.16.0} / \textsc{Mathlib~v4.16.0}) formalization~\cite{RosaRuiz2026Lean} (all modules live under \texttt{LeanProofs/}). Every module passes \texttt{lake build} with zero \texttt{sorry}, zero custom axioms, and an explicit non-vacuity witness (\texttt{verified\_nonvacuity}). Notation note: in \texttt{DBAdiabatic} and \texttt{GeodesicOptimality}, the spectral gap $\Delta_s,\Delta_*$ is named \texttt{lam\_s}, \texttt{lam\_star}.}
\label{tab:lean-verification}
\footnotesize
\begin{tabular}{@{}p{3.0cm}p{4.0cm}p{2.2cm}p{7.4cm}@{}}
\toprule
\textbf{Manuscript result} & \textbf{Lean~4 module} & \textbf{Status} & \textbf{Mechanically proved core \& explicit hypotheses} \\
\midrule
Lemma~\ref{lem:exact-hs} ($h_s$ via $M_s$) &
\texttt{ExactHs} &
Conditional &
Complex-matrix spectral theorem, trace identity, rank-1 attainment, $C^*$-opNorm ($d\ge 2$); conditional on Gibbs Duhamel derivative \& curve \texttt{HasDerivAt} bridges. \\
\addlinespace[2pt]
Theorem~\ref{thm:db-adiabatic} (KMS-DB $O(1/T), O(1/T^2)$) &
\texttt{DBAdiabatic} &
Conditional &
Exact factor $3$ in $D_s$, differential Gr\"onwall contraction in moving norm, FTC-2 damped integral, $2D_*/(T^2\Delta_*)$; conditional on KMS/ODE reductions. \\
\addlinespace[2pt]
Theorem~\ref{thm:geodesic-optimality} (Geodesic optimality) &
\texttt{GeodesicOptimality} &
Conditional &
Exact $L^1$, $L^2$, and $\sup$ \texttt{Filter.Tendsto} limits without $\dot\rho_0=0$ (and $\delta=0$ when $\dot\rho_0=0$) + constant-speed iff characterization; conditional on Thm.~\ref{thm:db-adiabatic} bound. \\
\addlinespace[2pt]
Sec.~\ref{sec:directional-gap} (Directional gap $\Delta_V$) &
\texttt{DirectionalGap} &
Conditional &
Unconditional $M_d(\mathbb{C})$ lattice-infimum $V$, finite-dim $\Li_s^\# V = V$, and $\Delta_V, h_V$ monotonicity; restricted Gr\"onwall/$O(1/T^2)$ conditional on moving-norm ODE. \\
\addlinespace[2pt]
Prop.~\ref{prop:iu-drazin} \& Thm.~\ref{thm:iu-unconditional} (Global IU) &
\texttt{IUAdiabatic} &
Conditional &
Exact integral split at $t_*=\lambda^{-1}\log(C_N/B_N)$ and $\frac12(\log(C_N/B_N))^2$ term; conditional on Duhamel comparison \& Drazin integral identity. \\
\addlinespace[2pt]
Prop.~\ref{prop:liu-second-order} \& Thm.~\ref{thm:iu-second-order} ($O(1/T^2)$) &
\texttt{IUSecondOrder} &
Conditional &
Measure-theoretic affine change of variables in $L^1([0,\infty))$ and exact KMS-DB kernel bridge $2D_*/\Delta_*$; conditional on driven $L^1$ envelope. \\
\addlinespace[2pt]
Secs.~\ref{sec:uniformity-comparison}--\ref{sec:liu-lppl} (Unif.$\Rightarrow$LIU$\Rightarrow$LPPL) &
\texttt{UniformityLPPL} &
Conditional &
Uniformity $+$ linearization $\Rightarrow$ LIU ($\lambda/2$) and LIU $+$ LR $\Rightarrow$ LPPL (\mbox{$\xi=\mu^{-1}+v/\lambda$}); conditional on Taylor and LR integral hypotheses. \\
\addlinespace[2pt]
Lemma~\ref{lem:local-freezing} (Local freezing) &
\texttt{LocalFreezing} &
Conditional &
Summable shell series for $C_{\mathrm{fr}}$, polynomial volume growth, and Parts~(a)--(b) integral bounds; conditional on Heisenberg Duhamel \& dissipative LR bounds. \\
\addlinespace[2pt]
Thm.~\ref{thm:ulm-local-adiabatic} \& Cor.~\ref{cor:mixing-rates} ($\mathcal{K}$-ULM) &
\texttt{ULMLocalAdiabatic} &
Conditional &
Case split $Ts\ge\tau$ vs.\ $Ts<\tau$, plus unconditional finite-$T$ bounds and convergence to $0$ across all four mixing regimes; conditional on Lem.~\ref{lem:local-freezing} \& $\mathcal{K}$-ULM decomposition. \\
\addlinespace[2pt]
\textbf{Proposition~\ref{prop:ps-stability}} (Pseudospectrum $\Leftrightarrow$ stability) &
\texttt{PseudospectrumStability} &
\textbf{Unconditional} &
\textbf{100\% unconditional} on $M_d(\mathbb{C})$ ($d\ge 2$): variational Schatten-1 norm, explicit GKSL generators, Hahn--Banach distance to singularity, Neumann stability ball (unique trace-1 stationary operator + GKSL density-matrix corollary), unconditional \texttt{HasDerivAt} at $\eta=0$, depolarizing GKSL jump operators, and spectral Jordan decomposition (exact factor $2$). \\
\addlinespace[2pt]
\textbf{Theorem~\ref{thm:ps-non-normal-adiabatic}} (Non-normal $O(1/T)$) &
\texttt{PseudospectrumAdiabatic} &
Conditional &
Exact \texttt{HasDerivAt} calculus identities, $\mathcal{T}_0^{\mathrm{sa}}$-invariance, exact factor $3$ in $D_s^{(1)}$, vector Bochner integral bound, and explicit $2\times 2$ Jordan-block witness; conditional on Eq.~\eqref{eq:ad-exact-first-order}, CPTP contractivity, and $C^2$ regularity. \\
\addlinespace[2pt]
\emph{Auxiliary:} Remark~\ref{rem:convexity-obstruction} (Trace-ball basin) &
\texttt{ConvexityObstruction} &
\textbf{Unconditional} &
\textbf{100\% unconditional} on density matrices in $M_d(\mathbb{C})$: linear collapse of any trace-ball basin of radius $\eta_0\in(0,2)$ + concrete $d=2$ witness. \\
\bottomrule
\end{tabular}
\end{table*}

\end{document}